\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage{booktabs,tabularx,tikz}
\definecolor{ink}{RGB}{26,65,101}
\definecolor{accent}{RGB}{147,62,20}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Nash and adjacency problems}}
\allowdisplaybreaks
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{example}[thm]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\calM}{\mathcal M}
\newcommand{\calF}{\mathcal F}
\newcommand{\calL}{\mathcal L}
\newcommand{\red}{\mathrm{red}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Nash}{Nash}
\DeclareMathOperator{\Ter}{Ter}
\DeclareMathOperator{\Ess}{Ess}
\DeclareMathOperator{\MinVal}{Min}
\newcommand{\Arel}{A_{\mathrm{rel}}}
\newcommand{\murel}{\mu_{\mathrm{rel}}}
\DeclareMathOperator{\age}{age}
\DeclareMathOperator{\mld}{mld}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Bl}{Bl}

\newcommand{\bb}{\mathfrak b}
\newcommand{\kk}{\Bbbk}
\DeclareMathOperator{\Jac}{Jac}
\newcommand{\MJ}{\mathrm{MJ}}
\numberwithin{equation}{section}
\title[Nash and adjacency problems]
{Nash and adjacency problems}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
The Nash Problem asks to determine geometrically the Nash components, that is, irreducible components of the space of arcs through the singularities of a complex variety. De Fernex and
Docampo proved that every exceptional divisor on a relative minimal
model determines a Nash component. We show that each strict specialization of divisorial arc
families increases the log discrepancy on such a model by at least
one. This gives a criterion even when the minimal model has no
exceptional divisors. We characterize the Nash valuations on terminal
threefolds, on terminal local complete intersection fourfolds and
at isolated canonical complete intersections of maximal embedding
codimension. For an arbitrary complex variety we give a bound,
computed from one log resolution, on the ordinary jet order needed
to determine all Nash valuations. We identify the jet components of
arc type in the correspondence of de Fernex and Wang. We also decide
inclusions between arbitrary maximal divisorial sets by following
zeros of a function or by comparing valuations on a bounded Cartesian
power. These can be considered as some effective answers to the Nash and adjacency problems.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Which divisors does an arc detect?}
Let $X$ be a complex algebraic variety with singular locus $\Sigma$.
Consider a map from a smooth pointed curve to $X$ sending the
marked point into $\Sigma$ and the generic point outside $\Sigma$.
It lifts uniquely to any resolution that is an isomorphism off
$\Sigma$. Where does the lift start for a general member of a
maximal irreducible family of such maps?

To make the question precise we use \emph{arcs}. An arc over a
field $K$ containing $\C$ is a morphism $\gamma:\Spec K[[t]]\to X$.
On an affine chart it is a tuple of power series satisfying the
equations of $X$. The coefficients of the series are coordinates
on the arc space $X_\infty$, cut out by the coefficients of the
resulting equations in $t$.
Thus specialization of arcs has its usual algebraic meaning. Every
polynomial relation among the coefficients of a general member of
a family persists under specialization.

Write $\pi_0(\gamma)=\gamma(0)$ for the center of the arc. A
\emph{Nash component} is an irreducible component of
$\pi_0^{-1}(\Sigma)$ whose general arc leaves $\Sigma$.
Take a log resolution $f:V\to X$ of $\Sigma$, initially an
isomorphism over $X\setminus\Sigma$. Thus $f$ is proper and
birational, $V$ is smooth, and the ideal of $\Sigma$ pulls back to
an invertible ideal whose divisor of zeros, together with the exceptional
divisors, has simple normal crossings support. Write
\[
                  f^{-1}(\Sigma)_{\red}=E_1\cup\cdots\cup E_s .
\]
For each $E_i$ let $C_X(E_i)$ be the closure of the images of arcs
on $V$ meeting $E_i$ transversely at a general point, so a local
equation of $E_i$ has order one in $t$. Smooth coordinates show
that the arcs centered on $E_i$ form an irreducible family and
that the indicated transverse arcs are dense in it.
Since every arc leaving $\Sigma$ lifts by properness, the Nash
components are precisely the maximal members of
\[
                         C_X(E_1),\ldots,C_X(E_s).
\]
How can we find these maximal members from the resolution?

\newpage
\subsection{The image problem and the adjacency problem}
The order of vanishing of a function along the generic arc of
$C_X(E_i)$ is its order of vanishing along $E_i$. Consequently each
Nash component determines a valuation of the function field of $X$,
called a \emph{Nash valuation}. This is the Nash map
\cite{Nash,IK}. Every valuation in its image is \emph{essential},
in the sense that its center is a component of the inverse
image of $\Sigma$ on every resolution.

Nash asked whether every essential valuation arises in this way.
The answer is affirmative for surfaces by Fern\'andez de Bobadilla
and Pe Pereira \cite{FdBPP} and for toric varieties by Ishii and
Koll\'ar \cite{IK}. Ishii and Koll\'ar also gave a four-dimensional
counterexample, and de Fernex \cite{dF} found counterexamples in
dimension three. Thus even a divisor that is indispensable on all
resolutions may fail to contribute a Nash component.

What part of the image can be read from a birational model?
Suppose $X$ is normal. Working over an affine open of $X$, take a
relative minimal model $T\to X$ of a projective resolution.
The model $T$ can be singular.
The valuations defined by its exceptional prime divisors are called
\emph{terminal valuations}. They are independent of the choice of
minimal model. De Fernex and Docampo \cite[Theorem~1.1 and
Section~6.1]{dFD} proved the first inclusion in
\begin{equation}\label{eq:dFD}
              \Ter(X)\subseteq\Nash(X)\subseteq\Ess(X),
\end{equation}
where the three sets consist of terminal, Nash and essential
valuations, respectively. On surfaces all three sets coincide.

In higher dimension, which valuations must one add to $\Ter(X)$?
As de Fernex and Docampo point out, if $X$ itself has terminal
singularities, one can take $T=X$. Then $\Ter(X)$ is empty, although
there is a Nash component whenever $X$ is singular. The distinction
between a \emph{terminal valuation} and a valuation \emph{over a
terminal singularity} will be important throughout.

We approach this \emph{image problem} \cite{dFD,BBLFP} in two ways.
First we determine the whole image from one resolution by solving
a more general problem. By a \emph{prime divisor over}
$X$ we mean an irreducible divisor on a smooth variety proper
and birational over $X$. The \emph{adjacency problem} asks, for
two such divisors $E,F$, whether
\begin{equation}\label{eq:firstquestion}
                          C_X(E)\subseteq C_X(F).
\end{equation}
In other words, can the general arc coming from $E$ be obtained by
specializing arcs coming from $F$? We give two methods. One keeps
track of zeros of a function along the arc
(Theorem~\ref{main:finite}). The other compares valuations on a
Cartesian power of $X$ (Theorem~\ref{main:powers}). Both lead to
effective bounds for a direct computation with ordinary jets
(Theorem~\ref{main:jets}). The input includes
the resolution morphism, and $X$ need not be normal.

Our second approach asks why an arc family must be maximal.
We measure the change of log discrepancy on $T$ under specialization.
The resulting inequality recovers \eqref{eq:dFD}, identifies the only
possible obstructions at the next integral value, and in several
cases gives a numerical answer without any tests on jets. We return
to this approach in Section~\ref{intro:minimal}.

\begin{table}[htbp]
\caption{What was known and what the criteria decide.}
\label{tab:scope}
\small\centering
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.225\linewidth}
>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question} & \textbf{Earlier results} & \textbf{This paper}\\
\midrule
Which divisors are Nash? &
Exceptional primes on a minimal model are Nash \cite{dFD}. &
Determine all of them on one resolution and bound the discrepancy
of any competing prime (Theorems~\ref{main:finite}, \ref{main:jump}--\ref{main:nash}).\\
\addlinespace
Does comparison of orders decide adjacency? &
It is necessary and may fail to suffice even on $\A^2$ \cite{Ish}. &
It suffices on one explicitly bounded Cartesian power
(Theorem~\ref{main:powers}).\\
\addlinespace
Which jet components come from arcs? &
For large orders Nash components inject into jet components \cite{dFW}. &
Compute a sufficient order and identify the image by projection
(Theorem~\ref{main:jets}).\\
\addlinespace
What happens at terminal points? &
No exceptional primes on the minimal model. Several threefold
types are understood \cite{JK,Chen,Lin}. &
Classify Nash primes on terminal threefolds and terminal complete
intersection fourfolds (Theorems~\ref{main:dim}, \ref{main:lci}).\\
\addlinespace
Which primes occur at isolated higher compound Du Val points? &
All components of sufficiently high jets are of arc type \cite{dFW}. &
Exactly the primes computing the minimum log discrepancy
(Theorem~\ref{main:maximal}).\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{An example with three divisors}\label{sec:openingexample} We will use this example to illustrate some of the results from this Introduction.
Consider the surface $xy=z^3$. In a chart of its minimal resolution
the map is
\[
             x=ab^2,\qquad y=a^2b,\qquad z=ab .
\]
The two exceptional curves $F_1=(a=0)$ and $F_2=(b=0)$ have orders
$(1,2,1)$ and $(2,1,1)$ on $(x,y,z)$. Neither arc family can contain
the other, since the order of a regular function can only increase
under specialization. Now blow up their intersection and call the
new exceptional curve $E$. Its orders are $(3,3,2)$. This time the
orders allow both inclusions. In fact both hold.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
 \tikzset{ordinary/.style={circle,draw=ink,very thick,fill=white,inner sep=2.2pt},
 newprime/.style={circle,fill=accent,draw=accent,inner sep=2.6pt}}
 \draw[ink,thick] (0,0)--(2,0);
 \node[ordinary,label=below:$F_1$] at (0,0) {};
 \node[ordinary,label=below:$F_2$] at (2,0) {};
 \draw[->,semithick] (2.65,0)--node[above,font=\footnotesize]{blow up}(4.06,0);
 \draw[ink,thick] (4.65,0)--(7.85,0);
 \node[ordinary,label=below:$F_1$] at (4.65,0) {};
 \node[newprime,label=below:{\color{accent}$E$}] at (6.25,0) {};
 \node[ordinary,label=below:$F_2$] at (7.85,0) {};
 \draw[black!32] (8.75,-.9)--(8.75,.95);
 \node (left) at (10.15,.62) {$C_X(F_1)$};
 \node (right) at (12.65,.62) {$C_X(F_2)$};
 \node[accent] (middle) at (11.4,-.68) {$C_X(E)$};
 \draw[->,thick,ink] (middle)--(left);
 \draw[->,thick,ink] (middle)--(right);
\end{tikzpicture}
\caption{The edges on the left record intersections of exceptional
curves. On the right each arrow points from a smaller family of
arcs to a larger one. Only the two upper families are Nash components.}
\label{fig:three}
\end{figure}

Indeed a general arc from $E$ is given in this chart by
$a=tA(t)$, $b=tB(t)$ for general units $A,B$. In the family
\[
              a=tA(t),\qquad b=(t-s)B(t)
\]
the arc at $s=0$ is the given one. For general $s$ it meets $F_1$
at $t=0$ and $F_2$ at $t=s$. Interchanging $a$ and $b$ in the
construction gives the other inclusion in Figure~\ref{fig:three}.
Observe what happens to $z$. Its order at the origin jumps from one
to two because its second zero moves to the origin. This elementary
observation is the starting point of the first test.

\subsection{Specialization across a change of order}
Throughout, a variety is integral, separated and of finite type over
$\C$. We use reduced structures in topological statements. We identify
a prime divisor $F$ over $X$ with the order of vanishing it defines
on the function field. We also allow positive integral multiples
$v=p\ord_F$, written $pF$ for short. Its center $c_X(v)$ is the
closure of the image of $F$. The \emph{maximal divisorial set}
$C_X(v)$ is defined as above, using arcs whose order on a local
equation of $F$ is $p$. This order is their \emph{contact} with $F$.
Two smooth models carrying the same prime agree near its generic
point, so the definition is independent of the model.

Write $\alpha_v$ for the generic point of $C_X(v)$. Factoring
rational functions at the generic point of $F$ shows that $\alpha_v$
has valuation $v$. In particular it is \emph{fat}, meaning that its
generic point maps to the generic point of $X$. Such arcs lift to
every proper birational model. Thus the description by maximal
members of the list still holds after further modification. To test $C_X(w)\subseteq C_X(v)$
first check that $c_X(w)\subseteq c_X(v)$, then work in an affine
neighborhood of the generic point of $c_X(w)$.

\paragraph{\textit{What happens when an order increases?}}
An $m$-jet is a solution of the equations modulo $t^{m+1}$.
A cylinder is defined by constructible conditions on a finite jet.
For a proper birational morphism between smooth varieties, the
image closure of a cylinder is a cylinder. So is the image itself
at fixed finite relative Jacobian order \cite[Corollary~1.7]{ELM}.

For affine $X$, de Fernex--Ein--Ishii
\cite[Theorem~4.2 and Remark~4.3]{dFEI} give a locus defined by
finitely many exact orders whose closure agrees with $C_X(v)$
outside the arcs in $\Sigma$. For nonzero $h$ vanishing on $\Sigma$,
adding $\ord_\gamma h=v(h)$ excludes these arcs and retains $\alpha_v$,
so the closure is exactly $C_X(v)$. When orders increase, their
lower bounds alone do not decide membership in the closure.
What additional information do the moving zeros carry?

\paragraph{\textit{Keeping all zeros}}
Choose affine coordinates $(y,u)$ so that the $n=\dim X$
coordinates $y$ give a generically \'etale projection. In
Section~\ref{sec:finite} we multiply a Jacobian minor by a factor
clearing denominators to get a nonzero $g$ vanishing on $\Sigma$
and both centers. Where $g\ne0$ we can solve for $u$ implicitly.

Suppose $g$ has order $\ell$ on the special arc and order $d$ on
the general arc. In a one-parameter family of arcs, called a
\emph{wedge}, Weierstrass preparation writes $g$ as a unit times a
monic polynomial $Q$ of degree $\ell$ in $t$. On the special arc
$Q=t^\ell$. On the general arc the root at zero has multiplicity
$d$ and the remaining $\ell-d$ zeros have moved away. The expansions
at these zeros are taken on the two-parameter family. In the example
above the factor $t-s$ is already a unit in the power series ring
at the general mark $t=0$, so looking only there loses the second
expansion.

For $N\ge3$ let $\calM_{\ell,N}$ record $Q$, with $Q(0)=0$, and
the expansions of the map to $X$ at all its zeros. At a root of
multiplicity $m$ we require $g$ to have order $m$ and retain $Nm$
coefficients of $y$ and $(N-1)m$ coefficients of $u$. Equivalently
we keep remainders modulo $Q^N$ and $Q^{N-1}$. Section~\ref{sec:finite}
gives equations for this scheme of finite type. The root at zero is
\emph{marked} because its expansion is the arc under consideration.
Write $\ev_0$ for evaluation there and $\calF_{\ell,N}$ for the
closed fiber defined by $Q=t^\ell$.

On the locus where zero has multiplicity exactly $d$ we can forget
all other expansions. This defines a map
\[
           r_{\ell d}:\{\ord_0 Q=d\}\longrightarrow\calF_{d,N}.
\]
If $v(g)=d$, let $D_{v,N}\subseteq\calF_{d,N}$ be the closure of
the truncation of $\alpha_v$, computed on the open chart of
Remark~\ref{rem:generic} where contact fixes the $g$-order.

\begin{main}[The Nash image and adjacency]\label{main:finite}
\leavevmode
\begin{enumerate}
\item The Nash components of generic $g$-order $\ell$ correspond bijectively
to the irreducible components of
$\calM_{\ell,3}\cap\ev_0^{-1}(\Sigma)$ that lie entirely in
$\calF_{\ell,3}$. For a complete list it suffices to take
$\ell=E_i(g)$ on one log resolution of $\Sigma$.
\item Let $v=pF$, $w=qE$ and $0<d=v(g)\le w(g)=\ell$. Let $e_F$
be the order along $F$ of the pullback of $dy_1\wedge\cdots\wedge dy_n$
on a smooth model. For every integer $N\ge3$ with $N F(g)>e_F$,
\[
 C_X(w)\subseteq C_X(v)
 \quad\Longleftrightarrow\quad
 D_{w,N}\ \subseteq\
 \overline{r_{\ell d}^{-1}(D_{v,N})}^{\,\calM_{\ell,N}} .
\]
For $d>\ell$ inclusion is impossible.
\end{enumerate}
\end{main}

Why look for components lying entirely over $t^\ell$? Return to
$xy=z^3$ and take $g=z^2$, up to a constant the Jacobian minor for
projection to $x,y$. The general arc from $E$ has $Q=t^4$. In our
deformation $Q=t^2(t-s)^2$, so its configuration belongs to a
larger family in which the polynomial varies. This is precisely
what disqualifies $E$ in (1).

In (2) we start with the marked expansion from $v$, allow
\emph{all} configurations at the other zeros and take the closure
as the zeros come together. We call this collision \emph{fusion}.
For $d=\ell$ we simply compare two closed sets in the same fiber.

Drinfeld \cite[Sections~3.1--3.2]{Dr} constructs the unmarked
scheme with moving polynomial, the two precisions and affine space
transitions for $N\ge3$. The exponent three is a power of $Q$,
so the number of coefficients retained grows with $\ell$.
The mark lets us detect components and compute specialization
across a jump in order. Sufficiently high ordinary jets already
force the incidence in (2). Theorem~\ref{thm:bound} bounds the
order by grouping the roots according to their rates of approach
to zero and counting each pair at most once.
Corollary~\ref{cor:uniformD} gives a second bound by lifting to a
smooth model. On a resolution of $g$, Section~\ref{sec:interp}
computes the collision by polynomial interpolation.

\subsection{Can one decide adjacency just by comparing valuations?}
The \emph{Nash order} is defined by reverse inclusion of maximal
divisorial sets. Its minimal elements over $\Sigma$ are the Nash
valuations \cite[Definitions 2.7 and 2.11, Remark 2.13]{BLM}.
The \emph{valuative order} $v\le_X w$ means that
$c_X(w)\subseteq c_X(v)$ and $v(h)\le w(h)$ for every nonzero
regular function near the generic point of $c_X(w)$. On an affine
chart it suffices to test its regular functions, since a denominator
nonvanishing at that point is a unit at both generic centers.
As we saw in the surface example,
\[
                 C_X(w)\subseteq C_X(v)\ \Longrightarrow\ v\le_X w .
\]
In particular, the minimal valuations for $\le_X$ among divisorial
valuations centered in $\Sigma$ are Nash. Denote them by $\MinVal(X)$.
De Fernex and Docampo \cite[Section~6.3]{dFD} raised the question
whether $\MinVal(X)$ and $\Ter(X)$ together account for all Nash
valuations. Bourqui, Langlois and Mourtada \cite[Theorem~1.3]{BLM}
gave examples outside their union. In Section~\ref{subsec:many}
we will see that even on a single isolated terminal hypersurface
the number missed by both criteria can be arbitrarily large.

Ishii \cite[Theorem 4.3]{Ish} showed that the converse fails even
on the affine plane. In her example the obstruction is a relation among
different coefficients of the arc.

A way to recover such relations is to evaluate a function on several
copies of the \emph{same} arc. For example, if
$x(\gamma(t))=a_2t^2+a_3t^3+\cdots$, then
\[
            x(\gamma(2t))-4x(\gamma(t))=4a_3t^3+\cdots .
\]
The coefficient $a_3$ is now visible in the leading term of a regular
function on $X^2$. In Section~\ref{sec:ishii} we exhibit a single
function on $X^2$ that reverses the inequality in Ishii's example.

For $k\ge1$ let $\gamma_v$ represent the generic point $\alpha_v$ and put
\begin{equation}\label{eval}
 v^{[k]}(P)=\ord_t P\big(\gamma_v(t),\gamma_v(2t),\ldots,\gamma_v(kt)\big)
 \qquad(P\in\C(X^k)^*).
\end{equation}
This is a divisorial valuation, intrinsic to $v$. It can also be
constructed directly on a smooth model by a weighted blowup along
the locus $(x,\ldots,x)$ with $x\in F$ when $v=pF$
(Lemma~\ref{lem:power}). In particular $v^{[1]}=v$.

How many copies suffice? For $v=pF$ and $w=qE$ take a projective
resolution $f:Y\to X$ carrying both primes over an affine chart.
Embed $Y$ over $X$ in $X\times\PP^N$. After clearing denominators,
a tuple $B=(B_0,\ldots,B_N)$ of regular functions gives the
projective coordinates of the inverse rational map. Thus
\[
 Y=\Bl_{\bb} X,\qquad \bb=(B_0,\ldots,B_N),\qquad
 L=\bb\OO_Y=\OO_Y(1).
\]
Choose $a\ge1$ bounding the projective degrees of equations cutting
out this graph scheme-theoretically. Choose $b\ge0$ so that global
sections of $T_Y\otimes L^b$ generate it at every point. Set $c=a+b$.
For any nonzero ideal $\mathfrak a$, $v(\mathfrak a)$ is the minimum order
of its generators.

\paragraph{\textit{Why a difference of orders occurs}}
At order $d$ on $\bb$ the lift has projective coordinates
$[t^{-d}B_0(\gamma):\cdots:t^{-d}B_N(\gamma)]$. A jump by $r$
gives them a common zero of order $r$. Interpolating from degree
$d$ leaves all $k$ samples available \emph{after} division by
$t^d$. Thus $r$ controls how many zeros we must remove.

\newpage
\begin{main}[The Nash order on Cartesian powers]\label{main:powers}
Let $v=pF$ and $w=qE$ be integral divisorial valuations over $X$.
\begin{enumerate}
\item We have
\[
 C_X(w)\subseteq C_X(v)\quad\Longleftrightarrow\quad
 v^{[k]}\le_{X^k}w^{[k]}\quad\text{for all }k\ge1 .
\]
\item In the above presentation set $r=w(\bb)-v(\bb)$. If $r<0$
inclusion is impossible. If $r\ge0$, set
$K_r=p(1+c+\cdots+c^r)$, with $K_0=p$.
Then for \emph{any single} $k\ge K_r$ we have
\[
 C_X(w)\subseteq C_X(v)\quad\Longleftrightarrow\quad
 v^{[k]}\le_{X^k}w^{[k]} .
\]
At $k=K_r$ this is a finite test of inclusions of valuation ideals,
the ideals of functions of order at least a given integer
(Corollary~\ref{cor:ideals}).
\item The Nash valuations are the minimal elements among primes
centered in $\Sigma$ for the order in~(1). It suffices to consider
the prime components over $\Sigma$ on one log resolution. A single
power suffices for the whole list.
\end{enumerate}
\end{main}

At $k=1$ the minimal members of the resolution list are exactly
$\MinVal(X)$. Indeed every divisorial valuation over $\Sigma$
dominates a Nash prime, since its arc family is contained in a
Nash component. At the common power in~(3) the minimal members
give $\Nash(X)$, with the primes on the power identified by their
original labels.

Only the bound depends on the presentation. Polynomial interpolation
generalizes the cancellation above. The proof in Section~\ref{sec:lift} either lifts the resulting
approximate family on a modification of its two-dimensional source
or removes one common zero. Keeping the first $p$ coefficients at
the mark at each stage gives $K_0=p$ and $K_r=p+cK_{r-1}$.

One may arrange $a=2,b=1$, giving $1,4,13,40,\ldots$ for primes
when $r=0,1,2,3,\ldots$ in that presentation. The change of
presentation can increase $r$ (Corollary~\ref{veronese}).
One can sometimes stop earlier.
At $k=\max(1,ar)$ the inequality already forces a chain
of rational curves of total $L$-degree at most $r$ in one fiber
of $f$, joining a geometric generic point of $E$ to $F$
(Theorem~\ref{main:chain}).

\subsection{How far must one truncate an ordinary arc?}\label{intro:jets}
When do inclusions among truncated families persist for arcs?

Write $\tau_m:X_\infty\to J_mX$ for truncation modulo $t^{m+1}$.
With $\ev_0$ denoting evaluation at zero on jets, put
\[
 N_m=\ev_0^{-1}(\Sigma),\qquad
 N_m^{\rm lift}=\overline{\tau_m(\pi_0^{-1}(\Sigma))},\qquad
 P_m(v)=\overline{\tau_m(C_X(v))}.
\]
Thus $N_m^{\rm lift}$ is the closure in $J_mX$ of the liftable
jets through $\Sigma$. Every failed inclusion of arc families is
witnessed on an affine chart by a polynomial in finitely many
coefficients. For a finite list some order therefore suffices. How can we find one?

\paragraph{\textit{The correspondence of de Fernex and Wang}}
For all sufficiently large $\ell$, de Fernex and Wang
\cite[Theorem 4 and Definition 5]{dFW} associate to a Nash component
$C$ the unique irreducible component of $N_\ell$ containing $\tau_\ell(C)$.
The correspondence is injective. They call its image the components
\emph{of arc type}. It can be a proper subset, although they prove
bijectivity for isolated higher compound Du Val singularities
\cite[Theorem 34]{dFW}.

Their threshold is $\ell\ge\mu+\nu$, where $\mu$ is the largest
Jacobian order at a generic Nash arc and $\nu\ge\mu$ is chosen so
that the $\nu$-jets of these generic points are distinct and none
specializes to another. To use this correspondence to \emph{find}
the Nash components one would like to choose such a level and
recognize the image without knowing those generic points.
We compute such a level from one resolution, select the image by
projection and decide inclusions even between non-Nash families.
Recall that the Jacobian ideal $\Jac_X$ is generated locally by
the Jacobian minors of size equal to the codimension of $X$ in
a smooth ambient variety.

\newpage
\begin{main}[Effective ordinary jet determination]\label{main:jets}
Work on an affine chart with the presentation of
Theorem~\ref{main:powers}.
\begin{enumerate}
\item For $v=pF$, $w=qE$ put $d=v(\bb)$ and $r=w(\bb)-d$.
If $r\ge0$, then for every
\[
                  m\ge d+K_r-1=d+p\sum_{j=0}^{r}c^j-1
\]
one has
\[
   C_X(w)\subseteq C_X(v)
   \quad\Longleftrightarrow\quad P_m(w)\subseteq P_m(v).
\]
If $r<0$, already $m=w(\bb)$ detects noninclusion.
\item Suppose $\Sigma\ne\varnothing$ and $Y\to X$ is a log resolution of its ideal.
For the prime components $E_i$ over $\Sigma$ put
\[
 d_-=\min_i E_i(\bb),\qquad d_+=\max_i E_i(\bb),\qquad
 m_0=d_-+\sum_{j=1}^{d_+-d_-}c^j .
\]
For every $m\ge m_0$ all inclusions among the $C_X(E_i)$ are
detected at order $m$. The map $C\mapsto\overline{\tau_m(C)}$
identifies the Nash components with the irreducible components of
$N_m^{\rm lift}$. These are exactly the maximal $P_m(E_i)$.
\item In (2) put $e=\max_i E_i(\Jac_X)$ and take $m\ge\max\{e,m_0\}$. Consider
the irreducible components of $N_{m+e}$ of generic Jacobian order
at most $e$. Project each to $N_m$ and take the closure of its
image. Retain those components whose projected closures are maximal
under inclusion.
These are precisely the components of arc type, one for each
component of $N_m^{\rm lift}$.
\end{enumerate}
\end{main}

The extra $e$ coefficients in (3) ensure liftability after projection.
Maximality is tested \emph{after} projection because distinct
components upstairs can then give nested image closures.
Only the two numbers $m_0,e$ are needed from the resolution for this
calculation on $X$. To label the output by divisors one can match it
with the $P_m(E_i)$ computed on $Y$.

There are two ways to obtain a sufficient order. The moving zeros
of Theorem~\ref{main:finite} give a bound from equations
(Corollary~\ref{cor:ordinarybound}). For the bound in
Theorem~\ref{main:jets}, the key observation is that $K_r$ evaluations
in Theorem~\ref{main:powers} test equations in the first $K_r$
coefficients of both $\gamma$ and $t^{-d}B(\gamma)$. An ordinary
jet through degree $d+K_r-1$ records both lists. In
Section~\ref{subsec:common} we use Proposition~\ref{prop:finite-lifting}
to prove Theorems~\ref{main:powers}(2) and~\ref{main:jets}(1) together.
Section~\ref{subsec:ordinary} proves the rest of Theorem~\ref{main:jets}
and explains how to use either bound.

\subsection{Which valuations does a minimal model detect?}\label{intro:minimal}
Return now to the first inclusion in \eqref{eq:dFD}. From here to
the end of the introduction suppose that $X$ is normal and singular.
We will measure how far a prime divisor is from occurring on a
minimal model. The same number will measure how many times a family
of arcs can specialize.

Recall that a normal variety $T$ is $\Q$-Gorenstein if some positive
multiple of its canonical divisor $K_T$ is Cartier. The \emph{log
discrepancy} of a prime $E$ on a smooth model $h:W\to T$ is
\[
           A_T(E)=1+\ord_E(K_W-h^*K_T).
\]
Thus a divisor on $T$ has value one, and blowing up a smooth center
of codimension $j$ in a smooth variety gives value $j$. For a
multiple put $A_T(qE)=qA_T(E)$. The singularities of $T$ are
\emph{canonical} if $A_T(E)\ge1$ for every exceptional prime over
$T$, and \emph{terminal} if all these inequalities are strict.
Here a prime is exceptional over $T$ if its center has codimension
at least two.

The canonical divisor of $X$ need not be $\Q$-Cartier. Over an
affine chart take a projective birational morphism $f:T\to X$,
isomorphic over the smooth locus, with $T$ terminal and $K_T$ of
nonnegative degree on every contracted curve. This is a relative
minimal model. Put
\[
 Z=(f^{-1}\Sigma)_{\red},\qquad \Arel(E)=A_T(E).
\]
The number $\Arel(E)$ is independent of the model and of the
affine neighborhood of the generic point of $c_X(E)$. For
sufficiently divisible $m$ one can compute it on the restriction
of the original resolution $V\to X$ to this chart by
\[
 \Arel(E)=1+\frac1m\min_{0\ne\sigma\in H^0(V,mK_V)}
                                         \ord_E(\sigma)
\]
(Proposition~\ref{prop:rel}). If $X$ is canonical, $\Arel=A_X$.

For primes centered in $\Sigma$, terminality of $T$ gives
\[
             E\in\Ter(X)\quad\Longleftrightarrow\quad\Arel(E)=1 .
\]
Indeed a prime of value one must be a divisor on $T$, and such a
divisor over $\Sigma$ is exceptional over $X$. The theorem of
de Fernex and Docampo says that value one suffices for Nashness.
What happens between one and two? What happens at two?

\subsection{What does one strict inclusion cost?}
Suppose $C_X(E)$ lies strictly inside a Nash component $C_X(F)$.
We claim that the log discrepancy increases by at least one in
passing from $F$ to $E$. Even when the discrepancies are fractional
the full unit is necessary. More generally, each intermediate strict
specialization contributes at least one.

\begin{main}[Discrepancy under specialization]\label{main:jump}
Let $T\to X$ be a projective birational model with canonical
singularities. Suppose $K_T$ is semiample over $X$, meaning that
a positive Cartier multiple is generated by sections locally over $X$.
If $C_X(w)\subsetneq C_X(v)$, then
\[
      A_T(w)-A_T(v)\ \ge\
           \dim\OO_{C_X(v),\alpha_w}\ \ge\ 1 .
\]
This applies to a relative terminal minimal model of a resolution,
and to $T=X$ when $X$ is canonical.
\end{main}

The dimension is the supremum of lengths of chains of strict
specializations between the two generic points. A related estimate
is known for the \emph{Mather log discrepancy} $\widehat A_X(E)$,
defined as one plus the least order along $E$ of the pullback of a
local top differential on $X$ \cite[Theorem 10.1 and Corollary 11.7]{CDD}.
Even on a normal local complete intersection, $\widehat A_X$ includes
the order of the Jacobian ideal in addition to $A_X$. This extra order
can increase under specialization. Subtracting it from the known
estimate would lose control of the difference.

\paragraph{\textit{Two ways of ruling out an inclusion}}
De Fernex and Docampo \cite[Sections~1.1 and~5]{dFD} start with
a putative specialization to a divisor on $T$. They represent it
by a wedge, resolve the rational lift of this two-parameter family
to $T$ and use relative nefness and negativity to contradict
transversality to the divisor.

Our proof works with both primes on higher models. We count dimensions
before and after the collision in Theorem~\ref{main:finite}. At each
additional root a contact of order $b$ along a divisor $G$ imposes
conditions, but the root itself has one free parameter. Measuring
orders with a suitable pluricanonical form makes the contribution
of a root with this single contact at least $bA_T(G)-1$.
Canonicity makes this nonnegative. The strict specialization still
costs one dimension. Proposition~\ref{prop:chain} gives the count
for several contacts at each root.

\subsection{Which primes must be Nash?}
For a prime $E$ centered in $\Sigma$, any strictly containing Nash
family comes from a prime on our resolution. Its log discrepancy is
at most $\Arel(E)-1$. Put
\[
 \murel=\min_{c_X(F)\subseteq\Sigma}\Arel(F).
\]
All primes centered in the singular locus enter the minimum, since
a containing family can have larger center.

\newpage
\begin{main}[Beyond terminal valuations]\label{main:nash}
Let $E$ be a prime divisor centered in $\Sigma$.
\begin{enumerate}
\item Every $E$ with $\Arel(E)<\murel+1$ is Nash. In particular
this holds if $\Arel(E)<2$. If $\Arel(E)=2$, then
\[
 E\in\Nash(X)\quad\Longleftrightarrow\quad
 C_X(E)\not\subseteq C_X(D)\quad\text{for every }D\in\Ter(X).
\]
\item On a terminal $X$ every $E$ with $A_X(E)\le2$ is Nash.
On a canonical $X$ every $E$ with $A_X(E)<\mu+1$ is Nash,
where $\mu$ is the minimum log discrepancy over $\Sigma$.
\item For any model $T$ as in Theorem~\ref{main:jump} it suffices
that $A_T(E)<1+A_T(F)$ for every other prime $F$ over $\Sigma$ on
one log resolution satisfying both $F\le_X E$ and
$\widehat A_X(F)<\widehat A_X(E)$.
In particular $A_T(E)<2$ suffices.
\end{enumerate}
\end{main}

The first part recovers \cite[Theorem~1.1]{dFD} at value one.
At value two the same terminal valuations are the only possible
obstructions. In the example of Section~\ref{sec:openingexample},
both minimal curves have value one and the new curve has value two.
Both obstructions occur. Whenever $\Ter(X)$ is empty, every prime
of value two over $\Sigma$ is Nash.

For larger values the same observation reduces the number of
comparisons. Choose $k$ as in Theorem~\ref{main:powers}(3).
For each $E_i$ on the resolution one has
\[
 E_i\in\Nash(X)\quad\Longleftrightarrow\quad
 E_j^{[k]}\nleq_{X^k} E_i^{[k]}
 \quad\text{for each }E_j\text{ with }\Arel(E_j)\le\Arel(E_i)-1.
\]
We give the corresponding procedure with ordinary jets in
Corollary~\ref{cor:combined}. In low dimension there are few
discrepancy values to consider.

\subsection{Surfaces and threefolds}
On a surface, $T$ is the minimal resolution. In dimension three
there are two additional sources of candidates. A curve component
of $Z$ gives a divisor by blowing it up at its generic point.
A singular point of $T$ can itself contribute several families of
arcs. Lemma~\ref{lem:modellist} gives the list on $T$. Which of
these families remain maximal after projection to $X$?

\begin{main}[Surfaces and threefolds]\label{main:dim}
For a normal surface the Nash valuations are exactly the exceptional
curves of the minimal resolution. For a normal threefold the following
procedure gives precisely the Nash valuations.
\begin{enumerate}
\item Keep every surface component of $Z$ and every prime centered
at a singular point of $T$ in $Z$ with $A_T<2$.
\item Consider the ordinary blowup prime of each curve component of
$Z$ and the primes of $A_T=2$ centered at the singular points of $T$
in $Z$. Keep such a prime $E$ precisely when no surface component
$D$ of $Z$ satisfies $C_X(E)\subseteq C_X(D)$. By Theorem~\ref{main:powers}
the inclusion is equivalent to $D^{[k]}\le_{X^k}E^{[k]}$ at the indicated power.
\end{enumerate}
One log resolution of $\Sing T$ gives the lists at points. In particular,
on a terminal threefold,
\[
          E\text{ is Nash}\quad\Longleftrightarrow\quad
          c_X(E)\subseteq\Sigma\ \text{ and }\ A_X(E)\le2 .
\]
\end{main}

For the last assertion take $T=X$. Then $Z$ has no surface
components. On the original resolution of any normal threefold
the rule is to keep the candidates with
$A_T<2$, discard those with $A_T>2$, and compare those of value
two only against those of value one. Any of Theorems~\ref{main:finite}--\ref{main:jets}
decides these comparisons (Corollary~\ref{cor:matrix}). In particular, for \emph{any} normal threefold with
$\Ter(X)=\varnothing$ the single inequality $\Arel(E)\le2$ is
necessary and sufficient over $\Sigma$. When the relative
canonical model is terminal and $\Q$-factorial, meaning that each Weil divisor has
a positive Cartier multiple, incidence of centers on that model
decides the remaining comparisons (Corollary~\ref{cor:ample}).

This recovers the surface theorem of Fern\'andez de Bobadilla and
Pe Pereira \cite{FdBPP}. For threefolds, Johnson--Koll\'ar \cite{JK}
and Chen \cite{Chen} describe the families for types $\mathrm{cA}$
and $\mathrm{cA}/r$. Lin \cite{Lin} treats primes of minimal
discrepancy for type $\mathrm{cAx}/2$ and asks more generally
whether discrepancy at most one suffices at a terminal threefold
point. Our convention is $A_X=1+a_X$, where $a_X$ is the discrepancy
in \cite{Lin}. Theorem~\ref{main:dim} gives both directions, including
the sufficiency in \cite[Conjectures 1.3 and 1.4]{Lin} for primes
centered at the singular point.

The role of the components of $Z$ is especially simple in another
case. Suppose $T$ is smooth and $Z$ is pure of codimension $c$.
Then every component gives one Nash prime, obtained by blowing it up
at its generic point if $c>1$. These are all the essential valuations
(Corollary~\ref{cor:pure}). The case $c=1$ is the observation following
\cite[Corollary~1.2]{dFD}. For $c>1$ there are no terminal valuations.

\subsection{Complete intersections in arbitrary dimension}
At an isolated singular point $p$ of a canonical variety $X$,
Theorem~\ref{main:nash} says that every divisor computing
$\mld_p(X)$ is Nash. Here $\mld_p(X)$ is the minimum of $A_X$
over primes centered at $p$. When is the converse true?

Let $n=\dim X$ and let $c=\dim T_pX-n$ be the \emph{embedding
codimension}. Suppose $X$ is a local complete intersection at $p$,
so in a minimal smooth ambient space of dimension $n+c$ it is
locally defined by $c$ equations. De Fernex and Wang
\cite[Proposition~16 and Definition~17]{dFW} show that
$c\le n-\mld_p(X)$ and call the embedding codimension
\emph{maximal} when equality holds.

\begin{main}[Maximal embedding codimension]\label{main:maximal}
Let $p$ be an isolated canonical local complete intersection
singularity of dimension $n$ and embedding codimension $c$ with
$\mld_p(X)=n-c$.
\begin{enumerate}
\item A prime $E$ centered at $p$ is Nash if and only if
$A_X(E)=n-c$.
\item At every order $m$, each irreducible component of the scheme
of $m$-jets centered at $p$ contains $P_m(E)$ for some such prime.
For $m\ge e+\max\{e,m_0\}$, with the numbers of
Theorem~\ref{main:jets} computed near $p$, the relation
$P_m(E)\subseteq D$ defines a bijection between these primes $E$
and the components $D$ of the jet fiber.
\end{enumerate}
\end{main}

The first assertion follows once we prove the upper bound
$A_X(E)\le n-c$ for Nash primes (Proposition~\ref{p:weight}).
The second uses inversion of adjunction as in \cite{dFW}. The
bijection concerns components of the full jet fiber. Even in the
bijective range $P_m(E)$ has positive codimension in $D$, equal to
$E(\Jac_X)$ (Proposition~\ref{prop:jetcodim}). Thus a general jet
of $D$ does not lift to an arc.

At $n-c=1$ the singularity is higher Du Val, and the minimizing
primes are exactly the terminal valuations. This recovers
\cite[Theorem~28 and Corollary~29]{dFW}. At $n-c>1$ the germ is
terminal and $\Ter(X)$ is empty. This includes isolated compound
Du Val points in dimension at least three, hypersurface double
points whose general surface section is Du Val. More generally
it includes the isolated higher compound Du Val points with
$\mld_p(X)>1$, obtained when a general linear section through $p$
of suitable dimension is higher Du Val \cite[Propositions~31 and~33]{dFW}.

Here the difference between the two criteria occurs in a specific
step of \cite[proof of Theorem~34, p.~135]{dFW}. From a component
of the jet fiber the authors obtain a family $W=C_X(E)$ for a
minimizing prime. Since \cite[Theorem~1.1]{dFD} does not apply,
they pass to a Nash component containing $W$ and control its jets
by taking sections. Theorem~\ref{main:nash} shows that $W$ itself
is a Nash component. This gives a shorter argument and applies
without the assumption on general sections.

\subsection{The first new possibility in dimension four}
For a terminal variety Theorem~\ref{main:nash} settles the question
up to log discrepancy two. Is a larger value compatible with
maximality of the arc family? In dimension three the answer is no.
In dimension four the center matters even for hypersurfaces.

Theorem~\ref{main:maximal} already describes the isolated compound
Du Val points. We show that these are the only centers of Nash
primes of log discrepancy three on a terminal complete intersection
fourfold.

\newpage
\begin{main}[Terminal local complete intersection fourfolds]\label{main:lci}
Let $X$ be a terminal local complete intersection fourfold. A prime
$E$ over the singular locus is Nash if and only if
\begin{enumerate}
\item $A_X(E)=2$, or
\item $A_X(E)=3$ and $c_X(E)$ is an isolated compound Du Val point.
\end{enumerate}
\end{main}

The word \emph{isolated} is essential. Suppose a double point lies
on a curve of singularities. The center of an arc can now be allowed
to move along the curve. In the proof this adds one parameter to
the deformations and lowers the upper bound for the log discrepancy
from three to two.

To pass to a quotient, one must also keep track of the parameter
of an arc. Let $U\to X$ be a finite Galois cover of normal varieties,
\'etale in codimension one. Such a cover is called \emph{quasi-\'etale}.
A normalized extension of $E$ to $\C(U)$ restricts to $r\ord_E$
on $\C(X)$. This integer $r$ is its \emph{ramification index}.
All extensions are conjugate. After extending the coefficient field,
lifting the generic arc requires the substitution $t=s^r$.
We call $E$ \emph{unramified} if $r=1$. For a center $C$ write
$\mld_{\eta_C}(X)$ for the minimum of $A_X$ over primes whose
center is exactly $C$.

\begin{main}[Fourfolds with a local complete intersection cover]\label{main:cover}
Let $X$ be a terminal fourfold and $E$ a prime with center
$C\subseteq\Sing X$. Suppose that near the generic point of $C$
there is a finite quasi-\'etale Galois cover $U\to X$ with $U$
a local complete intersection. If $E$ is Nash, then $A_X(E)\le3$.
If $E$ is Nash and $r>1$, then
\[
               A_X(E)+\mld_{\eta_C}(X)\le4-\dim C .
\]
If $X$ is Gorenstein, equivalently here if $K_X$ is Cartier,
then $E$ is Nash if and only if
\begin{enumerate}
\item $A_X(E)=2$, or
\item $A_X(E)=3$, $E$ is unramified and its extensions are
centered at isolated cDV points of $U$.
\end{enumerate}
\end{main}

\paragraph{\textit{The upper bounds}}
Sections~\ref{sec:estimate}--\ref{sec:cover} count the independent
coefficients of a generic arc in two ways. The defining equations
allow a certain number of deformations. If the family is maximal,
it must already account for them all. On the other hand, lifting
the arc to a resolution gives an upper bound on the same number
by differentiating the resolution map. The larger the discrepancy,
the more coefficients are lost in this map.

When $r>1$, the change $s\mapsto\exp(2\pi\sqrt{-1}/r)s$ acts on
the lift by a covering transformation $h$, its \emph{monodromy}.
Reparametrizing by $s\mapsto s^{r-1}$ gives the inverse monodromy.
Adding the two coefficient counts eliminates the individual
characters and gives the inequality in Theorem~\ref{main:cover}.
The same argument on the local cover making the canonical divisor
Cartier gives the upper bound in Theorem~\ref{main:dim}.
For inversion of adjunction for semi-invariant complete intersections
see Nakamura--Shibata \cite{NS}.

\paragraph{\textit{The limits of a discrepancy criterion}}
On every terminal fourfold a prime centered along a curve in
$\Sing X$ is Nash exactly when $A_X(E)\le2$
(Corollary~\ref{c:generic}). At a closed point admitting the cover
of Theorem~\ref{main:cover}, in arbitrary index only the interval
$2<A_X(E)\le3$ can require comparisons. For every rational number
in this interval, Proposition~\ref{prop:fullrange} exhibits two primes
of that log discrepancy over the same isolated terminal point, exactly
one of them Nash. At three the point can even be Gorenstein.

Theorem~\ref{t:relative} gives the procedure for arbitrary normal
fourfolds. The finite comparison always applies. We leave open
whether the upper bound three for ordinary log discrepancy holds at
every closed terminal fourfold point without the cover hypothesis.
In this generality Corollary~\ref{c:mj} bounds the Mather log
discrepancy minus the order of the Jacobian ideal.

\clearpage
\subsection{Organization and further consequences}
The two methods admit independent proofs.
\begin{itemize}
\item \emph{To find all components at once}, use the fixed polynomial
criterion in Section~\ref{sec:order}. Sections~\ref{sec:finite}
and~\ref{sec:bound} construct the space and prove the closure formula.
Section~\ref{sec:interp} computes this closure on a resolution.
\item \emph{To compare two divisors}, start in Section~\ref{sec:powers}.
Section~\ref{sec:lift} bounds the number of copies of $X$.
Section~\ref{subsec:procedure} applies the test to the full list.
\item \emph{To compute with ordinary jets}, see Sections~\ref{subsec:common}
and~\ref{subsec:ordinary} for the proof of Theorem~\ref{main:jets}.
Sections~\ref{subsec:quartic} and~\ref{subsec:longjets} explain why
liftability and the choice of order both matter.
\item \emph{To go beyond terminal valuations}, Section~\ref{sec:jump}
proves Theorems~\ref{main:jump} and~\ref{main:nash} and combines them
with the finite tests. Section~\ref{sec:estimate} proves
Theorem~\ref{main:maximal}. Sections~\ref{sec:lci}--\ref{sec:normal}
treat dimensions two through four. Section~\ref{sec:example} compares
the criteria on terminal singularities.
\end{itemize}

Keeping track of the individual contacts in the proof of
Theorem~\ref{main:jump} gives an integral obstruction in
Section~\ref{sec:sum}. For instance, on a normal $\Q$-Gorenstein
variety the discrepancy $A_X(E)-1$ of a non-Nash prime over
$\Sigma$ is a sum of discrepancies of Nash primes plus a positive
integer. Given finitely many integral $\Q$-Cartier Weil divisors,
one can choose the primes to satisfy simultaneous congruences for them.

The last two sections illustrate how the criteria can simplify.
For a normal affine cone in its standard grading with singular
vertex, the degree valuation is Nash precisely when the lines
meeting the singular locus of its projectivization fail to cover
the projectivization (Theorem~\ref{thm:cone}). For a finite linear
group without pseudoreflections, write each eigenvalue as
$\exp(2\pi\sqrt{-1}\,a)$ with $0\le a<1$. The sum of the $a$'s
is the \emph{age} of the element. If the minimum nonidentity age
is $\mu\ge1$, each nonidentity conjugacy class of age $<2\mu$
gives a distinct Nash valuation on the quotient
(Theorem~\ref{thm:age}).

\subsection*{AI use}
This article is part of research guided by N.~Budur. The text and arguments are AI-generated and have
not been verified by a human. 

\subsection*{Acknowledgement}
The project acknowledges support from the grants
KU Leuven Methusalem METH/21/03, FWO G0B3123N, FWO G021127N.

\tableofcontents
\clearpage

\section{Keeping track of the other zeros}\label{sec:finite}

For $g=t(t-s)$ the order at zero jumps from one to two at
$s=0$. Counting all zeros with multiplicity gives two throughout.
For a family of maps to $X$ we can also keep the expansions of the
maps at these zeros. We construct a scheme of finite type that
records these data and determine how many coefficients distinguish
a divisorial family among arcs of fixed $g$-order.

\subsection{The choice of the function}
The useful feature of $g$ will be that, away from its zeros, we can
solve the equations of $X$ locally in terms of $n$ coordinates.
Write
\[
 X=\Spec A,\qquad A=\C[y_1,\ldots,y_n,u_1,\ldots,u_c]/I
\]
with $\pi=(y_1,\ldots,y_n)$ generically \'etale. Choose a column
$F=(F_1,\ldots,F_c)^{\mathsf t}$ of elements of $I$ for which
$J=\partial F/\partial u$ has determinant $H$ nonzero at the generic
point of $X$. There the $F_i$ generate $I$, so clearing denominators
gives a polynomial $b$ nonzero on $X$ with $bI\subseteq(F)$.
Put $g=bH$. Over $X_g$ the equations $F=0$ suffice and the
projection $\pi$ is \'etale. Multiplying $b$ by any polynomial
nonzero on $X$ allows us to make $g$ vanish on additional prescribed
proper closed subsets. When $c=0$ take $H=1$ and omit conditions
involving $F$ or $u$.

\subsection{Configurations and the mark}
Let $Q\in R[t]$ be monic of degree $\ell>0$ over a $\C$-algebra $R$.
To expand simultaneously at all the zeros of $Q$, use the completion
\[
        O_Q=\varprojlim_a R[t]/(Q^a)=R[[z]][t]/(Q(t)-z).
\]
The right hand side is free over $R[[z]]$ with basis
$1,t,\ldots,t^{\ell-1}$, so $Q$ is a nonzerodivisor.
A \emph{configuration} consists of $Q$ and a map of $\C$-algebras
$A\to O_Q$ taking $g$ to $Q$ times a unit. Over an algebraically
closed field, the Chinese remainder theorem identifies this map
with one arc at each distinct root of $Q$. Its $g$-order is the
multiplicity of that root. Thus $Q=t(t-s)$ with $s\ne0$ records two arcs of order one,
whereas $Q=t^2$ records one arc of order two.

We \emph{mark} a configuration by requiring $Q(0)=0$. Restriction to
the mark gives an arc over $R$ via $O_Q\to R[[t]]$, since
$(Q^a)\subseteq(t^a)$. We now construct the finite type schemes in
Theorem~\ref{main:finite}, following
\cite[Proposition 3.1.2 and Lemma 3.2.2]{Dr}.

\subsection{Why two different precisions suffice}
To lift approximations we will prescribe $y$ and solve for $u$ by
Newton iteration. The inverse Jacobian $J^{-1}=b\adj(J)/g$ can
cost one power of $Q$. This explains both the difference in
precision and the extra equation involving the adjugate below.

For $N\ge3$ keep $Q$, $y$ modulo $Q^N$ and $u$ modulo $Q^{N-1}$.
On the polynomial representatives of the remainders impose
\begin{equation}\label{eq:finite}
 \begin{gathered}
 I=0\bmod Q^{N-1},\qquad b\adj(J)F=0\bmod Q^N,\\
 g=0\bmod Q,\qquad g/Q\text{ invertible modulo }Q .
 \end{gathered}
\end{equation}
All congruences are polynomial equations in the coefficients by
monic division. For the last condition take the quotient in monic
division by $Q$ and require the determinant of multiplication by
this quotient on $R[t]/(Q)$ to be a unit. Denote the resulting
scheme and its closed subschemes by
\[
 \calL_{\ell,N}\ \supseteq\
 \calM_{\ell,N}=\{Q(0)=0\}\ \supseteq\
 \calF_{\ell,N}=\{Q=t^\ell\}.
\]
Thus $\calM_{\ell,N}$ is the marked scheme and $\calF_{\ell,N}$ its
fiber with all zeros at the mark. Write $\ev_0$ for evaluation at the
mark and $q_N$ for truncation from exact configurations, with the
degree understood.

\begin{lem}[Lifting configurations]\label{lem:newton}
The solutions of \eqref{eq:finite} are precisely the truncations of
exact configurations. The transition maps from $N+1$ to $N$ are
trivial affine bundles of rank $n\ell$. The projection to
$(Q,y\bmod Q^N)$ is quasi-finite. All constructions factor over
coprime polynomials.
\end{lem}
\begin{proof}
Fix a lift of $y$ to $O_Q$. We first check that we may use any
representatives for the given truncations. Suppose $x=(y,u)$,
$x'=(y',u')$ agree to the two stated precisions and $Q\mid g(x)$.
Taylor expansion at $x'$ gives
\begin{equation}\label{eq:taylorg}
 b(x')\adj(J(x'))\big(F(x')-F(x)\big)
 \equiv g(x')(u'-u)\equiv0 \pmod{Q^N}.
\end{equation}
Indeed $2(N-1)\ge N$ and $Q\mid g(x')$. If $F(x)$ vanishes
modulo $Q^{N-1}$, the change in $b\adj(J)$ multiplied by $F(x)$
also vanishes modulo $Q^N$. The unit test uses only $g$ modulo
$Q^2$. This proves independence of representatives and shows that
every exact configuration satisfies \eqref{eq:finite}.

Conversely, start with a solution of \eqref{eq:finite}. In
$O_Q[1/Q]$ the matrix $J$ is invertible, and the adjugate
equation puts the correction $-J^{-1}F$ in $(Q^{N-1})$. A correction
of order $k\ge2$ preserves the unit test and leaves an error in
$(Q^{2k})$, so the next correction has order at least $2k-1>k$.
Thus Newton iteration converges to a solution of $F=0$. Since
$bH=g$ is a nonzerodivisor and $bI\subseteq(F)$, this solves
$I=0$. Two such solutions for the same $y$ agreeing in $u$ modulo
$Q^k$, $k\ge2$, agree modulo $Q^{2k-1}$ by the same Taylor estimate after multiplying by $J^{-1}$.
Hence the lift is unique once $y$ is fixed.

The next level therefore adds just the $n\ell$ coefficients of
$y$ in the next power of $Q$. This identification is regular,
since each finite stage uses only polynomial operations and
inversion of units in finite free algebras. For quasi-finiteness
fix one exact lift of $y$ over a geometric point of the target.
At each root the generic point of a possible arc lies in a fiber
of the \'etale map $X_g\to\A^n$ over a Laurent series field.
There are finitely many choices, each determining the arc by
separatedness. Coprime factors separate by the Chinese remainder
theorem.
\end{proof}

It follows that the space of exact configurations is the product
of $\calL_{\ell,N}$ with an affine space in countably many
coordinates, the remaining coefficients of $y$. Over $Q=t^\ell$
this identifies $\{\ord_t g=\ell\}$ in $X_\infty$ with the
corresponding product over $\calF_{\ell,N}$. On the marked scheme,
if $\ord_0Q=d\ge1$, write $Q=t^dP$ with $P(0)\ne0$. Factorization gives
\[
 \{\ord_0 Q=d\}\simeq
 \calF_{d,N}\times\left.\calL_{\ell-d,N}\right|_{P(0)\ne0}.
\]
The map $r_{\ell d}$ in Theorem~\ref{main:finite} is projection to
the first factor. The second factor is a point if $d=\ell$.

\subsection{Recognizing a divisorial family at fixed order}
For $v(g)=d>0$ put
$D_{v,N}=\overline{\{q_N(\alpha_v)\}}\subseteq\calF_{d,N}$.
When does membership in $D_{v,N}$ impose all the conditions
defining $C_X(v)$ at order $d$? The preceding product description
suggests comparing dimensions. If the dimension of $D_{v,N}$ grows
by $nd$ at each subsequent step, every new coefficient is free.

For the dimension calculation, take a log resolution $f:V\to X$ of
$g$ carrying the required valuations and isomorphic over $X_g$. To
arrange this, start with a model carrying the valuations, include
in $g$ a factor vanishing on the image of its nonisomorphism locus,
then resolve the pullback of $g$. Put
\[
 G=(\divi_V g)_{\red}=\bigcup G_i,\qquad
 d_i=\ord_{G_i}g,\quad e_i=\ord_{G_i}(f^*\Omega),\quad
 \Omega=dy_1\wedge\cdots\wedge dy_n .
\]
The $e_i$ account for all zeros of the Jacobian determinant of
$\pi f$. A contact vector $(k_i)$ specifies the orders of the
local equations of $G_i$ along an arc on $V$. Its center lies on
precisely the divisors with $k_i>0$. We work over one connected
component of this locally closed stratum of centers.

\begin{lem}[Contact dimensions]\label{lem:level}
Take $N\ge3$ with $N>\max_i(e_i/d_i)$. For a fixed root of
multiplicity $l=\sum_i k_i d_i>0$, the image in the finite factor
of any nonempty stratum of arcs having contacts $k_i$ on $V$
has dimension
\begin{equation}\label{eq:dim}
                 nNl-\sum_i k_i(1+e_i).
\end{equation}
At distinct roots the dimensions add, with one additional dimension
for each free position. In particular, if $v=q\ord_{G_i}$ and
$d=v(g)$, then $\dim D_{v,N}=nNd-q(1+e_i)$ and the closures
$D_{v,N}$ pull back exactly at every subsequent level.
\end{lem}
\begin{proof}
Translate the root to zero and put $p=Nl$. In normal crossings
coordinates, each contact $k_i$ forces the first $k_i$ coefficients
of one coordinate to vanish and the next to be nonzero. Thus these
jets modulo $t^p$ form a smooth stratum of dimension $np-\sum_i k_i$,
and all lift to arcs. By quasi-finiteness in Lemma~\ref{lem:newton}
it suffices to find the dimension of their image in the $y$-jets.

The determinant of the differential of $\pi f$ along such an arc
has order $e=\sum_i k_i e_i$. Its elementary divisors have exponents
summing to $e$, and
\[
 p-e=\sum_i k_i(Nd_i-e_i)\ \ge\ \sum_i k_i\ \ge\ \max_i k_i .
\]
Thus modulo $t^p$ its kernel has dimension $e$ and lies in
$(t^{p-e})$. In particular the entire kernel is tangent to the
contact stratum. Subtracting $e$ gives \eqref{eq:dim} by the
generic rank theorem in characteristic zero. For several roots
we may label them by a finite choice and use factorization.

For one divisor the inverse image of $D_{v,N}$ at the next level
is irreducible by Lemma~\ref{lem:newton}. It contains $D_{v,N+1}$
and both have dimension $n(N+1)d-q(1+e_i)$, so they agree.
\end{proof}

Every polynomial relation among arc coefficients can be tested
at a finite level. The pullback assertion therefore gives
\begin{equation}\label{eq:fixed-order-family}
        q_N^{-1}(D_{v,N})=C_X(v)\cap\{\ord_t g=d\}.
\end{equation}
One can arrange $N=3$ in the lemma by replacing $g$ by a sufficiently
high power, at the expense of increasing the degrees $d_i$.

\begin{rem}\label{rem:generic}
For a single valuation $qE$ take a smooth model $f:V\to X$
carrying $E$. Write $d_E=E(g)>0$, $d=qd_E$ and
$e_E=\ord_E f^*\Omega$. Near the generic point of $E$ choose a
local equation $z$ of $E$ and a generator $\omega$ of $K_V$.
Shrink the chart so that $E$ is smooth there and
\[
           f^*g=z^{d_E}\epsilon,\qquad
           f^*\Omega=z^{e_E}\epsilon'\omega
\]
with $\epsilon,\epsilon'$ units. Contact $q$ with $E$ on this chart
now forces $g$-order exactly $d$. For every $N\ge3$, the image of
these contact jets modulo $t^{Nd}$ has closure $D_{qE,N}$, since
they lift to arcs and the restriction to this open preserves the
generic arc. For \eqref{eq:fixed-order-family} it suffices that
$Nd_E>e_E$, by the one-contact calculation above. There is no
need to resolve $g$ elsewhere.
\end{rem}

\section{Ordinary jets and collisions of zeros}\label{sec:bound}

Theorem~\ref{main:jets} gives a sufficient jet order in terms of
a resolution. We first give a different bound, using equations for the
family at the mark. The proof will also give the closure formula
needed for Theorem~\ref{main:finite}.

\subsection{Why two kinds of truncation matter}\label{subsec:quartic}

We begin with a concrete case of the cone construction in
\cite[Example 12]{dFW}. It explains why one might want to compute
with the image of the arc space in $J_mX$ even when the equations
of $J_mX$ itself are particularly simple.

\begin{example}[Extra components at arbitrarily high orders]\label{ex:quartic}
Let $X\subset\A^3$ have equation $x^4+y^4+z^4=0$. The plane
quartic is smooth and irreducible, and the cone has an isolated
singularity at its vertex. It is normal by the hypersurface
criterion. Blowing up the vertex gives the total space of
$\OO(-1)$ on the quartic, with a single exceptional curve.
Thus there is just one Nash component and $N_m^{\rm lift}$ is
irreducible for every $m$.

Take $m=4r-1$ with $r\ge2$. The order of a jet is the minimum
of the orders of its coordinates. The open set of order-one jets
through the vertex consists of triples $t u(t)$, with $u(0)\ne0$
and $u$ taken modulo $t^m$. The equation on $u$ holds modulo
$t^{m-3}$. Its first $m-3$ coefficient vectors describe a jet on
the smooth punctured cone. The last three vectors are free.
Thus this open set is nonempty and irreducible of dimension
\[
                        2(m-3)+9=8r+1.
\]
Triples divisible by $t^r$ satisfy the equation
automatically modulo $t^{m+1}$. They form a closed linear subspace
of dimension $3(m+1-r)=9r$. As $9r>8r+1$, the open set cannot be
dense in $N_m$. In particular $N_m$ is reducible for each of these
orders.
\end{example}

Passing to jets of actual arcs removes this source of extra
components. A different difficulty persists. Two incomparable arc
families can have nested image closures for a long time.
Section~\ref{sec:lower} exhibits this for two Nash families and
bounds the first order that separates them. We now seek an order at which every
such failure of inclusion on a prescribed list is visible.

\subsection{The closure formula}
For $1\le d\le\ell$, $N\ge3$ and a closed $D\subseteq\calF_{d,N}$,
consider the family
\[
   T(D)=\{\gamma\in X_\infty\mid \ord_\gamma g=d,\ q_N(\gamma)\in D\}.
\]
It includes the case of a divisorial family at fixed order by
\eqref{eq:fixed-order-family}. We also need the case in which
$D$ imposes just a condition on the center. To compute the closure
of $T(D)$ we compare two operations. One takes a long ordinary
jet at the mark, writing $\tau_m$ for truncation modulo $t^{m+1}$.
The other takes short expansions at all the zeros and lets the
unmarked zeros move.

For a proposed special order $j$, $d\le j\le\ell$, impose $D$ at
the mark and allow the remaining zeros of total multiplicity $j-d$
to carry arbitrary configurations. Take the closure
\[
 S_j=\overline{r_{jd}^{-1}(D)}^{\,\mathcal A_j}
\]
in the affine space $\mathcal A_j$ of coefficients of a monic
polynomial $R$ of degree $j$ and representatives $p=(p_y,p_u)$ of
degrees less than $Nj$ and $(N-1)j$, respectively. We use this
ambient closure so that we can evaluate its equations even on
approximate solutions. Its intersection with $\calM_{j,N}$ is the
closure in the marked scheme.

\begin{thm}[Ordinary truncation]\label{thm:bound}
Put $U_{\le\ell}=\{\ord_t g\le\ell\}$. With the computable integers
$B_1,B_2$ defined below, take any integer
\[
                 M>N\ell+\ell^2 B_1B_2 .
\]
Then we have the following equalities of sets.
\begin{align*}
 \overline{T(D)}\cap U_{\le\ell}
   &=\tau_{M-1}^{-1}\big(\overline{\tau_{M-1}(T(D))}\big)
                \cap U_{\le\ell}\\
   &=\bigcup_{j=d}^{\ell}\{\beta\mid \ord_\beta g=j,\ q_N(\beta)\in S_j\}.
\end{align*}
\end{thm}

The hard implication starts with a limit of $(M-1)$-jets at
the mark and must recover the expansions at moving zeros.
An error divisible by $t^M$ has high order at any zero approaching
the mark. Interpolating two such expansions, however, requires
division by powers of the difference of the zeros. This difference
may be arbitrarily small even relative to the zeros themselves.
We keep together all zeros approaching at the same rate. Between
distinct groups the difference has exactly the order of the slower
zero.

\subsection{Two estimates for adjoining a group of zeros}
We first account for the two operations on equations. We must
recognize a group of unmarked zeros, then combine it with the
group containing the mark. The first step may require raising
an equation to a power. The second requires only clearing
denominators.

\paragraph{\textit{Equations for an unmarked group}}
For each $1\le h\le\ell-d$ let $\mathfrak b_h$ be the ideal
of the closed equations in \eqref{eq:finite} in $\mathcal A_h$.
Let $U(P,p)$ be the determinant used in the unit test, formed
by monic division even before imposing the closed equations.
The ideal of the reduced closure of $\calL_{h,N}$ in $\mathcal A_h$ is
$\mathfrak l_h=\sqrt{\mathfrak b_h:U^\infty}$.
Choose generators of these ideals and a common $B_1\ge1$ with
\begin{equation}\label{eq:boundcertificate}
                    (U f)^{B_1}\in\mathfrak b_h
          \qquad(f\text{ a chosen generator of }\mathfrak l_h).
\end{equation}
Such an exponent exists by the Nullstellensatz since $Uf$
vanishes on the zero set of $\mathfrak b_h$.
Over an effective field we can compute the ideals by elimination
and radicals, then test successive powers by ideal membership.
Take $B_1=1$ for an empty range.

\paragraph{\textit{Combining two groups}}
Write $\mathfrak a_j=I(S_j)$ and choose generators for
$d\le j\le\ell$. Let $L$ bound their degrees in the coefficients
of $p$, and put $B_2=1+N^2 L$. For monic $R,P$ of degrees
$j,h$ with $d\le j<j+h\le\ell$, let $p$ be a tuple for $RP$.
Write $p_R,p_P$ for the two restrictions by monic division at
the indicated precisions. For every chosen generator $f$ of
$\mathfrak a_{j+h}$ we claim
\begin{equation}\label{eq:crt-join}
 \operatorname{Res}(R,P)^{B_2} f(RP,p)
 \in \mathfrak a_j(R,p_R)+\mathfrak l_h(P,p_P).
\end{equation}
The ideals on the right are extended by the indicated substitutions.

To prove this, first treat $p_R,p_P$ as independent variables.
For coprime $R,P$, interpolation recovers $p$. For $m=N$
or $N-1$ the linear system has determinant, up to sign,
$\operatorname{Res}(R^m,P^m)=\operatorname{Res}(R,P)^{m^2}$.
Indeed write the unknown as its remainder modulo $R^m$ plus
$R^m$ times a polynomial of degree $<mh$. The second remainder
then requires inverting multiplication by $R^m$ modulo $P^m$.
Thus the left side of \eqref{eq:crt-join} becomes a polynomial
in the independent data, with one resultant factor to spare.

This polynomial vanishes on $S_j\times\overline{\calL_{h,N}}$.
For coprime
groups this follows by density, since adjoining an unmarked
configuration to one in $r_{jd}^{-1}(D)$ preserves the mark
and gives a point of $r_{j+h,d}^{-1}(D)$. For noncoprime groups
the extra resultant factor gives vanishing. The product of the
two reduced closures over $\C$ is reduced, so this polynomial
belongs to the sum of their ideals. Substituting the restrictions
of $p$ recovers the left side as a polynomial identity, since
it does so whenever $R,P$ are coprime. This proves
\eqref{eq:crt-join}. In particular the equation $f$
itself occurs to the first power. This prevents a repeated loss
of precision on the group already assembled.

Both bounds depend on the input degrees and chosen equations.
$B_1$ uses only the unmarked schemes up to degree $\ell-d$,
whereas $B_2$ also uses the closures defined by $D$. Any positive
exponents satisfying \eqref{eq:boundcertificate} and
\eqref{eq:crt-join} suffice.

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Continuity gives the first inclusion. To see that the last set
is contained in the first, pull back the closure defining $S_j$
to the space of exact marked configurations. Over $\calM_{j,N}$
this is projection from a product with an affine space in
countably many variables, by Lemma~\ref{lem:newton}. Projection
is open, since basic opens involve only finitely many variables.
Hence inverse image commutes with closure. Restriction to the
mark is continuous because $Q(0)=0$ allows any finite truncation
there to be read at a sufficiently high level. Above
$r_{jd}^{-1}(D)$ it gives arcs in $T(D)$. Above a point of
$S_j$ with $Q=t^j$ in the marked scheme it therefore gives
only arcs in $\overline{T(D)}$, as required.

\smallskip
\emph{Step 1. Follow the zeros along a curve of jets.}
Fix $\beta$ in the middle set and put $q=\ord_\beta g$. We have
$d\le q\le\ell$ since $M>\ell$. The image $\tau_{M-1}(T(D))$ is
constructible. Indeed take $N'\ge N$ with $(N'-1)d\ge M$. By
exact lifting, the locus in $\calF_{d,N'}$ lying over $D$ maps
onto this image. After a field extension, curve selection in a
variety of finite type gives a family of $(M-1)$-jets with special
point $\tau_{M-1}(\beta)$ and generic point in this constructible
image. One can take an integral curve through the specified geometric
point meeting a dense open in a component of the closure, then
normalize and complete. A constant family suffices if the point
already lies in the image.

Represent the family by a tuple $x(t)$ of polynomials of degree less
than $M$ over a complete discrete valuation ring. Then
\begin{equation}\label{eq:ordinarydefect}
               h(x(t))\in(t^M)\qquad(h\in I).
\end{equation}
The generic and special $t$-orders of $g(x(t))$ are $d$ and $q$.
Weierstrass preparation gives
\[
             g(x(t))=V(t)T(t),\qquad V(t)\text{ a unit},
\]
where $T$ is monic of degree $q$ with reduction $t^q$. Here $V$
is a polynomial by uniqueness of Weierstrass division and ordinary
monic division of $g(x(t))$ by $T$. After a finite extension, take
all roots of $T$ in the valuation ring and let $\nu$ be its valuation.

The zero at the mark has multiplicity $d$. List the different
valuations of the nonzero roots as $h_1>\cdots>h_a>0$. Let
$P_i$ be the product of the linear factors whose roots have
valuation $h_i$, with multiplicities. Set
\[
          R_0=t^d,\qquad R_i=R_{i-1}P_i,\qquad R_a=T .
\]
For a monic factor $A$ of $T$, write $p_A$ for the remainders of
$x$ modulo $A^N$ in $y$ and $A^{N-1}$ in $u$. All coefficients
are integral and successive restrictions agree with direct ones.
For an ideal evaluated at such a tuple, $\nu$ denotes the least
valuation of its generators, allowing $+\infty$.

\smallskip\noindent
\emph{Step 2. Bound the error on a single group.}
Take $P=P_i$ of degree $m$. We claim
\[
 \nu\big(\mathfrak l_m(P,p_P)\big)
 \ \ge\ \left(\frac{M-N\ell}{B_1}-\frac{\ell^2}{4}\right)h_i .
\]
First consider $\mathfrak b_m$. Reducing an integral polynomial
in $(t^M)$ modulo $P^N$ or $P^{N-1}$ gives coefficients of
valuation at least $(M-N\ell)h_i$. Indeed in the remainder of
$t^r$ the coefficient of $t^c$ is homogeneous of degree $r-c$
in the roots, by monic division with roots and variable of
weight one. Here $r\ge M$ and $c<Nm$. This handles the equations
from $I$ by \eqref{eq:ordinarydefect}. Also $P\mid g(x)$, so
$P\mid g(p_P)$. By \eqref{eq:taylorg}, in the adjugate equation
we may replace $F(p_P)$ by $F(x)$ modulo $P^N$. The same estimate
therefore applies to all of $\mathfrak b_m$.

For the unit test we have $g(p_P)\equiv g(x)\bmod P^2$. Thus
\[
       U(P,p_P)=\prod_{P(\alpha)=0}V(\alpha)(T/P)(\alpha),
\]
counting multiplicities. Each $V(\alpha)$ is a unit. The other
factors involve only differences with roots outside this group,
each of valuation at most $h_i$. Hence
$\nu(U)\le m(q-m)h_i\le\ell^2 h_i/4$. The claim now follows
from \eqref{eq:boundcertificate}.

\smallskip\noindent
\emph{Step 3. Adjoin the groups in order.}
Put $j_i=\deg R_i$ and $e_i=\nu(\mathfrak a_{j_i}(R_i,p_{R_i}))$.
At the mark $e_0=+\infty$, since the generic jet comes from
$T(D)$ and $M\ge Nd$. Set $C=(M-N\ell)/B_1-\ell^2/4$.
Every difference between a root of $R_{i-1}$ and a root of $P_i$
has valuation exactly $h_i$. Evaluate \eqref{eq:crt-join} at
$R=R_{i-1}$, $P=P_i$ and $p=p_{R_i}$. Its right side is an
ideal of valuation at least $\min\{e_{i-1},Ch_i\}$ by Step~2.
Subtracting the order of the resultant factor gives
\begin{equation}\label{eq:ordinaryrecurrence}
 e_i\ge\min\{e_{i-1},Ch_i\}-B_2 j_{i-1}(j_i-j_{i-1})h_i .
\end{equation}
The total number of pairs of roots compared in all these
resultants is at most $\binom q2$. More precisely,
\[
              e_i\ge \left(C-B_2\binom{j_i}{2}\right)h_i>0 .
\]
Indeed $C>B_2\binom{\ell}{2}$ by the choice of $M$. The estimate
follows by induction since $h_{i-1}>h_i$ for $i>1$ and
$\binom{j_{i-1}}2+j_{i-1}(j_i-j_{i-1})\le\binom{j_i}2$.

Thus $e_a>0$, also if there are no moving zeros. Reducing
$(T,p_T)$ to the residue field gives $q_N(\beta)$ since
$T$ reduces to $t^q$ and $M\ge Nq$. This proves
$q_N(\beta)\in S_q$ and finishes the proof.
\end{proof}

\paragraph{\textit{An alternative bound}}
One may avoid computing $\mathfrak l_h$. In the notation of
\eqref{eq:crt-join} put
\[
             \Delta=\operatorname{Res}(R,P)U(R,p_R)U(P,p_P).
\]
In the coefficient ring with $R(0)=0$
choose a common $B\ge1$ with
\[
  \big(\Delta f(RP,p)\big)^B
   \in\mathfrak a_j(R,p_R)+\mathfrak b_h(P,p_P)
\]
for the same generators and pairs. This follows by the
Nullstellensatz, since where $\Delta\ne0$ the two configurations
can be joined as above. Then $M>N\ell+3\ell^3 B^\ell$ also suffices.
Indeed each factor of $\Delta$ at step $i$ has valuation at most
$\ell^2h_i$ by the product formula in Step~2, since a root of
$R_{i-1}$ differs from every root outside it by order at most $h_i$.
In place of \eqref{eq:ordinaryrecurrence} we obtain
\[
 e_i\ge B^{-1}\min\{e_{i-1},(M-N\ell)h_i\}-3\ell^2h_i
      \ge \big((M-N\ell)/B^i-3i\ell^2\big)h_i .
\]
The second inequality follows by induction using the decreasing
$h_i$ and positivity of the parenthesis for $i\le\ell$.

\begin{cor}\label{cor:ordinarybound}
Let $v,w$ be integral divisorial valuations with
$0<d=v(g)\le w(g)=\ell$. Use $N$ as in Theorem~\ref{main:finite}(2), take
$D=D_{v,N}$, and choose $M$ as in Theorem~\ref{thm:bound}. Then
\[
 C_X(w)\subseteq C_X(v)
 \quad\Longleftrightarrow\quad
 \overline{\tau_{M-1}(C_X(w))}\subseteq
 \overline{\tau_{M-1}(C_X(v))}.
\]
\end{cor}
\begin{proof}
By \eqref{eq:fixed-order-family} and Remark~\ref{rem:generic},
$\overline{T(D)}=C_X(v)$. The theorem applied to $\alpha_w$ gives
the reverse implication. The forward one follows by continuity.
\end{proof}

\section{The Nash image and adjacency on one resolution}\label{sec:order}

The two assertions of Theorem~\ref{main:finite} require different
amounts of information. To find the Nash components we need only
know whether some zeros can move off the mark. To decide an
adjacency we must in addition specify the family at the mark once
those zeros have moved off. This is where the bound on $N$ enters.

\subsection{Which components stay over the fixed polynomial?}
We use a simple observation twice. Suppose $Z$ has finitely many
irreducible components and $F$ is closed in $Z$. A component $B$
of $F$ is a component of $Z$ precisely when
\[
                        B\not\subseteq\overline{Z\setminus F}.
\]
Indeed the closure on the right is the union of the components
of $Z$ meeting the complement of $F$.

Apply this observation to the two spaces
\[
 M=\calM_{\ell,3}\cap\ev_0^{-1}(\Sigma),\qquad
 Z=\pi_0^{-1}(\Sigma)\cap\{\ord_t g\le\ell\}.
\]
Take the closed loci $F=M\cap\calF_{\ell,3}$ in $M$ and
$F^\infty=Z\cap\{\ord_t g=\ell\}$ in $Z$. By Lemma~\ref{lem:newton}
the latter is a product over $F$ with free coefficients, so their
components correspond under $q_3$. The same product description
at every order $1,\ldots,\ell$ shows that $Z$ has finitely many
components.

For $1\le d<\ell$ take $D=\calF_{d,3}\cap\ev_0^{-1}(\Sigma)$.
Then $T(D)$ is the order-$d$ stratum of $Z$ and
$r_{\ell d}^{-1}(D)$ is the stratum of $M$ with multiplicity
$d$ at zero. Taking the finite union of the closure formulas in
Theorem~\ref{thm:bound} gives
\[
 F^\infty\cap\overline{Z\setminus F^\infty}
       =q_3^{-1}\big(F\cap\overline{M\setminus F}\big).
\]
Thus a component of $F$ is a component of $M$ precisely when
its inverse image in $F^\infty$ is a component of $Z$. Since $Z$
is open in $\pi_0^{-1}(\Sigma)$ and $g$ vanishes on $\Sigma$,
the closures of these last components are exactly the Nash
components of generic order $\ell$. This proves
Theorem~\ref{main:finite}(1), with the possible orders given by
the resolution in the introduction.

\subsection{How to test a prescribed inclusion}
Take $v=p\ord_F$, $w=q\ord_E$ and put $d=v(g)$, $\ell=w(g)$.
If $d>\ell$, order semicontinuity excludes inclusion. Otherwise
take $N$ as in Theorem~\ref{main:finite}(2) and $D=D_{v,N}$.
By Remark~\ref{rem:generic} we have $\overline{T(D)}=C_X(v)$,
so Theorem~\ref{thm:bound} gives
\[
 \alpha_w\in C_X(v)
 \quad\Longleftrightarrow\quad
 q_N(\alpha_w)\in
 \overline{r_{\ell d}^{-1}(D_{v,N})}^{\,\calM_{\ell,N}} .
\]
On each side we can replace the point by its closure. This proves
part~(2) and explains the asymmetry in its bound. We had to recognize
the whole family at order $d$ but only to evaluate the truncation
of one point at order $\ell$.

On a supplied log resolution of $\Sigma$ we can therefore proceed
as follows. Choose $g$ and compute $D_{E_i,N}$ by elimination
on the charts of Remark~\ref{rem:generic}. Impose contact one and
the indicated open conditions before taking the image closure.
For each ordered pair test the displayed
inclusion by reverse inclusion of radical ideals. Discard $E_i$
if its family lies in another. This is a finite procedure over an
effective field with geometric component computations. By
Remark~\ref{rem:generic} no refinement is needed, and two generic
charts suffice even for primes on different models.

\begin{rem}[Relative and reducible versions]
Normality was not used. For a proper reduced closed locus $Z$
containing $\Sing X$, take $g$ vanishing on $Z$ and use a log
resolution of its ideal. The same proof gives the components
centered on $Z$ whose general arc leaves $Z$.
For a reduced variety with several irreducible components $X_i$,
use $Z_i=X_i\cap\Sing X$ on $X_i$. An arc leaving the singular locus
factors through a unique component, and $(X_i)_\infty$ is closed in
$X_\infty$. No family leaving the singular locus in one component can
contain such a family in another.
\end{rem}

\subsection{Realizing an inclusion by a wedge}
The marked scheme also lets us realize a specialization by a
one-parameter family of arcs. We will use the actual moving zeros
of such families to compare discrepancies in Section~\ref{sec:jump}.

A \emph{wedge} is a map $\Spec K[[s,t]]\to X$. Its special arc is
obtained by setting $s=0$ and its generic arc by passing to
$K((s))[[t]]$. Suppose the special $g$-order is $\ell$ and the
generic order is positive. Weierstrass preparation writes $g$ on
the wedge as a unit times a monic polynomial $Q$ of degree $\ell$
with $Q\bmod s=t^\ell$ and $Q(0)=0$. Over $K[[s]]$ we have
$O_Q\simeq K[[s,t]]$. Indeed Weierstrass division gives compatible
remainders modulo all powers of $Q$, and conversely the resulting
series converges in the $(s,t)$-adic topology. Thus a wedge gives
a specialization in the schemes of finite type, and a compatible family
over such a $Q$ gives a wedge.

A point $\alpha$ of $X_\infty$ is \emph{stable} if its arc leaves
$\Sigma$ and it is the generic point of an irreducible constructible
subset \cite[Definition~2.29]{BLM}. If an irreducible closed set
$Z$ strictly contains $\overline{\{\alpha\}}$ for such a point,
Reguera's curve selection lemma \cite[Corollary~4.8]{Reg},
as corrected in \cite{RegC}, gives a wedge with special arc $\alpha$
and generic arc in $Z\setminus\overline{\{\alpha\}}$.
Bourqui--Langlois--Mourtada join comparable stable points by a
finite chain of wedges \cite[Corollary~2.31]{BLM}. Here we seek a
single wedge with \emph{both} endpoints prescribed. This conclusion
is stated more generally in \cite[Theorem~3.8]{Ng}. The curve
selection theorem used there \cite[Theorem~2.1]{Ng} allows an
arbitrary residue field extension, and the Noetherianity assertion
in \cite[Lemma~3.3]{Ng} concerns completed local rings. We give a
direct construction for divisorial points that also ensures
finiteness of the extension.

\begin{cor}[A wedge with both generic points]\label{cor:strong}
If $C_X(w)\subsetneq C_X(v)$ there is a wedge over a finite extension of
$\kappa(\alpha_w)$ whose special and generic arcs have images $\alpha_w$
and $\alpha_v$, respectively.
\end{cor}
\begin{proof}
Choose $g,N$ as in Theorem~\ref{main:finite}(2).
An irreducible component $W$ of the closure of
$r_{\ell d}^{-1}(D_{v,N})$ contains $q_N(\alpha_w)$.
On the dense open of marked order $d$, it is a product of
$D_{v,N}$ with a component of the residual configuration scheme.
The same is true above $W$ at every higher level $N'$, with
$D_{v,N'}$ in place of $D_{v,N}$, by factorization and
\eqref{eq:fixed-order-family}. Thus a curve through the prescribed
special configuration that is generic over $W$ at every finite
level gives the required wedge.

To construct it, resolve $W$ and choose a closed point of the
fiber over $q_N(\alpha_w)$ after base change to $\kappa(\alpha_w)$.
Its residue field $K$ is a finite extension. Take \'etale
coordinates on a smooth chart there. Let $c_i\in K$ denote their
values together with the prescribed values of the countably many
free coefficients above level $N$. Choose $\lambda_i\in\C$
linearly independent over $\Q$ and vary all coordinates at once by
\[
              c_i(s)=c_i+\exp(\lambda_i s)-1\quad\text{in }K[[s]].
\]
These series are algebraically independent over $K$. Distinct
monomials in the exponentials have distinct exponents, so their
linear independence follows from the Vandermonde determinant
of their derivatives at zero.

Formal \'etaleness lifts the curve to the chart. The generic point
maps to the generic point of the resolution. Its function field
is algebraic over the field of the chart coordinates, so the free
coefficients stay independent over it. Hence our curve is generic
above $W$ at every finite level. Restricting to the mark recovers
the prescribed special arc. The generic arc maps to the generic
point of each $D_{v,N'}$ and hence has image $\alpha_v$.
\end{proof}

\subsection{Variation in families}
To apply the test fiberwise we must know when the closure of
a constructible set restricts to the closure of its fibers.

\begin{cor}[Families]\label{cor:family}
For a family of geometrically integral normal varieties of finite type
over a complex base of finite type, the number of Nash components
of the geometric fibers is constructible on the base. For a finite
list of relative divisors on a simultaneous resolution, with
irreducible geometric fibers and fixed multiplicities, the inclusion
relations of their maximal divisorial sets are constructible.
\end{cor}
\begin{proof}
By Noetherian induction it suffices to work on a dense open of
an integral base. Take a log resolution over a finite extension
of the generic field splitting its geometric components. Spread
it out after a generically finite base change and shrink. We may
assume flatness of the family, so the relative nonsmooth locus
gives the singular loci of the geometric fibers. Smoothness of
the resolution and its strata, the normal crossings descriptions,
geometric irreducibility of the divisors and the isomorphism off
the specified locus persist after shrinking. This follows by
spreading out the finitely many charts, using openness of smoothness
and constructibility of geometric irreducibility. On a finite
affine cover spread out the choices of $g$ and the factorizations
at the generic points of the primes. Thus the relevant orders of
$g$ and of the pulled back form are constant, and a single $N$
works.

Images are constructible by Chevalley's theorem. For closures,
decompose a constructible set into irreducible locally closed
pieces. In each of finitely many affine charts of the reduced
closure of a piece, choose a nonempty principal open contained
in the piece, say where $a\ne0$. Multiplication by $a$ is injective.
By generic flatness we can shrink the base so its cokernel is
flat over the base. The injection then persists on each geometric
fiber, so the principal open stays dense there. This proves that
the closure commutes with restriction. Repeat for the finitely
many operations in the test.

Containment is now tested by emptiness of a constructible
difference in a fiber. The same divisors label the comparisons
on overlaps. One may use any chart meeting the generic center
of the smaller family, and if the other center misses it then
containment is impossible. The result descends by taking
constructible images under the base change, since the assertions
concern geometric fibers.
\end{proof}

\begin{cor}[Uniform ordinary jets]\label{cor:uniform}
For the finite list in Corollary~\ref{cor:family} there exists one
ordinary jet order at which all the inclusion relations are detected
on all geometric fibers.
\end{cor}
\begin{proof}
Work first over the geometric generic point of an irreducible
base. Every failed inclusion is witnessed by an equation involving
only finitely many arc coefficients on an affine chart. Choose
one order $m$ witnessing all failures for our finite list.
At this fixed order the inclusions of the image closures are
constructible by the preceding proof, using contact jets on the
resolution of order at least $m$ and the given multiplicities.
By Corollary~\ref{cor:family} the arc inclusions are constructible
as well. The two lists therefore agree on a dense open. Apply
Noetherian induction to its complement and take the maximum of
the orders, since a separating equation persists at higher orders.
\end{proof}

\section{Computing the collision on a resolution}\label{sec:interp}

In Theorem~\ref{main:finite}(2) we allowed the arcs at the other
zeros of $g$ to vary freely. To use the theorem on a resolution
we would like to know which divisors these arcs must meet and with
what contacts. The answer is particularly simple. It suffices to
let each of them meet a single divisor transversely. Multiple
contacts are obtained when such zeros coalesce.

For this version take a projective resolution $f:V\to X$ on which
both the ideal of $\Sigma$ and the divisor of $g$ have been resolved,
as in Section~\ref{sec:finite}. One can choose $g$ before taking this
simultaneous resolution. Use the components $G_i$ of the reduced
divisor of $g$ on $V$, their multiplicities $d_i$ and a common $N$
as in Lemma~\ref{lem:level}. Among the $G_i$, those lying over
$\Sigma$ are the candidates for the Nash image.

\subsection{From separate Taylor expansions to one polynomial}
For $H=b'G_i$ set $d_H=b'd_i$. Take jets on $V$ modulo $z^{Nd_H}$
based on $G_i^\circ=G_i\setminus\bigcup_{j\ne i}G_j$ and of contact
$b'$ with $G_i$. Record the Taylor polynomials of the pullbacks of
all generators $y,u$, here to the same length. To put several such
jets together we use the Chinese remainder theorem. For instance,
expansions of lengths $l,m$ at $0,a$ with $a\ne0$ determine one
polynomial of degree $<l+m$. If its coefficients specialize as
$a$ tends to zero, we obtain an expansion of length $l+m$ there.

Given a list $(v,G_{i_1},\ldots,G_{i_k})$,
where $v=pF$ and $F$ is a component of the divisor of $g$, put
$H_0=v$ and $H_j=G_{i_j}$ for $j>0$. The first entry prescribes
the contact at the mark. The remaining entries prescribe transverse
contacts at the other positions, with repetitions allowed. Set $\ell=\sum_{j=0}^k d_{H_j}$.
Place independent jets $\gamma_j$ at pairwise distinct positions
$a_0=0,a_1,\ldots,a_k$. Record
\[
       Q(t)=\prod_{j=0}^k(t-a_j)^{d_{H_j}}
\]
and, for each generator $x$, the unique polynomial $p_x$ of degree
less than $N\ell$ satisfying
\[
 p_x(a_j+z)\equiv\gamma_j^*(f^*x)\pmod {z^{N d_{H_j}}}
                  \quad(0\le j\le k).
\]
These Hermite interpolation equations give a morphism on the
open set of distinct positions by the Chinese remainder theorem.
Denote the closure of its image in the affine coefficient space
of $(Q,(p_x)_x)$ by $W(v;G_{i_1},\ldots,G_{i_k})$. Write
$B_w=W(w;\varnothing)$ for the one-point construction with input
$w=qE$. In particular $Q=t^{d_w}$ throughout $B_w$.

\begin{thm}[Interpolation on the resolution]\label{t:int}
For $v=pF$, $w=qE$ supported on components of the divisor of $g$,
\[
 C_X(w)\subseteq C_X(v)
 \quad\Longleftrightarrow\quad
 B_w\subseteq W(v;G_{i_1},\ldots,G_{i_k})
\]
for at least one list with $\sum_{j=1}^k d_{i_j}=d_w-d_v$.
An empty list is permitted, and no list exists for negative difference.
All the input jets on the right are taken on the smooth variety $V$.
\end{thm}

\begin{proof}
\emph{From interpolation to adjacency.}
Reduce the $u$-polynomials modulo $Q^{N-1}$, leaving the
$y$-polynomials unchanged. This is a morphism by monic division.
At distinct positions its image lies in $r_{d_w d_v}^{-1}(D_{v,N})$
since every input jet on $V$ extends to an arc. It sends the
generic point of $B_w$ to that of $D_{w,N}$. Thus the proposed
inclusion, followed by restriction of the image closure to the
marked scheme, gives adjacency by Theorem~\ref{main:finite}(2).

\smallskip\noindent
\emph{From adjacency to interpolation.}
Equal families give $v=w$ by their generic valuations, so the
empty list works. For strict inclusion take a wedge
with generic arc $\alpha_v$ and special arc $\alpha_w$ by
Corollary~\ref{cor:strong}. Prepare $g$ on this wedge and take
remainders of all coordinates modulo $Q^N$. At the special point
we obtain the generic point of $B_w$. Over the generic point,
after splitting $Q$, these polynomials interpolate the mark from
$v$ and arcs at the other zeros, of total $g$-order $d_w-d_v$.
It remains to express each of the latter arcs as a limit of
transverse contacts.

\smallskip\noindent
\emph{Splitting a multiple contact.}
An auxiliary arc has finite $g$-order, so it lifts to $V$ by
properness. Translate its position to zero. In \'etale coordinates
adapted to the normal crossings divisor at the center, replace the
values of its local equations by
\[
      z_h(t)=t^{k_h}u_h(t)
      \quad\longmapsto\quad
      u_h(t)\prod_{\nu=1}^{k_h}(t-\lambda_{h,\nu}s),
                  \qquad u_h(0)\ne0,
\]
with distinct nonzero constants $\lambda_{h,\nu}$, keeping all
other coordinates fixed. Here $s$ is a new parameter. Formal
\'etaleness gives a wedge on $V$. Each new position meets just
one component, transversely, and contributes multiplicity $d_h$
to $Q$. The product of these factors reduces to $t^{\sum_h k_h d_h}$.
Weierstrass division by its $N$-th power therefore specializes
the interpolating remainders to the original ones. The other
blocks remain coprime to this block and can be held fixed.

Thus the generic interpolation on the first wedge belongs to the
union of the $W$ for the stated lists. The union is closed since
$d_i\ge1$ allows only finitely many lists. It contains the generic
point of $B_w$, proving the claim.
\end{proof}

\subsection{Which other divisors are needed?}
To find the Nash image, one can shorten these lists as the
computation proceeds.

\begin{cor}\label{c:recursive}
For normal $X$ process the candidate primes in blocks of increasing
$g$-order. Within each block keep only the maximal $B_E$ for inclusion.
Then discard $E$ precisely when it satisfies the incidence of
Theorem~\ref{t:int} with a previously retained marked prime $F$ of
smaller order. The auxiliary inputs can all be taken from the strict
transforms of components of $\divi_X(g)$ and previously retained Nash
primes.
\end{cor}
\begin{proof}
For equal orders the list is empty. A non-Nash candidate lies in
some Nash family of the same or smaller order by semicontinuity,
so a maximal member of a block can only be excluded by an earlier
block. We explain why the stated auxiliary choices suffice.

\emph{Centers in the singular locus.}
If the auxiliary prime $G$ over $\Sigma$ is Nash we keep it.
Otherwise its family lies in that of a Nash prime $H$ with
$d_H\le d_G$. By Theorem~\ref{t:int}
we may replace the input $G$ by $H$ and a list of total order
$d_G-d_H$. Indeed translate the new mark to the old position of
$G$ and hold all other inputs fixed. On the open set where the
new block remains coprime to the others, adjoining them is a
morphism by the Chinese remainder theorem, so preserves the
closure inclusion. We keep $H$ immediately, even if $d_H=d_G$.
Only the residual list requires further processing. Its total
order is $d_G-d_H<d_G$, so the process terminates. All Nash
primes used have already been found since the original mark
consumes positive order.

\emph{Centers meeting the smooth locus.}
For an auxiliary prime whose center meets the smooth locus,
we may work directly on $X$ at the center of the generic arc.
In smooth formal coordinates over an algebraically closed field
$K$, write the arc as $x(t)$ with $x(0)=0$ and perturb
to $x(t)+a$ with $n$ independent formal parameters. The change from
$(a,t)$ to $(a+x(t),t)$ is an automorphism of the formal power series
ring. The inverse image of the reduced divisor is therefore reduced
and is finite over $K[[a]]$ by Weierstrass preparation, since the
special order is finite. We use here that a reduced divisor of a
smooth variety in characteristic zero stays reduced on completion.
Its generic fiber is \'etale by characteristic zero. The preimage of
the singular locus of that divisor, and of any prescribed proper
closed subset of each component, has dimension at most $n-1$, so
does not meet the generic fiber. Consequently the generic roots
give transverse arcs at general smooth points with the original
component multiplicities for $g$. These lift to the strict transforms
since a proper birational morphism to a normal variety is an isomorphism
at the general point of each divisor. Specializing the remainders
as above proves the claim.
\end{proof}

\subsection{From interpolation to centers of divisors}

For prime inputs the test can be expressed by ordinary blowups.
A jet of length $L$ on the smooth model is a limit of $L$ values
at distinct positions. To retain the derivatives when positions
coincide, we adjoin the coefficients of the interpolating
polynomials.

\paragraph{\textit{The interpolation space}}
Let $X=\Spec A$ and $L\ge1$. Put $\tau_0=0$ and use
independent coordinates $\tau_1,\ldots,\tau_{L-1}$ on $\A^{L-1}$.
On $X^L\times\A^{L-1}$ let
\[
  T(t)=\prod_{\nu=0}^{L-1}(t-\tau_\nu),\qquad
  \Delta=\prod_{\mu<\nu}(\tau_\nu-\tau_\mu).
\]
On $\Delta\ne0$ and for $x\in A$ form the polynomial $p_x$ of
degree $<L$ taking value $x^{(\nu)}$ at $\tau_\nu$, where
$x^{(\nu)}$ is the pullback from the factor indexed by $\nu$.
Its coefficients are rational functions with denominator $\Delta$
by the Vandermonde determinant.
Define $M_L(X)$ by adjoining the coefficients of these polynomials
to the coordinate ring inside its fraction field. This is the
affine chart of the blowup of the ideal generated by $\Delta$ and
the Cramer numerators for a finite set of algebra generators.
Indeed other functions are obtained by polynomial operations
modulo $T$, so the ring is independent of the generating set.

\paragraph{\textit{What a collision represents upstairs}}
Choose a smooth affine open $U$ on $V$ meeting each $G_i$ and
avoiding their intersections. Such a choice is possible for a
projective resolution over the affine chart by quasi-projectivity,
taking an affine open through finitely many chosen points.
Pullback gives a birational morphism $M_L(U)\to M_L(X)$.
The scheme $M_L(U)$ is smooth over the space of the $\tau_\nu$.
In fact the scheme of algebra maps
$\OO(U)\to R[t]/(T)$ over an arbitrary base algebra $R$ with the
given positions is of finite presentation by the remainder
equations. It is formally smooth over the position space by
smoothness of $U$, since a nilpotent thickening induces such a
thickening of the quotient algebras. Hence it is smooth. Its locus
$\Delta\ne0$ is dense by openness and equals the ordinary product
there. The equations express the values $x^{(\nu)}$ by evaluation,
so the whole scheme is exactly the affine chart just defined.

In particular, when all positions coincide the fiber is the
space of jets on $U$ modulo $t^L$. If several groups of positions
coincide separately, the fiber is a product of jet spaces.

\paragraph{\textit{The centers to compare}}
For a list $\lambda=(H_0,\ldots,H_k)$ of primes of total order
$\ell$ take $L=N\ell$ and partition the indices into consecutive
blocks of sizes $Nd_{H_j}$. On $M_L(U)$ impose equality of positions
within blocks and distinctness between blocks. For each block
require that evaluation at its common position belongs to $H_j$.
Call the resulting locally closed locus $Z_\lambda$. It is smooth
and irreducible of codimension $L$. Indeed equality of positions
costs $L-k-1$ conditions, and after factorization each block imposes
one smooth divisor condition on the value, with affine fibers of
higher coefficients locally in \'etale coordinates. Its generic
point is transverse in every block. Let $\nu_\lambda$ be the
divisorial valuation of the ordinary blowup along this smooth center
near its generic point. Its center on $M_L(X)$ is the closure of
the image of $Z_\lambda$. Shrinking $U$ as above does not affect it.

\begin{thm}[Incidence of centers]\label{thm:centers}
For prime components $E,F$ of the divisor of $g$ on $V$ and $L=Nd_E$,
\[
 C_X(E)\subseteq C_X(F)\quad\Longleftrightarrow\quad
 c_{M_L(X)}(\nu_{(E)})\subseteq c_{M_L(X)}(\nu_\lambda)
\]
for some list $\lambda$ starting with $F$ of total order $d_E$.
\end{thm}
\begin{proof}
Forget the labels and record $T$ and the interpolating polynomials
of the generators. This map is finite onto its image. Each position
is integral by the monic equation $T$, and the values in $X^L$
are recovered by evaluation. Over $T=t^L$ every nonempty fiber
has one geometric point since all positions are zero.

For these lists $T=Q^N$. The coefficients of the monic $Q$ are
polynomial in those of $T$, by recursion from the top in
characteristic zero. Thus replacing $Q$ by $Q^N$ is a closed
embedding. By density of the transverse loci and closedness of
the finite map, the images of the two centers are precisely
$B_E$ and $W$ of Theorem~\ref{t:int} under this embedding.
The first center lies over $t^L$, where the one-point fiber
property reflects inclusion. The result follows.
\end{proof}

\subsection{The surface example revisited}
Return to Section~\ref{sec:openingexample}, now with
$X=(xy=z^r)$ for any $r\ge3$. We use projection to $x,y$ and
$g=z^{r-1}$, the Jacobian determinant up to a nonzero constant. The minimal resolution has a chain
of primes $E_i$ with orders $(i,r-i,1)$ for $1\le i<r$.
For example its standard charts have coordinates $a,b$ with
\[
       z=ab,\qquad x=a^ib^{i+1},\qquad
       y=a^{r-i}b^{r-i-1},\qquad 0\le i<r .
\]
They come from the consecutive rays $(i,1),(i+1,1)$ in the lattice
of orders of $x,z$. Each pair is a basis, and the sum of the
neighboring primitive rays is twice the middle one, giving
self-intersection $-2$. In particular the $E_i$ are incomparable
already on $x,y$.

Let $E$ be the exceptional prime of the blowup of
$E_i\cap E_{i+1}$, $1\le i\le r-2$. Its orders are
$(2i+1,2r-2i-1,2)$. The generic arc is given by the chart above
with $a=tA(t)$ and $b=tB(t)$ for independent generic units.
Here we use the resolution obtained by the additional blowup.
Replacing $b$ by $(t-s)B(t)$ gives a wedge with generic mark
on $E_i$ and a second root on $E_{i+1}$. With $g=z^{r-1}$
the prepared polynomial is
\[
                       Q=t^{r-1}(t-s)^{r-1}.
\]
For $s\ne0$ the two Taylor expansions have length $N(r-1)$ each.
The interpolating polynomial for a coordinate is obtained by taking
its remainder modulo $Q^N$ in the wedge. At $s=0$ this is its Taylor
polynomial modulo $t^{2N(r-1)}$. Thus
$B_E\subseteq W(E_i;E_{i+1})$.
Interchanging the two deformations gives the other inclusion
$B_E\subseteq W(E_{i+1};E_i)$. Here the blowup chart is used
for the special arc and the two separated points lift uniquely
away from the crossing. Thus the same polynomial displays two
different choices for the marked factor.

\section{Divisorial valuations on powers}\label{sec:powers}

Why should regular functions on $X^k$ detect equations among arc
coefficients? Take a regular function $H$ and write
$H(\gamma(t))=H_0+H_1t+\cdots$. On the pair
$(\gamma(t),\gamma(2t))$, the difference $H^{(2)}-H^{(1)}$ of its
two pullbacks has linear term $H_1t$ and zero constant term.
If the two copies came from independent arcs, even the constant
terms could differ. Using the same arc at $k$ distinct multiples of
$t$ allows us to isolate $k$ coefficients in this way.

More precisely, suppose $H_j=0$ for $j<l$. On $X^k$ define linear
combinations $L_j(H)$ of the pullbacks by solving
\[
        H^{(i)}=\sum_{j=l}^{l+k-1}i^j L_j(H),\qquad 1\le i\le k .
\]
The matrix is a Vandermonde matrix multiplied on the left by
$\operatorname{diag}(1^l,\ldots,k^l)$. Inverting it on the scaled
copies of $\gamma$ gives
\begin{equation}\label{eq:scaledcoeff}
 L_j(H)\big(\gamma(t),\ldots,\gamma(kt)\big)
      =H_jt^j+O(t^{l+k}) \qquad(l\le j<l+k).
\end{equation}
We will use this twice. On a smooth model it identifies the divisor
in \eqref{eval}. On $X$ it turns a separating equation in the arc
coefficients into a function witnessing failure of the valuative
inequality.

\subsection{The divisor over the small diagonal}
Let $v=q\ord_E$ and choose a smooth model $V$ carrying $E$. Use \'etale
coordinates $z_1,\ldots,z_n$ near its generic point with $z_1=0$
defining $E$. On $V^k$ write $z_a^{(i)}$ for the functions on the
$i$-th copy. Apply the preceding construction with
$l=q$ in the normal direction and $l=0$ along $E$. Thus
\[
  z_1^{(i)}=\sum_{j=q}^{q+k-1} i^j Z_{1j},\qquad
  z_a^{(i)}=\sum_{j=0}^{k-1} i^j Z_{aj}\quad(2\le a\le n),
       \qquad 1\le i\le k .
\]
On the small diagonal $\Delta E=\{(z,\ldots,z)\mid z\in E\}$
the normal coordinates all vanish and the tangential coordinates
agree. These are precisely the equations $Z_{aj}=0$ for $j>0$
near its generic point. Indeed the $z_a$ are \'etale coordinates,
so these $nk-(n-1)$ independent linear combinations form a regular
system of parameters there.

Give $Z_{aj}$ weight $j$ for $j>0$. This defines a monomial
valuation of $\C(V^k)$ by taking the smallest weight of a term with
nonzero coefficient in the completed local ring. The associated
graded ring is polynomial over $\C(E)$. If $g_0$ is the greatest
common divisor of the weights, the vector of weights divided by
$g_0$ generates the primitive ray of the weighted blowup in these
coordinates. Hence our valuation is $g_0$ times the order along
the corresponding divisor. In codimension one we use the given divisor with the
indicated multiplicity. For $k=1$ the result is $q\ord_E$.

\begin{lem}\label{lem:power}
The monomial valuation just constructed is $v^{[k]}$. In particular,
for a generic arc $\gamma$ of contact $q$ with $E$ on $V$ and
$P\in\C(X^k)^*$ one has
\[
 v^{[k]}(P)=\ord_t P\big(\gamma(t),\gamma(2t),\ldots,\gamma(kt)\big).
\]
Consequently the construction depends only on $v$.
\end{lem}
\begin{proof}
Write the coefficients of $z_a(\gamma)$ as $c_{aj}$. Those with
positive indices in the displayed systems are algebraically
independent over $\C(E)$ by \'etale lifting. The normal series starts
at $q$. By \eqref{eq:scaledcoeff} the leading terms of the
positive-weight parameters are $c_{aj}t^j$. The center of the
tuple of arcs is the generic point of $\Delta E$, so the residue
field $\C(E)$ embeds in the coefficient field. Independence of
the $c_{aj}$ prevents cancellation in every nonzero weighted
initial form. This proves the formula on the regular local ring,
and then on its fraction field. The projected arc represents
$\alpha_v$ after extension, proving independence of the model and
coordinates.
\end{proof}

\subsection{The coefficient test common to both methods}
Work on an affine chart $X\subseteq\A^e$ with coordinates $x$.
The center of $v^{[k]}$ on $X^k$ is the diagonal of $c_X(v)$.
Thus we check containment of centers once. We can then test all
inequalities on regular functions on the chart, since a denominator
invertible at the smaller center is a unit at both generic centers.

For $v=pF$ and $w=qE$ take the presentation of
Theorem~\ref{main:powers}. Thus $Y$ is the graph closure of
$[B_0:\cdots:B_N]$, with $F,E$ on $Y$. The integers $a,b$ exist
by finite generation and relative ampleness over the affine base.
Include the equations of $X$ in projective degree zero. Put
\[
           d=v(\bb),\qquad \ell=w(\bb),\qquad r=\ell-d.
\]
If $r<0$, a generator $B_i$ of order $\ell$ at $w$ already excludes
comparison on $X$. Assume $r\ge0$. For any arc of order at least
$d$ on $\bb$, record
\begin{equation}\label{record}
 \Psi_k(\gamma)=
 \big(x(\gamma)\bmod t^k,\ t^{-d}B(\gamma)\bmod t^k\big).
\end{equation}
We call these the mixed coefficients and suppress $d$ in the
notation. It is crucial to use the
\emph{same} $d$ for both arcs. This way the second tuple gives
homogeneous coordinates of the lift at the mark for $\gamma_v$,
and has $r$ initial zeros for $\gamma_w$ before truncation.

\begin{lem}\label{mixed}
Either of the following conditions implies
$\Psi_k(\gamma_w)\in\overline{\Psi_k(C_X(v))}$.
\begin{enumerate}
\item $v^{[k]}\le_{X^k} w^{[k]}$.
\item $P_m(w)\subseteq P_m(v)$ for some $m\ge d+k-1$.
\end{enumerate}
Both conditions follow from $C_X(w)\subseteq C_X(v)$.
\end{lem}
\begin{proof}
The last assertion follows by continuity for jets and by closedness
of the condition $\ord_t\ge j$ on the evaluation of each regular
function on the scaled copies of an arc. For (2), on the closed
locus of order at least $d$ on $\bb$, both tuples in \eqref{record}
are regular functions of the $m$-jet. The largest coefficient
needed has index $d+k-1$.

For (1) suppose the asserted membership fails. Rescaling
$t\mapsto\lambda t$ preserves the image closure, so a homogeneous
part $P$ of a separating equation still separates. Give each
coefficient its original index as weight, including weight $d+j$
for coefficient $j$ of $t^{-d}B$. Write $h$ for the weight of $P$.

Replace each coefficient $H_j$ in $P$ by the regular function
$L_j(H)$ in \eqref{eq:scaledcoeff}, starting at $0$ for the $x_i$
and at $d$ for the $B_i$. The resulting function $\widetilde P$
on $X^k$ satisfies, on either generic arc,
\[
 \widetilde P\big(\gamma(t),\ldots,\gamma(kt)\big)
          =t^h P(\Psi_k(\gamma))+O(t^{h+1}).
\]
Indeed using even one error term increases the order of a monomial.
Thus $v^{[k]}(\widetilde P)>h=w^{[k]}(\widetilde P)$, contrary
to (1).
\end{proof}

The proof of (1) works for any finite list of regular functions
$H$, each with its own starting index $0\le l_H\le\min(v(H),w(H))$.
Taking just the $x_i$ gives the ordinary truncation modulo $t^k$.

\begin{proof}[Proof of Theorem~\ref{main:powers}(1) and (3)]
If the comparisons hold on every power, every ordinary truncation
of $\alpha_w$ belongs to the corresponding image closure of
$C_X(v)$. Every polynomial in arc coefficients uses only finitely
many of them. Thus $\alpha_w\in C_X(v)$, proving (1).

Every prime over $\Sigma$ has its family contained in some Nash
component. Distinct valuations have distinct generic orders. This
identifies the minimal valuations with the maximal families on
our finite list. Every failed inclusion is detected by some power
by (1) and by each larger power by projection. Taking the maximum
over the list proves (3).
\end{proof}

\begin{rem}\label{rem:ordinarypower}
For $g$ as in Theorem~\ref{main:finite}, $v(g)>w(g)$ already
excludes comparison on $X$. Otherwise the preceding argument
with just the $x_i$ works with $k=M$ from
Corollary~\ref{cor:ordinarybound}. Using both tuples in
\eqref{record} will give the independent bound $K_r$.
\end{rem}

\subsection{Two copies in Ishii's example}\label{sec:ishii}
We compute the least power in the example of
\cite[Theorem 4.3]{Ish}. On $X=\A^2$ put $H=x^3-y^2$.
Take Ishii's divisorial valuation $v$ given by the generic arc of
orders $2,3$ on $x,y$ with $\ord_t H\ge8$, and let $w$ be the
monomial valuation of weights $(3,4)$. Write
\[
        x=a_2t^2+a_3t^3+\cdots,\qquad
        y=b_3t^3+b_4t^4+\cdots .
\]
For $v$ one has $a_2b_3\ne0$ and
\[
        a_2^3=b_3^2,\qquad 3a_2^2a_3=2b_3b_4 .
\]
The coefficient of $t^8$ in $H$ is transcendental over the field of
these four coefficients, since $a_4$ is free and occurs with nonzero
coefficient. To see $v\le_X w$, expand any polynomial uniquely in
$x^iy^jH^l$ with $j=0,1$, by division using $y^2=x^3-H$.
Its $v$-order is the minimum of $2i+3j+8l$ over the terms. Indeed,
among terms of a fixed weight the exponent $l$ determines $j$ by
parity and hence $i$, so transcendence prevents cancellation.
The $w$-order of each term is $3i+4j+8l$, proving the inequality.

Eliminating $b_3$ on $a_2b_3\ne0$ gives the weight-eight equation
$4b_4^2=9a_2a_3^2$. To read it on $X^2$ put
\[
 A_3=\frac{x^{(2)}-4x^{(1)}}4,\qquad
 A_2=x^{(1)}-A_3,\qquad B_4=\frac{y^{(2)}-8y^{(1)}}8 .
\]
On scaled copies of either arc these functions have the prescribed
coefficients at degrees $3,2,4$, respectively, with no terms below
those degrees. Thus for $P=4B_4^2-9A_2A_3^2$ we have
\[
                   v^{[2]}(P)>8=w^{[2]}(P),
\]
since $a_2=0$ and $b_4\ne0$ on the generic $w$-arc. This proves
$k_{\min}=2$. Section~\ref{sec:lower} shows how large this least
power can become when the two divisors are themselves Nash primes.

\subsection{From coefficients to a family of arcs}\label{subsec:approxwedge}

Lemma~\ref{mixed} reduces two questions to the same one. When
does a specialization of the two finite tuples in \eqref{record}
give a specialization of arcs? We state the lifting step so that
we can use it also for prescribed sets of jets. Write $f_\infty$
for composition of arcs with $f$.

\begin{prop}[Lifting a specialization]\label{prop:finite-lifting}
Let $\mathcal U$ be a family of arcs on $Y$ specified by a
constructible condition on finitely many coefficients. Suppose
$\ord_{\gamma}\bb=d$ on their images $\gamma$ in $X$. Let $\beta$
be an arc on $X$ with $\ord_\beta\bb=d+r$, $r\ge0$. If
\[
  \Psi_k(\beta)\in
  \overline{\Psi_k(f_\infty(\mathcal U))},\qquad
  k\ge p\sum_{j=0}^r c^j,\quad p\ge1,
\]
then, after field extension, there is a wedge on $X$ with special
arc $\beta$ whose generic arc has a lift to $Y$ agreeing modulo
$t^p$ with a member of $\mathcal U$.
\end{prop}

We first construct an approximate wedge using just membership in
the closure, for any $k\ge1$. Section~\ref{sec:lift} proves the
proposition by correcting the approximation.

After extending the coefficient field we obtain tuples $x,W$ of
series in $R=\kk[[s,t]]$, with $\kk$ algebraically closed, satisfying
\begin{align}
 x(0,t)&=\beta(t),&
 W(0,t)&=t^{-d}B(\beta(t)),\label{special}\\
 H(x,W)&\in s t^k R &&\text{for every graph equation }H.\label{defect}
\end{align}
Over $\kk((s))$ at least one entry of $W$ is a unit in the
variable $t$, and $(x,[W])$ modulo $t^k$ agrees with the
corresponding truncation of a member of $\mathcal U$.
We call $t=0$ over $\kk((s))$ the generic mark.

Indeed the image whose closure occurs in the proposition is
constructible. Work with jets on $Y$ long enough to specify
$\mathcal U$ and of order at least $d+k-1$. Every such jet lifts
to an arc by smoothness. Over an algebraically closed extension of
the coefficient field of $\beta$, its tuple is a rational point.
Choose a curve through this point with generic point in the
constructible image, then normalize and complete. A constant
curve suffices if the point already belongs to that image. A
finite extension of the generic field realizes the chosen jet on
$Y$. After the corresponding base change we again write the
parameter as $s$.

The curve gives $x,W$ modulo $t^k$. Fill in their higher
coefficients independently to satisfy \eqref{special}. At the
generic mark, $W$ represents the homogeneous coordinates of the
lift because $\ord_\gamma\bb=d$ on the images of $\mathcal U$.
Consequently the graph equations vanish modulo $t^k$ after
inverting $s$, hence already modulo $t^k$ in $R$. By
\eqref{special} they also vanish modulo $s$, giving
\eqref{defect}. The two restrictions on $W$ are quite different.
At the generic mark $W$ has order zero, while
\[
                        \ord_t W(0,t)=r .
\]
When $r>0$ the homogeneous coordinates vanish simultaneously at
the closed point. This is the difficulty in passing from the
coefficient comparison to a wedge.

\section{Lifting the family}\label{sec:lift}

We prove Proposition~\ref{prop:finite-lifting}. We can change the
approximate wedge provided we keep $x(0,t)$ and the lift at the
generic mark modulo $t^p$. We induct on the order $r$ of $W(0,t)$.

Resolve the common zeros of the coordinates $W_i$ on
$\Spec R$. If their divisor $D$ on the resulting surface $S$ is
bounded by $K\divi_S(t)$, division by its local equation costs
at most $aK$ powers of $t$ in the graph equations. A further $bK$
powers suffice to extend the map through every infinitesimal
neighborhood. If the bound fails, the same surface supplies a
place to remove a zero from $W(0,t)$ while retaining precision $K$.
Thus the two alternatives lead to a single recurrence
\[
           K_0=p,\qquad K_r=p+(a+b)K_{r-1}\quad(r\ge1).
\]

\subsection{Where the projective coordinates vanish}

Let $I=(W_0,\ldots,W_N)\subset R$ with $W(0,t)$ of finite order
$r$ and $W(s,0)$ not identically zero. If $r>0$, $I$ is proper
and neither $s$ nor $t$ is a common factor. Write $\nu$ for order
in the coefficient discrete valuation ring, also after finite extension.

\begin{lem}\label{alt}
Fix $K\ge1$. At least one of the following holds.
\begin{enumerate}
\item On a sequence of point blowups $\pi:S\to\Spec R$ over the
closed point, $I\OO_S=\OO_S(-D)$ with $D$ effective exceptional and
\[
                        K\divi_S(t)\ \ge\ D .
\]
The identity and $D=0$ are allowed.
\item After a finite extension of $\kk[[s]]$ there exists a nonzero
$\alpha$ of positive order with
\[
             \min_i\nu(W_i(s,\alpha))>K\nu(\alpha).
\]
\end{enumerate}
\end{lem}
\begin{proof}
If all entries have a common irreducible factor, its branch is
finite over the $s$-axis by Weierstrass preparation, since $s$
does not divide that factor. On the normalization let $\alpha$
be the image of $t$. It has positive order and is nonzero since
$t$ is not a common factor. This gives (2) with infinite left
hand side.

Otherwise $I$ is the unit ideal or primary to the maximal ideal.
The unit ideal gives (1) with $D=0$. In the remaining case use
point blowups to make $I$ invertible, with normal crossings for
the exceptional curves and the transforms of the axes. Write
$I\OO_S=\OO_S(-D)$. If $D\le K\divi_S(t)$ fails, take an exceptional
curve on which the coefficient of $D$ strictly exceeds $K$ times
the order of $t$. Choose a smooth formal curve transverse to it
at a general point away from the other components and the strict
transforms of the axes. There $I,s,t$ are generated up to units by
powers of a local exceptional parameter. On the transverse curve
their orders are therefore exactly these exponents. The curve is
finite over the $s$-axis because $s$ has positive finite order.
The image $\alpha$ of $t$ gives (2).
\end{proof}

\begin{rem}
In the last case $R$ is a two-dimensional regular local ring and
$R/I$ is supported at its closed point. Thus \cite[Tag~0AHH]{Stacks}
gives the required principalization by point blowups. At each step
the reduced total transform of the two axes still has simple
normal crossings, as one sees in the two charts of the blowup.
\end{rem}

\subsection{Removing one zero}

In (2) the tuple need not vanish at $t=\alpha$. The strict order
inequality lets us arrange this by a change in degree $K$ whose
coefficients vanish at $s=0$. Rename the uniformizer of the extended
base $s$. For each entry set
\[
   c_i(s)=\frac{W_i(s,\alpha)}{\alpha^K},\qquad
   W'_i(s,t)=\frac{W_i(s,t)-c_i(s)t^K}{t-\alpha}.
\]
The coefficients $c_i$ are in $(s)$ and the quotients are formal
series by division by the distinguished linear factor. Thus
\[
 W'(0,t)=W(0,t)/t,\qquad
 [W']=[W]\pmod {t^K}\quad\text{over }\kk((s)).
\]
In the last identity $t-\alpha$ is a unit at the generic mark.
If $H$ is a graph equation homogeneous of degree $j$ in the
projective variables and $H(x,W)\in s t^k R$ with $k\ge K$, then
\[
       (t-\alpha)^jH(x,W')=H(x,W-c(s)t^K)\in s t^K R.
\]
The factor $t-\alpha$ is divisible by neither $s$ nor $t$. Hence
$H(x,W')\in s t^K R$. This lowers $r$ by one, keeps $x$ fixed and
retains precision $K$ independently of the degrees of the equations.

\subsection{Lifting when the divisor is bounded}

In (1) we will extend a map from a divisor on the modified surface.
The two axes encode the prescribed arcs. Thickening by $bD$ makes
the sheaf controlling the extension globally generated.

\begin{lem}\label{lift}
Suppose $I\OO_S=\OO_S(-D)$ as in the first alternative and
$H(x,W)\in s t^k R$ for all the graph equations. If
\[
             k\ge p+(a+b)K,\qquad D\le K\divi_S(t),
\]
there is a wedge $\Spec R\to X$ with special arc $x(0,t)$
and generic arc lifting to $Y$ with prescribed truncation
$(x,[W])\bmod t^p$. If $I$ is the unit ideal, $k\ge p$ suffices.
\end{lem}
\begin{proof}
\emph{Step 1. Construct the map on a divisor.}
The pair $(x,[W])$ defines a morphism $S\to\A^e\times\PP^N$
after dividing the $W_i$ locally by an equation of $D$.
The projective hyperplane bundle pulls back to $\OO_S(-D)$.
Put
\[
                 C=\divi_S(s t^p)+bD .
\]
For a graph equation of projective degree $j$ we lose $jD$
on dividing by the common factor. The resulting section vanishes
on $C$, since
\[
       \divi_S(s t^k)-jD\ \ge\ \divi_S(s t^p)+bD
                          \quad(0\le j\le a).
\]
We have therefore obtained a morphism $\varphi:C\to Y$, with
$\varphi^* L=\OO_S(-D)|_C$. This calculation also applies when
$D=0$ and $k\ge p$.

\emph{Step 2. Extend the map to every thickening.}
We need just one vanishing, for any globally generated coherent
sheaf $\mathcal G$ on $S$,
\[
                       H^1(S,\mathcal G)=0 .
\]
For a single point blowup, the first higher direct image of the
structure sheaf vanishes. This can be checked after localizing at
the center by \cite[Tag~0AGS(2)]{Stacks}. The direct image is the
structure sheaf by normality, so Leray and induction give
$H^1(S,\OO_S)=0$. Also $H^2(S,\mathcal K)=0$ for every coherent
$\mathcal K$ by \cite[Tag~02V7]{Stacks}, since the map to
$\Spec R$ is proper with fibers of dimension at most one and the
base is affine. Apply these two vanishings to a surjection
$\OO_S^m\to\mathcal G$ with kernel $\mathcal K$. The conclusion
also holds on $C$ by pushing forward along the closed immersion.

Suppose we have a lift to $nC$. Its local extensions to $(n+1)C$
exist by smoothness of $Y$ \cite[Tag~02H6]{Stacks}.
The ideal of $nC$ in $(n+1)C$ is
$\OO_S(-nC)|_C$ and has square zero. Thus differences of the
extensions are derivations and form a cocycle in
\[
 \varphi^*T_Y\otimes\OO_S(-nC)|_C
           \simeq\varphi^*(T_Y\otimes L^{nb}).
\]
Here we used $\OO_S(-nC)\simeq\OO_S(-nbD)$ and
$\varphi^*L=\OO_S(-D)|_C$. The right hand side is globally
generated since $T_Y\otimes L^b$ and $L$ are. The vanishing
makes the cocycle a coboundary, so we can modify the extensions
to glue them. Induction gives compatible morphisms $nC\to Y$.

\emph{Step 3. Descend to the original surface.}
We only need the map to the affine variety $X$ on $\Spec R$.
Set $J_n=H^0(S,\OO_S(-nC))\subset R$. The sheaf
$\OO_S(-nC)\simeq (I\OO_S)^{nb}$ is generated by products of
generators of $I$, so Step~2 gives $H^0(nC,\OO_{nC})=R/J_n$. As $J_n\subset(s^nt^{pn})$,
the natural map $R\to\varprojlim R/J_n$ is injective. For
surjectivity, compatible representatives are Cauchy in the maximal
ideal topology, and each $J_n$ is closed, so their limit in $R$
represents all the classes. The composites $nC\to Y\to X$ thus
give a homomorphism $\OO(X)\to R$.

On the strict transform of $s=0$ the map agrees with the prescribed
special arc, as one checks at its generic point. At the generic
point of $t=0$, the divisors $nC$ give the successive truncations
modulo $t^{pn}$. Taking limits in an affine open of $Y$ containing
the center yields an arc over $\kk((s))$ that projects to the
generic arc of the wedge and has the prescribed jet modulo $t^p$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite-lifting}]
After \eqref{special}--\eqref{defect} we need only that
$W(s,0)\ne0$, $\ord_t W(0,t)=r$ and the graph equations vanish
modulo $s t^{K_r}$. For any such pair we keep $x(0,t)$ and
$(x,[W])\bmod t^p$ at the generic mark. This is the induction
statement. For $r=0$ an entry of $W$ is a unit, so
Lemma~\ref{lift} applies with $k=p$. For $r>0$ take $K=K_{r-1}$ in Lemma~\ref{alt}.
In case~(1), $K_r=p+(a+b)K$ is exactly the precision required
by Lemma~\ref{lift}. In case~(2) remove one zero. The new tuple
has special order $r-1$ and still satisfies \eqref{defect} at
precision $K_{r-1}$. Its projective class at the generic mark
is unchanged modulo $t^p$, since $K_{r-1}\ge p$, and $x(0,t)$
is unchanged. Induction therefore gives the required wedge.
\end{proof}

\subsection{The common proof for powers and jets}\label{subsec:common}
\begin{proof}[Proof of Theorems~\ref{main:powers}(2) and~\ref{main:jets}(1)]
For $r<0$ take $B_i$ of order $\ell=w(\bb)$ at $w$. Its order
at $v$ is at least $d>\ell$. Hence the comparison already fails
on $X$ and its coefficient of degree $\ell$ separates the families
on $J_\ell X$.

Let $r\ge0$. At the stated bounds, either comparison in
Lemma~\ref{mixed} gives
\[
           \Psi_{K_r}(\gamma_w)\in\overline{\Psi_{K_r}(C_X(v))}.
\]
For a larger power simply project to the first $K_r$ factors.
Take $\mathcal U$ to consist of arcs of contact exactly $p$
on a dense smooth open of $F$ where $\bb\OO_Y$ is generated by a
power of a local equation of $F$. Its image has order $d$ on
$\bb$ and is dense in $C_X(v)$, so it gives the same image closure.

Apply Proposition~\ref{prop:finite-lifting} with $\beta=\gamma_w$.
The generic lift in the resulting wedge has contact \emph{at least}
$p$ on this open of $F$. This suffices. In smooth local coordinates
we may vary the coefficient of degree $p$ of a normal parameter
freely, so every such arc belongs to the closure of the exact contact
family. Hence the generic arc downstairs lies in $C_X(v)$, and
so does its specialization $\gamma_w$. This proves inclusion.
The converse in both tests is Lemma~\ref{mixed}.
\end{proof}

One can also replace the comparison of valuations on $X^k$ by
finitely many ideal containments.

\begin{cor}[Finite valuation ideals]\label{cor:ideals}
Suppose $r\ge0$ and take $k=K_r$. Let $h_0$ be the maximum of zero
and the weights of homogeneous generators of the ideal of
$\overline{\Psi_k(C_X(v))}$, with weights as in Lemma~\ref{mixed}.
Then $C_X(w)\subseteq C_X(v)$ if and only if
\[
        \mathfrak a_j(v^{[k]})\subseteq\mathfrak a_j(w^{[k]})
                 \qquad(1\le j\le h_0+1),
\]
where $\mathfrak a_j(u)$ consists of regular functions of order
at least $j$ for $u$.
\end{cor}
\begin{proof}
Necessity follows from Theorem~\ref{main:powers}(1). If inclusion
fails, the lifting proof shows that the mixed membership must fail.
A generator $P$ of weight $h\le h_0$ then separates. The function
$\widetilde P$ constructed in Lemma~\ref{mixed} violates ideal
containment for $j=h+1$. This completes the proof of
Theorem~\ref{main:powers}. For the alternative $k=M$ of
Remark~\ref{rem:ordinarypower} use instead homogeneous generators
for the ordinary image closure, by the first-entry argument.
\end{proof}

For $u=a'\ord_D$ on a normal base, these ideals are direct images of
$\OO(-\lceil j/a'\rceil D)$ from a smooth model. In general take
the subideal of regular functions satisfying the order condition.

\subsection{An ordinary jet bound uniform in the closed subset}

Theorem~\ref{thm:bound} bounds the ordinary jet order in terms of
equations for the prescribed locus. The lifting proof provides an
alternative. If we can bound the orders of $\bb$ on all arcs under
consideration, we can run the same induction for every choice of
closed subset of the fixed fiber. The condition $g^h\in\bb$ will
supply this bound.

\begin{cor}\label{cor:uniformD}
Return to the notation of Theorem~\ref{thm:bound}, so $d$ and
$\ell$ now refer to orders of $g$. Take a projective birational
morphism $Y\to X$ with $Y$ smooth, isomorphic over $X_g$, presented as
above by $\bb$ with $g^h\in\bb$ for some $h\ge1$. With $c=a+b$
for this presentation, the equalities of Theorem~\ref{thm:bound}
hold simultaneously for all closed $D\subseteq\calF_{d,N}$ at
every length
\[
                        M\ge Nd\sum_{i=0}^{h\ell}c^i .
\]
\end{cor}
\begin{proof}
Here we may choose the model together with the presentation.
The condition $g^h\in\bb$ is additional to the assumptions of
Theorem~\ref{main:powers}. To arrange it, resolve by a tower of blowups
supported outside $X_g$ and choose a relatively very ample bundle
trivial over $X_g$, using successive tensor products of the
tautological bundles with sufficiently high powers pulled back
from the preceding stages. Its generating sections in this
trivialization generate the unit ideal over $A_g$. Clearing a
common power of $g$ gives the desired ideal in $A$.

Take $\ord_\beta g=j\le\ell$ and suppose $\tau_{M-1}(\beta)$
lies in the closure of $\tau_{M-1}(T(D))$. Split $T(D)$ by
$\delta=\ord_\gamma\bb$. Since $\delta\le hd$, there are only
finitely many pieces and the given jet belongs to the image
closure for one of them. The bound $M>h\ell$ ensures that we can
read the order of $\bb$ on these jets, so
\[
      \delta\le\ord_\beta\bb\le hj,\qquad
      r':=\ord_\beta\bb-\delta\le h\ell-\delta .
\]

An ordinary jet of length $M$ provides both tuples of
\eqref{record} with shift $\delta$ and length $k=M-\delta$.
Therefore the mixed tuple of $\beta$ lies in the mixed image
closure for the chosen piece. We have
\[
       k\ge Nd\sum_{i=0}^{h\ell-\delta}c^i
          \ge Nd\sum_{i=0}^{r'}c^i.
\]
Indeed each of the $\delta$ discarded summands is at least one.

Take for $\mathcal U$ the arcs on $Y$ mapping to the chosen piece.
Every arc of that piece lifts since it leaves $V(g)$, and the
conditions on $\mathcal U$ are constructible on finite jets by
definition of $T(D)$ and the fixed order $\delta$ on $\bb$.
Apply Proposition~\ref{prop:finite-lifting} with shift $\delta$,
jump $r'$ and $p=Nd$. Agreement modulo $t^{Nd}$ preserves
order $d$ on $g$ and the truncation in $D$. Thus the generic
arc belongs to $T(D)$ and $\beta\in\overline{T(D)}$.

To see the equality with the union defined by the $S_j$ directly,
prepare $g$ on this wedge as a unit times a monic polynomial $Q$
of degree $j$. Its reduction is $t^j$ and its generic multiplicity
at the mark is $d$. Taking remainders as in Section~\ref{sec:order}
gives a specialization from $r_{jd}^{-1}(D)$ to $q_N(\beta)$.
Thus $q_N(\beta)\in S_j$. Conversely, the inverse image of
$S_j\cap\calM_{j,N}$ in the space of exact marked configurations
is the closure of the inverse image of $r_{jd}^{-1}(D)$, by the
open projection in Lemma~\ref{lem:newton}. For $Q=t^j$ we may
take $\beta$ itself as an exact lift. Restriction to the mark
is continuous, so $\beta\in\overline{T(D)}$.
This argument uses no truncation estimate from
Theorem~\ref{thm:bound}.
\end{proof}

\section{Computing with powers and ordinary jets}\label{sec:use}

We return to the comparison of $v=p\ord_F$ and $w=q\ord_E$ on the
model $f:Y\to X$ of Theorem~\ref{main:powers}. Its bound depends
on $c=a+b$ and $r=w(\bb)-v(\bb)$. We first explain how changing the
generators of the graph affects these integers. We then give a
geometric test that can exclude inclusion at a much smaller power.
Finally we complete the proof of Theorem~\ref{main:jets} and
recognize the components of arc type.

\subsection{Changing the presentation}
For a normal affine $X$, write $\bb\OO_Y=\OO_Y(-D)$ as an invertible
ideal, with $D$ effective. For primes, that is, for $p=q=1$, the
difference is simply
\[
                 r=\operatorname{coeff}_E D-\operatorname{coeff}_F D .
\]
We may minimize the bound over presentations of the same model.
Even a common factor in the $B_i$ can change $r$ without changing
the underlying morphism $f$.

\begin{cor}\label{veronese}
One can present the same resolution with $a=2$, $b=1$. For primes
the first five bounds are
\[
\begin{array}{c|rrrrr}
 r&0&1&2&3&4\\ \hline
 K_r&1&4&13&40&121 .
\end{array}
\]
\end{cor}
\begin{proof}
Replace $\bb$ by $\bb^u$, using all degree $u$ monomials in the
original generators. The blowup is unchanged. For $u$ at least the
largest degree of a homogeneous generating set of the graph ideal,
the Veronese presentation has equations of degrees at most two.
Indeed each homogeneous relation in degree divisible by $u$ is a
sum of multiples of the original generators. Split each multiplier
monomial so as to bring its generator first to degree $u$. This
gives linear equations in the new coordinates. The remaining relations
among the Veronese monomials are generated by quadrics, since any
regrouping into blocks of size $u$ is a succession of exchanges
between two blocks. For large $u$, $T_Y\otimes L^u$ is generated
over the affine base by ampleness \cite[Tag~01Q3(7)]{Stacks}.
\end{proof}

This operation replaces the old $r$ by $ur$. A smaller value of
$a+b$ can therefore lead to a larger bound.

\subsection{Rational curves in the fiber}

For the next result we only need the centers on $Y$. Even before
lifting, the projective coordinates $[W]$ in the approximate wedge
have limits as we approach $(0,0)$ along either axis. We join these
limits by varying the relative weights of $s$ and $t$. At a weight
where the lowest terms change, they give a rational curve in a
fiber of $f$. A chain of degree zero may consist of a single point.

\begin{thm}[A linear obstruction]\label{main:chain}
Let $r\ge0$. If $v^{[k]}\le w^{[k]}$ for
$k\ge\max(1,ar)$, then, after a field extension, the generic center
on $E$ can be joined to a point of $F$ by a chain of rational curves
in a single fiber of $f$ of total $L$-degree at most $r$.
Thus if there is no such chain the indicated $k$ detects noninclusion.
\end{thm}

\begin{proof}
Use Lemma~\ref{mixed} and the approximate wedge of
Section~\ref{subsec:approxwedge}, with $\beta=\gamma_w$ and
$\mathcal U$ the contact family of Section~\ref{subsec:common}.
At the generic mark only the jet modulo $t$ is needed, so $k<p$
is allowed. Write
\[
           W=\sum_{i,j\ge0} W_{ij}s^it^j,\qquad
           W_{ij}\in\kk^{N+1}.
\]
For a real weight $\lambda>0$ put
$h_\lambda=\min\{i\lambda+j:W_{ij}\ne0\}$.
Then $h_\lambda\le r$ by $W_{0r}\ne0$. At the other end there is
a nonzero $W_{i0}$. A minimizing pair satisfies $j\le r$ and
$i$ is at most the first index with $W_{i0}\ne0$, leaving only
finitely many possibilities.
For large $\lambda$ the only minimizing term is $W_{0r}t^r$.
By \eqref{special}, its direction is the center of the lift of
$\gamma_w$ on $E$. For sufficiently small positive $\lambda$ the
only minimizing term is the first nonzero term of $W(s,0)$. Its
direction is a specialization of the generic mark on $F$, and
therefore lies on $F$.

At a change of minimizer consider the vector polynomial
\[
                 P_\lambda(T)=\sum_{i\lambda+j=h_\lambda}
                                     W_{ij}T^j .
\]
For each $j$ in this sum there is only one possible $i$.
Let $H$ run through the defining graph equations, of projective
degrees $u\le a$. By \eqref{defect}, the weight of $H(x,W)$ is
at least $\lambda+k$, whereas $u h_\lambda\le ar<\lambda+k$.
Taking the terms of weight $u h_\lambda$ and setting the initial
$s$ variable equal to one gives
\[
                   H(x(0,0),P_\lambda(T))=0 .
\]
Thus removing common factors from $P_\lambda$ gives a map from
$\PP^1$ to the fiber over $x(0,0)$. Its values at zero and infinity
are the limiting directions on the two sides of the change, since
they come from the smallest and largest indices $j$ in $P_\lambda$.
The $L$-degree is at most $j_{\max}-j_{\min}$. As $\lambda$
decreases, the minimizing $t$-indices decrease from $r$ to zero.
Hence these degree bounds sum to $r$. Omitting constant maps and
reversing parametrizations as necessary gives the required chain.
If there is no change of minimizer, the two endpoints coincide.

We can take the chain over an algebraic closure of $\C(E)$.
Indeed there are at most $r$ nonconstant maps. For each list of
positive degrees summing to at most $r$, represent the maps by
tuples of homogeneous binary forms of those degrees without common
zeros. The graph equations in the prescribed fiber, the matching
of successive endpoints and the conditions at the two ends of the
chain define a parameter space of finite type over $\C(E)$.
If it has a point over an extension, it has a point over
$\overline{\C(E)}$. The degree of each image curve is at most
the degree of its parametrization.
\end{proof}

\begin{cor}
If $E\ne F$ and through a geometric generic point of $E$ there is
no rational curve of $L$-degree at most $r$ in its fiber, then
$v^{[k]}\not\le w^{[k]}$ at $k=\max(1,ar)$ for $r\ge0$.
In particular the bound is linear for all distinct primes on
resolutions with no rational curves in their fibers.
\end{cor}
\begin{proof}
A constant chain would put the generic point of $E$ in $F$.
Otherwise use the first nonconstant curve of Theorem~\ref{main:chain}.
\end{proof}

\subsection{Computing the Nash primes}\label{subsec:procedure}

Suppose $f$ resolves the ideal of $\Sing X$, and let $E_i$ be
the prime components over that locus. The preceding results give
the following procedure on an affine chart.

\begin{enumerate}
\item \emph{Order the candidates.} Process the primes by increasing
$d_i=E_i(\bb)$. Distinct primes of equal order cannot give an
inclusion, since the chain in Theorem~\ref{main:chain} would have
degree zero and the generic point of one would lie on the other.

\item \emph{Select the comparisons.} For $E$ consider each previously
retained $F$ of strictly smaller order with $c_X(E)\subseteq c_X(F)$.
Set $d=F(\bb)$ and $r=E(\bb)-d$. If the chain in
Theorem~\ref{main:chain} is impossible, skip this pair. This
optional test amounts to checking emptiness of the finitely many
parameter spaces in its proof. For the remaining comparisons
use $k=\sum_{i=0}^r c^i$, or take the
maximum of these bounds for a single common power.

\item \emph{Test containment.} For both primes compute the image
closures in \eqref{record} using the \emph{same} shift $d$. Use
jets of order at least $\max(1,d+k-1)$ on $Y$ centered in dense
smooth opens of the respective divisors. Impose transverse contact
before elimination.
Discard $E$ precisely if for some such $F$ one has
\[
        \overline{\Psi_k(C_X(E))}\subseteq
        \overline{\Psi_k(C_X(F))}.
\]
\end{enumerate}

The test is exact by Section~\ref{subsec:common}. Once a prime is discarded its
family is contained in that of a retained prime. Transitivity thus
justifies testing only retained primes at each stage.

Equivalently, one can use Corollary~\ref{cor:ideals}. Take the
homogeneous parts of generators of the ideal of the mixed image
closure for $F$. Rescaling invariance ensures that the parts still
belong to the ideal. Their weights determine how many valuation
ideals we test once the power $k$ is fixed.

\subsection{Effective determination by ordinary jets}\label{subsec:ordinary}

Section~\ref{subsec:common} proves part~(1) of Theorem~\ref{main:jets}.
We now pass from one pair to the whole list. We may either
compute the images of known families on $Y$, or start with the
components of the jet scheme on $X$ and identify those of arc type.

\begin{proof}[Proof of Theorem~\ref{main:jets}(2)]
For primes with $d\le w(\bb)$, part~(1) asks for order
$d+\sum_{j=1}^{w(\bb)-d}c^j$. This increases with $w(\bb)$
and does not increase when $d$ increases by one, since we lose
a summand of size at least one. Its maximum is therefore $m_0$,
attained for $d=d_-$ and $w(\bb)=d_+$. This also covers
$r<0$ since $m_0\ge d_+$.

Every irreducible component of $\pi_0^{-1}(\Sigma)$ is a Nash
component over $\C$ \cite[Remark 6]{dFW}. The description in
Section~1 by the finite list on $Y$ therefore gives, at every order,
\[
                 N_m^{\rm lift}=\bigcup_i P_m(E_i).
\]
Each term is irreducible. At $m\ge m_0$ the containment relations
on the right are precisely those on the original list, by (1).
Distinct Nash components consequently have distinct, incomparable
image closures, which are exactly the components of the union.
\end{proof}

In practice $P_m(pF)$ is computed by mapping jets from a smooth
chart at $F$ to $J_mX$. Take jets of order $\max\{m,p\}$ with
contact exactly $p$ on a dense smooth open of $F$, and take the
closure after projecting to $J_mX$. All such jets lift to arcs by
smoothness. This computes the labeled sets without decomposing $N_m$.

\begin{proof}[Proof of Theorem~\ref{main:jets}(3)]
Let $\ell=m+e$, let $\rho:J_{\ell}X\to J_mX$ be truncation and let
$\mathcal D$ be the set of irreducible components of $N_\ell$ whose
generic Jacobian order is at most $e$. Recall that
$\Jac_X=\operatorname{Fitt}_{\dim X}\Omega_X$. In an affine
embedding it is generated by the Jacobian minors of size equal to
the codimension. The order of an ideal on a jet is the least degree
of a nonzero coefficient among its generators, with value infinity
if all vanish modulo the truncation power.

\smallskip\noindent
\emph{Which images cover the liftable jets?}
For $D\in\mathcal D$ write $Q_D=\overline{\rho(D)}$. We claim
\begin{equation}\label{eq:project-jet}
                       N_m^{\rm lift}=\bigcup_{D\in\mathcal D}Q_D .
\end{equation}
Indeed, if the generic jet of $D$ has Jacobian order $a\le e$,
its projection to order $m$ still has order $a$ and lifts to
order $m+a$. Since $m\ge a$, it lifts to an arc by
\cite[Proposition 4.1(i)]{EM}. This proves one containment.
Conversely, let $\alpha$ be a generic Nash arc. Its Jacobian order
is at most $e$ by the choice of $e$ on the resolution. Every
component containing $\tau_\ell(\alpha)$ therefore belongs to
$\mathcal D$, by semicontinuity of order. Its projected closure
contains $\overline{\{\tau_m(\alpha)\}}$. These latter sets cover
the left side by (2).

\smallskip\noindent
\emph{Why is there a unique component above each maximal image?}
By (2) and \eqref{eq:project-jet} each maximal $Q_D$ has generic
point $\tau_m(\alpha)$ for a unique generic Nash arc $\alpha$.
Every component through $\tau_\ell(\alpha)$ has this image
closure by maximality.

Conversely, any component with this image closure has generic
point in $\rho^{-1}(\tau_m(\alpha))$. This fiber is irreducible.
It contains $\tau_\ell(\alpha)$, and after fixing coefficients
through degree $m$ the remaining equations are affine linear.
Indeed two unknown terms have product of order at least
$2m+2>\ell$. The closure of the fiber in $N_\ell$ is therefore
irreducible and contains every component with this image closure.
It must equal each of them. This proves uniqueness and identifies
the selected components with those of arc type.

In the notation of \cite[Theorem 4]{dFW}, we have $\mu\le e$ and
may take $\nu=m$ by (2). Thus $\ell\ge\mu+\nu$. The fiber argument
above is the one in \cite[Lemma 7]{dFW}, applied to the maximal
images in \eqref{eq:project-jet}.
\end{proof}

For part~(3) it suffices to take $m\ge e$ such that the closures
of the $m$-jet images of distinct Nash components are incomparable.
The first assertion of part~(2) requires the stronger condition
that every failed inclusion on the entire resolution list be
detected. For an alternative to $m_0$, take $g$ as in
Section~\ref{sec:finite} vanishing on $\Sigma$ and consider
\emph{all} ordered pairs $v,w$ on the list. Use order $w(g)$ if
$v(g)>w(g)$ and otherwise the order $M-1$ supplied by
Corollary~\ref{cor:ordinarybound}. The maximum of these orders
can replace $m_0$ in both parts, retaining $m\ge e$ in part~(3),
since a separating equation persists at every higher level.

\begin{rem}\label{rem:jacfilter}
Both steps in (3) matter. Return to Example~\ref{ex:quartic}.
Blow up a point of the exceptional curve and then the intersection
of its strict transform with the new curve. On the first resolution
the Jacobian ideal pulls back to the ideal of three times the
exceptional curve, since its generators are $x^3,y^3,z^3$.
Thus the three orders on the refined resolution are $3,3,6$, so
$e=6$.

For $\ell=m+6$ with $m$ as in (3), the jets of order exactly two
through the vertex have Jacobian order six. Writing them as
$t^2u(t)$, the equation on $u$ holds modulo $t^{\ell-7}$. As in
Example~\ref{ex:quartic}, this gives an irreducible stratum of
dimension $2(\ell-7)+18=2\ell+4$. Its closure is a component, since the
order-one stratum has dimension $2\ell+3$ and jets of order at least
three form a closed set disjoint from it. Both components pass the
Jacobian test. After projection the order-two image closure is
properly contained in the order-one image closure, by
\eqref{eq:project-jet}, irreducibility of $N_m^{\rm lift}$ and the
order of the coordinates. Only the latter component is of arc type.

Conversely, projection alone can leave extra components. Take
$\ell=m+6=4r-1$ with $r$ sufficiently large. The triples divisible
by $t^r$ project onto a linear space of dimension
$3(m+1-r)=9r-18>2m+3$. Yet $N_m^{\rm lift}$ has dimension at
most $2m+3$, since its general jet has order one. Thus some
maximal projected image would be extraneous if we omitted the
Jacobian test.
\end{rem}

\section{Jet orders and numbers of factors on a family of surfaces}\label{sec:lower}

Example~\ref{ex:quartic} concerned extra components in a jet scheme.
We now work exclusively with jets of genuine arcs. If we fix the
dimension, embedding dimension and multiplicity, can we choose
the order in Theorem~\ref{main:jets} once and for all? And since
two copies of the affine plane suffice in Ishii's example
(Section~\ref{sec:ishii}), could a fixed number of factors suffice
in Theorem~\ref{main:powers}? Both questions have negative answers
already for two primes on the minimal resolution of a surface.

\begin{thm}[No uniform jet order or power]\label{main:lower}
For every even $m\ge4$ there is an isolated normal surface
singularity of multiplicity two in $\A^3$ with distinct Nash
primes $F,W$ such that $C_X(W)\not\subseteq C_X(F)$, yet
\[
\begin{aligned}
 P_j(W)&\subseteq P_j(F) &&(0\le j<(m+1)^2),\\
 F^{[k]}&\le W^{[k]}    &&(1\le k\le m).
\end{aligned}
\]
Both primes have log discrepancy one on the relative minimal model.
Their Mather log discrepancies are $3$ and $3m+2$, respectively.
\end{thm}

We need two primes that survive on the minimal resolution and
whose orders are far apart. A weighted homogeneous equation gives
both features.

Put $m=2h\ge4$, $n=m+1$ and $\lambda\in\C\setminus\{0,1\}$.
Consider the surface
\[
           X_m=\{z^2=y(y^h-x^n)(y^h-\lambda x^n)\}
                  \subset\A^3.
\]
The three components of the branch divisor are smooth and disjoint
away from the origin. Thus the surface has an isolated singularity
and is normal. We exhibit two primes with coordinate orders
\[
\begin{array}{c|rrr}
      &x&y&z\\ \hline
 F&1&2&n\\
 W&m&2n&n^2
\end{array}
\]
The second row dominates $m$ times the first. To use this on
$X_m^k$ we must also control cancellation among monomials of
the same weight. We first check the geometry of the two primes,
then treat ordinary jets and powers separately.

\subsection{Locating the primes on the minimal resolution}

Take the weighted blowup of weights $(m,2n,n^2)$, which are primitive.
The equation is homogeneous of weight $2n^2$, and the exceptional
curve $W$ of the strict transform is irreducible. In the $x$-chart use
\[
 x=t^m,\quad y=t^{2n}Y,\quad z=t^{n^2}Z,\qquad
                 Z^2=Y(Y^h-1)(Y^h-\lambda)
\]
modulo $\boldsymbol\mu_m$ of weights $(1,-2,-1)$ on $(t,Y,Z)$.
The covering chart is smooth. At $t=Y=Z=0$ the tangent quotient
has weights $(1,-1)$, giving a chain of $m-1$ curves of
self-intersection $-2$. At $t=Z=0$ with $Y^h=1$ or $\lambda$
there are two further orbits, each giving the quotient of type
$\frac12(1,1)$ and one $(-2)$-curve.

In the $y$-chart use
\[
 y=t^{2n},\quad x=t^m X,\quad z=t^{n^2}Z,\qquad
                 Z^2=(1-X^n)(1-\lambda X^n)
\]
modulo $\boldsymbol\mu_{2n}$ of weights $(1,-m,-n^2)$.
The remaining orbit at $t=X=0$, $Z=\pm1$ has stabilizer
$\boldsymbol\mu_n$ acting on $(t,X)$ with weights $(1,1)$.
Its resolution has a single curve $F$ of self-intersection $-n$.
The two charts cover $W$ since $x=y=0$ forces $z=0$ on the affine
cone. The central curve is smooth on the resolved surface, since
in the covering charts it is a coordinate divisor and the surface
quotients are resolved by regular subdivisions.

To verify minimality, we spell out the intersection calculation.
The lattice of the first quotient is
$\Z^2+\Z(1,-1)/m$ and the regular subdivision inserts
$((m-i)/m,i/m)$ for $1\le i<m$. For the quotient of type
$\frac1n(1,1)$ it inserts $(1/n,1/n)$ in the corresponding lattice.
The neighbors of each inserted ray sum to $2$ times that ray in
the first case and $n$ times it in the second, giving the indicated
self-intersections by intersecting the principal divisors of characters.
At a general point of $W$ the covering action is free, giving
the second row of the table. At a general point of $F$ use
$u=t^n$ and $\eta=X/t$ in the $y$-chart near $Z=1$. The last
inserted ray gives $x=u\eta$, $y=u^2$ and $z=u^n Z$, with $Z$
a unit. This proves the first row.

The four neighbors of $W$ have orders $m-1,m/2,m/2,1$ on $x$,
respectively. The strict transform of $x=0$ misses $W$ after
resolving the last quotient, since the two coordinate rays there
have been separated. Consequently
\[
            0=\divi(x)\cdot W=mW^2+(m-1)+m/2+m/2+1 .
\]
Thus $W^2=-2$. There is no exceptional rational $(-1)$-curve,
so the resolution is minimal. The surface Nash theorem
\cite{FdBPP}, also recovered in Theorem~\ref{main:dim}, makes
$F$ and $W$ distinct Nash primes. Their divisorial sets are
therefore incomparable. Both curves persist on any further
resolution principalizing the singular ideal.

Both primes have log discrepancy one relative to this minimal
resolution. The Mather log discrepancy is one plus the smallest
order of a pullback of a generating two-form from the surface.
For either prime $G=F,W$ the minimum is attained on
$dx\wedge dy$. Indeed, using $x=u\eta$, $y=u^2$ at $F$ and
$x=t^m$, $y=t^{2n}Y$ at $W$, one obtains
\[
             \ord_G(dx\wedge dy)=G(x)+G(y)-1.
\]
Every other pair of coordinates gives at least this order by
the table. Thus the Mather log discrepancies are $3$ and
$m+2n=3m+2$.

\subsection{How long can an inclusion persist on ordinary jets?}
\label{subsec:longjets}

Return to the problem raised in Section~\ref{subsec:quartic}.
Here we use genuine arcs throughout. Write $j_{\min}$ for the
first ordinary jet order $j$ at which
$P_j(W)\not\subseteq P_j(F)$. The coordinate table already shows
that the inclusion holds through degree $m-1$, since the $W$-jet
is then constant. We show that it persists even after both $x$
and $y$ have become visible.

At $F$ the chart just described gives the parametrization
\begin{equation}\label{eq:Fparam}
 x=A,\qquad y=B^2,\qquad
 z=B^n\sqrt{(1-A^n/B^m)(1-\lambda A^n/B^m)}.
\end{equation}
Here $B=u$, $A=u\eta$ and the square root has constant term one.
One may take $A,B$ to be independent generic series of order one,
since $u,\eta$ are recovered as $B,A/B$. More generally,
\eqref{eq:Fparam} gives an arc in $C_{X_m}(F)$ whenever
$\ord_t B=1$ and $\ord_t A\ge1$. Indeed the coefficients of the
formula are regular in the coefficients of $A,B$ after inverting
the leading coefficient of $B$, and the generic choice gives
the generic point of the family.

Take the generic arc of $W$ and write its first two coordinates
as $A,B_0^2$, extending the coefficient field for the square root.
Thus $\ord_t A=m$ and $\ord_t B_0=n$. Put $B=st+B_0$ in
\eqref{eq:Fparam}. Over the Laurent series field in $s$ this
gives an arc in $C_{X_m}(F)$. Since $A^n/B^m$ has $t$-order
$mn-m=m^2$, the third coordinate satisfies
\[
 z\equiv B^n-\frac{1+\lambda}{2}\,B A^n\pmod{t^{n^2}} .
\]
Indeed $n-m=1$ and the omitted terms have order at least
$n+2m^2\ge n^2$. The displayed polynomial has coefficients regular
at $s=0$, and both terms have order at least $n^2$ there.
The third coordinate of the given $W$-arc also has order $n^2$.
Thus the jets through order $n^2-1$ specialize to the prescribed
jets of $W$. This proves $j_{\min}\ge n^2$. Only the truncated
coefficients were shown to extend across $s=0$. An extension of the
whole family with the prescribed special arc would contradict
Nashness.

In particular, given any order $M$, choose an even $m\ge4$ with
$(m+1)^2>M$. On this normal surface of multiplicity two we have
\[
 P_M(W)\subseteq P_M(F),\qquad
 C_{X_m}(W)\not\subseteq C_{X_m}(F).
\]
Thus using the closure of liftable jets can also give the wrong
number of components if the order has been fixed in advance.
Indeed each component of the truncated image comes from at least
one Nash family. At order $M$ the two families above cannot give
distinct maximal members. The data used in
Theorem~\ref{main:jets} vary in this family.

One might attribute this behavior to the singularities of these
surfaces. Proposition~\ref{prop:sharpjets} will give the exact
orders detecting incomparability in a chain of Nash primes on terminal
hypersurface double points in every dimension at least three.

\subsection{Bounding cancellation on a Cartesian power}
We now use the same parametrization \eqref{eq:Fparam} to compare
orders on products. This takes a separate argument, since a
regular function on a fixed power can test coefficients of
arbitrarily high index.

\emph{The least weighted part.}
Let $P$ be any nonzero regular function on $X_m^k$. Reduce it to
its unique polynomial form with each $z^{(i)}$ occurring to exponent
at most one. Let $D$ be its smallest monomial weight for weights
$(1,2,n)$ on each copy. The table gives
\[
                       W^{[k]}(P)\ge m D .
\]
For the opposite estimate on $F$, a monomial calculation alone
would miss possible cancellation. Introduce a transcendental
$\epsilon$ and replace $A,B$ by $\epsilon A,\epsilon B$ in all
samples. Since $n-m=1$, the quotient $A^n/B^m$ acquires one
factor of $\epsilon$. Hence the coefficient of $\epsilon^D$ in
the resulting series is the weight $D$ part of $P$ evaluated at
\[
                  (A(it),B(it)^2,B(it)^n),\qquad 1\le i\le k .
\]
This is a nonzero homogeneous polynomial of degree $D$ in the
$2k$ samples considered as variables. Indeed, since $n$ is odd,
the exponent of $B(it)$ determines the exponent of $z^{(i)}$
by parity and then the exponent of $y^{(i)}$.

\emph{The order after sampling.}
Use \eqref{eq:scaledcoeff} with $l=1$ separately on $A,B$.
The resulting invertible linear change replaces the samples of
each series by variables of orders $1,\ldots,k$ with independent
initial coefficients. The polynomial remains homogeneous of
degree $D$, so each monomial has order at most $kD$. Independence
prevents cancellation among the terms of least order. Thus the
coefficient of $\epsilon^D$ has order at most $kD$.

At each $t$-order only finitely many powers of $\epsilon$ occur,
since $A^n/B^m$ has positive $t$-order. Transcendence therefore
prevents cancellation between distinct powers of $\epsilon$.
Scaling by $\epsilon$ preserves the genericity of the independent
coefficients of $A,B$, so this is a bound on the original valuation.
We have proved
\[
                F^{[k]}(P)\le kD\le mD\le W^{[k]}(P)
                            \qquad(k\le m).
\]
This finishes the proof of Theorem~\ref{main:lower}.

\begin{rem}
The example has fixed dimension two, embedding dimension three,
multiplicity two and fixed log discrepancies on the relative minimal
model. No bound depending only on those data is possible.
In terms of the larger Mather log discrepancy, $3m+2$, the lower
bound is quadratic for the ordinary jet order and linear for the
number of factors. Can one bound the number of factors in general
by a linear function of the two Mather log discrepancies?
\end{rem}

\subsection{Upper bounds in the same family}

One can also separate this pair without computing a polarization.
Write $k_{\min}$ for the least power on which the inequality fails.
Together with the lower bounds just proved, we obtain
\[
 n^2\le j_{\min}\le 2n^2-n,\qquad
 m<k_{\min}\le 2n^2-2n+1.
\]
We will use the same coefficient comparison for both upper bounds.
The least weight of a term of the surface equation is $2n$ for $F$,
whereas the equation is homogeneous of weight $2n^2$ for $W$.
We want the first discarded term to have weight strictly greater
than $2n^2$.

\emph{Step 1. Extract a polynomial solution.}
Take $k=2n^2-2n+1$. Record $k$ terms of each of $x,y,z$ starting
at indices $1,2,n$, respectively. Suppose either that
$F^{[k]}\le W^{[k]}$ or that $P_{2n^2-n}(W)\subseteq P_{2n^2-n}(F)$.
In either case the recorded tuple for $\gamma_W$ lies in the
closure of the tuples for $F$. For the power comparison this is
Lemma~\ref{mixed} with the indicated starting indices. For the
ordinary jet comparison it is projection, since the largest index
retained is $n+k-1=2n^2-n$.

By curve selection as in
Section~\ref{subsec:approxwedge} we get three polynomials
$x_s,y_s,z_s$ in $t$ over $\kk[[s]]$ retaining $k$ terms each
from these indices. Generically they come from the open contact
family of $F$ and they specialize to the corresponding truncations
of $\gamma_W$. Since omitting any one coefficient adds at least
$k$ to the lower bound on the order of its monomial, the surface
equation holds modulo $t^{2n+k}=t^{2n^2+1}$.

Give $t$ weight one and $s$ weight $\rho>0$. Choose the least
$\rho$ at which all three weighted orders reach $m,2n,n^2$,
respectively. This is the maximum of
$(d-j)/\ord_s c_j$ for nonzero coefficients $c_j(s)$ in indices
$j<d$ and the three corresponding targets $d$. It is positive
because the generic orders are smaller. Writing $\rho=l/e$ in
lowest terms, the three initial forms are
\[
 t^m U(T),\qquad t^{2n}V(T),\qquad t^{n^2}Z(T),
                   \qquad T=s^e/t^l.
\]
The three polynomials have nonzero constant terms and at least one
is nonconstant. We have $\deg U\le m-1$ and
\[
               Z^2=V(V^h-U^n)(V^h-\lambda U^n)
\]
by taking weight $2n^2$ in the equation.

\emph{Step 2. Bound the degree by counting four fibers.}
The ratio $R=U^n/V^h$ records the two branch factors through
the identity
\[
                  Z^2=V^n(1-R)(1-\lambda R).
\]
If $R$ is constant, coprimality of $n,h$ gives $U,V$ proportional
to $P^h,P^n$ for a polynomial $P$. The constant on the right
multiplying $V^n$ is nonzero since $Z(0)\ne0$. Oddness of $n$
then forces $P$ to be a square up to a scalar. Since $\deg U<m=2h$,
all three polynomials are constant, a contradiction.

Let $\delta>0$ be the degree of $R$ as a rational map, and let
$u,v$ count its distinct finite zeros and poles. At finite points
above $1$ and $1/\lambda$ the displayed identity forces the
ramification index to be even, except possibly where $V$ has
odd order. Such an exception has $n\ord U=h\ord V>0$, so
$\ord U\ge h$. Since $\deg U<2h$, at most one point is exceptional.
If the two fibers contain $a$ distinct finite points, their total
multiplicity is at least $2a-1$ and at most $2\delta$. Thus
$a\le\delta$.

The four fibers over $0,\infty,1,1/\lambda$ together contain
at least $4\delta-(2\delta-2)$ distinct points by Riemann--Hurwitz.
Counting finite points as above and allowing for infinity once gives
\[
                 2\delta+2\le u+v+\delta+1,
                 \qquad \delta\le u+v-1 .
\]
In particular $v\ge1$ since $u\le\delta$.

\emph{Step 3. Count the poles with multiplicity.}
At any finite pole let $\alpha=\ord U$ and $\beta=\ord V$.
The equation forces $\beta$ even, since $2\ord Z=\beta+2n\alpha$.
The pole order is
\[
 h\beta-n\alpha=m(\beta/2-\alpha)-\alpha
                 \ \ge\ m-\alpha\ \ge\ 1+u .
\]
Here the other $u$ points each consume at least one zero of $U$.
Consequently $\delta\ge v(1+u)>u+v-1$, a contradiction.

The contradiction excludes both comparisons in Step~1, which proves
the two upper bounds.

\section{Discrepancy along a chain of specializations}\label{sec:jump}

Consider a chain of strict specializations from $\alpha_v$ to
$\alpha_w$. Choose $g$ as in Section~\ref{sec:finite}, vanishing on
both centers. At a step preserving the order of $g$, high enough
truncations give distinct points of the same scheme of finite type.
The dimension of the point closure drops by at least one. What if
the order jumps?

Theorem~\ref{thm:bound} lets us make the same comparison by keeping
the other zeros that coalesce at the mark. Each moving zero adds
one parameter for its position and imposes contact conditions on
its arc. We will count these conditions with a pluricanonical form
regular on a resolution. Each moving zero will then impose at least
one condition, offsetting its free position. The strict specialization
still accounts for a drop of at least one. This proves
Theorems~\ref{main:jump} and~\ref{main:nash}. We then use the
inequality to determine which primes on a resolution can obstruct
Nashness, beginning with the exceptional primes on a minimal model.

\subsection{Changing the differential form}
Work on an affine chart $X=\Spec A$ containing the generic point of
$c_X(w)$ and hence the center points of all generalizations of
$\alpha_w$.
Let $\Omega=dy_1\wedge\cdots\wedge dy_n$ be the projection form
of Section~\ref{sec:finite}. Given a nonzero rational section $\sigma$
of the $m$-th tensor power of the canonical bundle on a smooth model,
put
\[
 A_\sigma(qE)=q\big(1+\ord_E(\sigma)/m\big),\qquad
 \rho=\Omega^{\otimes m}/\sigma=a/b',\quad a,b'\in A\setminus\{0\}.
\]
Require also that $ab'$ divide $g$ and take a resolution $f:V\to X$
as in Section~\ref{sec:finite} carrying the two primes. The contact codimension in
Lemma~\ref{lem:level} uses the numbers
\[
             1+e_i=A_\sigma(G_i)+G_i(\rho)/m .
\]
We can remove the correction term in a collision because the
\emph{total} order of $\rho$ is conserved.

Indeed, for $0\ne h\in A$ consider multiplication by $h$ modulo
$Q^{N-1}$ on the finite configuration scheme. All coordinates are
known to this precision. At a geometric point its corank is
\[
      \sum_{Q(c)=0}\min\big\{\ord_c h,(N-1)\ord_c Q\big\},
\]
by factoring over the distinct roots $c$. Here $\ord_c h$ is the
order on any exact arc lifting that factor. The corank can only
increase under specialization. If $h$ divides $g$, the minimum is
$\ord_c h$, since $\ord_c g=\ord_c Q$. The coranks for $h$ and
$g/h$ then add to $\deg Q$, so both are locally constant. Applying
this to $a$ and $b'$ gives local constancy of
$J_\rho=\frac1m\sum_{Q(c)=0}\ord_c\rho$.

For an arc point $\beta$ of positive finite order
$d_\beta=\ord_\beta g$, measure the dimension of its truncation
by the corrected difference
\[
 H_N(\beta)=nNd_\beta-\trdeg_\C\kappa(q_N(\beta))
                         -\frac{\ord_\beta\rho}{m}.
\]
The first term counts the projection coefficients and the second
is the dimension of the point closure. Lemma~\ref{lem:level} gives
\begin{equation}\label{eq:end}
 H_N(\alpha_v)= A_\sigma(v),\qquad H_N(\alpha_w)= A_\sigma(w)
\end{equation}
for every $N$ as in that lemma. Only the endpoints require this
identification. An intermediate point $\beta$ of the chain can
induce a divisorial valuation without being the generic point of
its maximal divisorial set. For instance, on the affine line write
$x(t)=\sum x_i t^i$. The generic point of $x_0=x_2=0$ lies strictly
between the generic points of $x_0=0$ and $x_0=x_1=x_2=0$, yet
it induces the same valuation as the first point.
With $g=x$ and $\sigma=dx$, the three values of $H_N$ are
$1,2,3$ for $N\ge3$.

\subsection{Counting the moving roots}
At a root with contacts $k_i$ along the $G_i$, the same corrected
count gives $\sum_i k_i A_\sigma(G_i)$ for a fixed position.
Allowing the position to vary subtracts one. In particular a
moving arc transverse to a single $G_i$ contributes $A_\sigma(G_i)-1$.

\begin{prop}\label{prop:chain}
Suppose $C_X(w)\subsetneq C_X(v)$ and choose a chain of $c$ strict
specializations from $\alpha_v$ to $\alpha_w$. At each step where
the $g$-order increases, one can choose additional roots with
contact vectors $(k_{ri})_i$ on $V$ whose multiplicities
$l_r=\sum_i k_{ri}d_i$ add up to the increase at that step.
Summing over the roots of all steps, one has
\begin{align}
 A_\sigma(w)-A_\sigma(v)
    &\ \ge\ c+\sum_r\left(\sum_i k_{ri} A_\sigma(G_i)-1\right),
       \label{eq:cost}\\
 w(h)&\ \ge\ v(h)+\sum_{r,i} k_{ri}G_i(h)
       \qquad(0\ne h\in A). \label{eq:orders}
\end{align}
The excess in \eqref{eq:cost} is an integer, and
\eqref{eq:orders} is an equality whenever $h$ divides $g$.
For a step given by a wedge with the specified endpoints, one can
use the actual nonzero roots of its prepared polynomial and their
contacts.
\end{prop}
\begin{proof}
Fix a finite set of nonzero functions $h$ to test in
\eqref{eq:orders}. Choose $N$ as in Lemma~\ref{lem:level} with
$N-1>w(h)$ for each test. Increase it to distinguish consecutive
points of equal $g$-order. All test orders are finite since $\alpha_w$ is fat, and distinct
arc points differ at a finite truncation.

\smallskip\noindent
\emph{One specialization in the marked scheme.}
Consider a step from $\beta$ to $\beta'$ and put
$d=d_\beta$, $\ell=d_{\beta'}$. In $\calM_{\ell,N}$ we claim that
$q_N(\beta')$ is a strict specialization of a configuration $\xi$
whose marked factor is $q_N(\beta)$. For $d=\ell$ take
$\xi=q_N(\beta)$. For $d<\ell$, apply Theorem~\ref{thm:bound} to
$D=\overline{\{q_N(\beta)\}}\subseteq\calF_{d,N}$, since
$\beta'\in\overline{T(D)}$. Take the generic point of a component
of the closure of $r_{\ell d}^{-1}(D)$ through $q_N(\beta')$.
Each component dominates $D$ on the locus of marked order $d$ by
the product description in Section~\ref{sec:finite}. Specialization
is strict since the marked order changes.

After a field extension lift the factors at the nonzero roots to
arcs by Lemma~\ref{lem:newton} and then to $V$ by properness.
Write $k_{ri}$ for the contacts at root $r$. Their multiplicities
$l_r=\sum_i k_{ri}d_i$ sum to $\ell-d$. If a wedge is given, use
its generic configuration and its actual arcs throughout. Preparation
and division as in Section~\ref{sec:order} give the required
specialization in $\calM_{\ell,N}$.

\smallskip\noindent
\emph{Orders.}
At $q_N(\beta')$ the corank for each test $h$ equals
$\ord_{\beta'}h\le w(h)<N-1$. Thus none of the terms in the
corank at $\xi$ can be truncated, for even one truncated term would
contribute at least $N-1$. Semicontinuity gives
\[
  \ord_{\beta'}h\ge\ord_\beta h+\sum_r\ord_r h
                 \ge\ord_\beta h+\sum_{r,i}k_{ri}G_i(h).
\]
The second inequality discards the effective part of $\divi_V h$
outside the $G_i$. Whenever $h$ divides $g$, both inequalities
are equalities by local constancy and the support of $\divi_V h$.
In particular, subtracting the equalities for $a,b'$ gives
\[
  \ord_{\beta'}\rho=\ord_\beta\rho+\sum_{r,i} k_{ri}G_i(\rho).
\]

\smallskip\noindent
\emph{Dimensions.}
Strict specialization gives the first inequality below.
For the second, label the roots after a finite extension.
The marked factor, the positions of the other roots and their
translated expansions determine $\xi$. Their joint transcendence
degree is at most the sum of the individual transcendence degrees.
Thus Lemma~\ref{lem:level} gives the bound even when the roots
satisfy relations.
\[
\begin{aligned}
 \trdeg_\C\kappa(q_N(\beta'))+1
   &\le \trdeg_\C\kappa(\xi)\\
   &\le \trdeg_\C\kappa(q_N(\beta))+
          \sum_r\left(nNl_r-\sum_i k_{ri}(1+e_i)+1\right).
\end{aligned}
\]
Substitute $\sum_r l_r=\ell-d$ and use the equality for $\rho$ to
cancel the correction terms. We get
\[
 H_N(\beta')-H_N(\beta)
 \ \ge\ 1+\sum_r\left(\sum_i k_{ri}A_\sigma(G_i)-1\right),
\]
with integral excess, the sum of the two dimension differences.
When the order stays fixed the sum is empty.

Summing over the chain and using \eqref{eq:end} proves the assertions
for our finite set of tests. Only finitely many contact lists can
occur, since $d_i>0$ and the total multiplicities are fixed. If no
list worked for all $h$, one failing test for each otherwise
admissible list would give a finite set contradicting what we just
proved.
\end{proof}

\paragraph{\textit{An alternative using chains of wedges}}
The discrepancy argument can also be made independently of the
effective bounds. Every point between $\alpha_v$ and $\alpha_w$
is stable, since $\alpha_w$ is stable and stability is preserved
under generalization \cite[Theorem~2.30(1),(2a)]{BLM}.
Its center is nongeneric since its $g$-order is at least $v(g)>0$,
so in fact it induces a divisorial valuation
\cite[Theorem~11.5(1)]{CDD}.

By \cite[Corollary~2.31]{BLM} refine each step into a finite chain
of wedges, keeping any prescribed wedges and omitting repetitions.
For every resulting step, preparation and division on the wedge
itself give the configuration $\xi$ used above, without appealing
to Theorem~\ref{thm:bound}. For equal marked orders one chooses
$N$ large enough to distinguish the two points, as before.
Apply the order and dimension calculations to these actual
configurations. Grouping the auxiliary roots by the original steps
gives the required multiplicities, since the changes of marked
order telescope. If the refined chain has $c'$ strict steps,
the excess in \eqref{eq:cost} acquires the nonnegative integer
$c'-c$. This proves Proposition~\ref{prop:chain} by the wedge
argument alone.

\subsection{From regular forms to log discrepancies}
Suppose $\sigma$ is regular on a smooth resolution over the chart.
Choose $V$ dominating that resolution. Each $A_\sigma(G_i)$ is
then at least one, so every root in \eqref{eq:cost} contributes
a nonnegative amount. Taking the supremum of chain lengths gives
\begin{equation}\label{eq:pluri}
 A_\sigma(w)-A_\sigma(v)\ \ge\ \dim\OO_{C_X(v),\alpha_w}.
\end{equation}
Indeed, prime chains in this local ring are precisely the chains
of specializations between the two points, with the endpoints
adjoined if necessary.

\begin{proof}[Proof of Theorem~\ref{main:jump}]
It suffices to find one such form computing $A_T$ at both endpoints.
By relative semiampleness choose $mK_T$ Cartier and generated over
the chart. The sections vanishing at either generic center on $T$
form a union of two proper linear subspaces. Choose a section
$\sigma$ outside this union. Its pullback to a common smooth
resolution $W$ is regular by canonicity, and at each endpoint prime
$H$ it has order $m\ord_H K_{W/T}$ because the section is a local
generator at the generic center. Thus \eqref{eq:pluri} gives the claim.

Over an affine chart of a normal $X$, start with a projective
resolution $V\to X$. The smooth variety $V$ is quasi-projective and
$K_V$ is relatively big since the generic fiber is a point.
Thus \cite[Theorem~1.2(1)]{BCHM} gives a relative minimal model $T$.
It is terminal since the birational contraction is $K_V$-negative.
Indeed on a common resolution the difference of the pullbacks of
$K_V$ and $K_T$ is effective, with positive coefficients on the
strict transforms of the contracted primes. Primes exceptional
over $V$ already have positive discrepancy there. Finally take
$D=rK_T$ Cartier with $r>0$. For $ar>1$ the divisor
$aD-K_T=(ar-1)K_T$ is relatively nef and big. The relative base
point free theorem \cite[Theorem~3.24]{KM} gives semiampleness.
\end{proof}

\subsection{Reading the discrepancies on the original resolution}

Let $X$ be normal with $\Sigma=\Sing X\ne\varnothing$. Work over
an affine chart and let $f:T\to X$ be a relative terminal minimal
model. We can measure $A_T$ on the given smooth resolution $V\to X$
without constructing $T$ or assuming that $V$ dominates it. Put
\[
  A_{\rm rel}(E)=1+
   \inf_{\substack{m\ge1\\0\ne\sigma\in H^0(V,mK_V)}}
                   \frac{\ord_E(\sigma)}{m}.
\]
Compute the order of the rational $m$-pluricanonical form $\sigma$
on a smooth model carrying $E$. Localizing at the generic point of
$c_X(E)$ leaves the infimum unchanged since denominators there
have order zero.

\begin{prop}\label{prop:rel}
In every dimension $A_{\rm rel}(E)=A_T(E)$ for any relative terminal
minimal model. The infimum is a minimum for all primes in one
sufficiently divisible degree. For homogeneous generators $\sigma_j$
of positive degrees $m_j$ of the relative pluricanonical algebra
over the affine base, or of any sufficiently divisible Veronese
subalgebra, one has
\[
             A_{\rm rel}(E)
              =1+\min_j\frac{\ord_E(\sigma_j)}{m_j}.
\]
\end{prop}
\begin{proof}
Taking powers does not change normalized orders, so we may restrict
to degrees divisible by a fixed integer. Choose it so that $mK_T$
is Cartier and generated for all these degrees. On a common smooth
resolution the sections of $mK_V$ and $mK_T$ give the same regular
pluricanonical forms. Indeed pullback is regular by canonicity, and
descent follows by checking at the generic points of divisors and
using normality.

A local generator of $mK_T$ at the generic point of $c_T(E)$ has
order $m(A_T(E)-1)$ along $E$. A regular multiple can only increase
the order, and generation gives a section attaining equality at
each center. This proves the first two assertions.

The algebra in these divisible degrees is finitely generated by
semiampleness, or by \cite[Theorem~1.2(3)]{BCHM}.
A product has normalized order
equal to the degree-weighted average of those of its factors.
Base coefficients have nonnegative order and a sum in one degree
cannot have smaller order than its least term. Hence the minimum
is attained on the generators.
\end{proof}
In particular $\Arel$ is independent of the model $T$. When $X$
is canonical, $K_T-f^*K_X$ is effective by canonicity, exceptional
over $X$ and nef over $X$. It vanishes by the negativity lemma
\cite[Lemma~3.39]{KM}. Thus $\Arel=A_X$ in this case.

\subsection{Terminal valuations and the first possible obstructions}

\begin{proof}[Proof of Theorem~\ref{main:nash}]
If $E$ is not Nash, there is a Nash prime $F$ on the resolution
list with $C_X(E)\subsetneq C_X(F)$. Closedness of the order
conditions gives $F\le_X E$, and \cite[Corollary~11.7]{CDD} gives
$\widehat A_X(F)<\widehat A_X(E)$. For any $T$ in
Theorem~\ref{main:jump} we have
\begin{equation}\label{eq:obstruction}
               A_T(E)\ge1+A_T(F)\ge2 .
\end{equation}
This proves (3).

Take $T$ to be a relative terminal minimal model. The least value
of $\Arel$ on the finite resolution list is the minimum over
\emph{all} primes centered in $\Sigma$. Indeed, a prime outside
the list cannot be Nash and hence, by \eqref{eq:obstruction}, has
value at least one greater than this least value. The same inequality
now gives the interval in (1). When $\Arel(E)=2$, necessarily
$\Arel(F)=1$. By terminality $F$ is a divisor on $T$, and by
normality of $X$ it is exceptional over $X$, hence belongs to
$\Ter(X)$. Conversely containment in any such family is strict
because the two discrepancies differ. This proves (1).

If $X$ is canonical use $T=X$ in \eqref{eq:obstruction}. Then
$A_X(F)\ge\mu$, and when $X$ is terminal $A_X(F)>1$ since $F$
is exceptional over $X$. This proves (2).
\end{proof}

Taking $\Arel(E)=1$ in this proof gives an independent proof of
\cite[Theorem~1.1]{dFD} in the present setting. The bound in (1) is sharp whenever
$\Ter(X)\ne\varnothing$. Indeed, if $D$ is a terminal valuation, work
near a smooth point of $T$ where $D$ is smooth. Blow up a smooth
codimension-two center contained in $D$, taking the closure of the
center if necessary. The generic blowup prime $E$ has $\Arel(E)=2$.
Its arcs on $T$ are centered on $D$ in the smooth locus, hence
$C_X(E)\subsetneq C_X(D)$. Thus value two can fail as soon as
there is even one terminal valuation.

\begin{cor}[Comparison on one resolution]\label{cor:combined}
Let $E_1,\ldots,E_s$ be the prime components above $\Sigma$ on
a projective log resolution of its ideal. Choose a common $k$
as in Theorem~\ref{main:powers}(3) and an $m\ge m_0$ as in
Theorem~\ref{main:jets}(2). For $E$ on the list consider only
the primes $F$ on it satisfying
\[
 c_X(E)\subseteq c_X(F),\qquad \Arel(F)\le \Arel(E)-1 .
\]
Then the following are equivalent.
\begin{enumerate}
\item $E$ is Nash.
\item For every such $F$, $F^{[k]}\nleq_{X^k}E^{[k]}$.
\item For every such $F$, $P_m(E)\not\subseteq P_m(F)$.
\end{enumerate}
In increasing order of $\Arel$ it suffices to test the primes
already retained. The number $\murel$ is the least value on the
list, and $\Ter(X)$ consists exactly of its entries of value one.
\end{cor}
\begin{proof}
Any failure of maximality gives a containing Nash family as in
\eqref{eq:obstruction}. Its prime has already been retained, by
induction on the ordered list. Either test detects this inclusion
by Theorems~\ref{main:powers} and~\ref{main:jets}. Conversely,
an inclusion detected here is strict since the discrepancies
differ. The last assertions follow from the preceding proof.
\end{proof}

This comparison does not require a degree bound for generators
of the pluricanonical algebra. If generators are known,
Proposition~\ref{prop:rel} gives the exact discrepancies. Even
a single nonzero regular $m$-pluricanonical form $\sigma$ on $V$
is useful. By \eqref{eq:pluri}, a strict inclusion requires
\[
              \ord_E(\sigma)-\ord_F(\sigma)\ge m .
\]
Thus $\ord_E(\sigma)<m$ proves Nashness, and any violation of
the displayed inequality removes a pair from consideration.
Without any pluricanonical data one can simply use the procedure
of Section~\ref{subsec:procedure}.

\subsection{An auxiliary boundary}
For a pair of primes left undecided by Theorem~\ref{main:jump},
we can vary the form in \eqref{eq:pluri}. A section of a log
canonical bundle may have poles along the boundary. Clearing them
adds a known order at each endpoint.

Let $B$ be an effective $\Q$-Cartier boundary on $X$ and $B_V$ its
strict transform on a resolution $V$. Suppose $(Y,\Delta)$ is a
good relative log minimal model of $(V,B_V)$. We use that
$K_Y+\Delta$ is semiample over $X$ and that on a common resolution
$p:W\to V$, $q:W\to Y$ one has
\[
 p^*(K_V+B_V)=q^*(K_Y+\Delta)+P,\qquad P\ge0 .
\]
For a prime $H$ carried by $W$ write
\[
 A_{Y,\Delta}(H)=1+\ord_H\big(K_W-q^*(K_Y+\Delta)\big).
\]
Use a higher model if necessary, and extend by homogeneity to
integral divisorial valuations $u$. Put
$H_B(u)=A_{Y,\Delta}(u)+u(B)$, where $u(B)=u(h)/m$ if
$mB=\divi(h)$ locally at the center.

In the next corollary the possible containing primes $F$ for a prime
$E$ over $\Sigma$ may be restricted to the finite resolution list
satisfying the order and Mather inequalities of
Theorem~\ref{main:nash}.

\begin{cor}\label{cor:aux}
Suppose $C_X(w)\subsetneq C_X(v)$ and set
$c=\dim\OO_{C_X(v),\alpha_w}$. Then $H_B(w)\ge H_B(v)+c$.
In particular, a sufficient condition for $E$ to be Nash is that
\[
          A_{Y,\Delta}(E)-A_{Y,\Delta}(F)+E(B)-F(B)<1
\]
for each possible containing prime $F$. The data may be chosen
separately for each comparison. If $E$ is retained on $Y$ with
$A_{Y,\Delta}(E)=1$ and the possible containing primes satisfy
$A_{Y,\Delta}(F)\ge1$, it suffices to check $E(B)-F(B)<1$ for all of them.
\end{cor}
\begin{proof}
Choose $m$ so $mB=\divi(h)$ locally and $m(K_Y+\Delta)$ is Cartier
and generated. As in the proof of Theorem~\ref{main:jump}, choose a
section avoiding both centers. Viewed as a rational $m$-pluricanonical
form $\tau$, it satisfies $\divi_Y\tau+m\Delta\ge0$. Pulling back to
$W$ and adding $mP$ yields
\[
 p^*(\divi_V\tau+mB_V)=q^*(\divi_Y\tau+m\Delta)+mP\ge0 .
\]
Here the canonical divisors are chosen compatibly. Pushing forward
gives $\divi_V\tau+mB_V\ge0$. Since the total transform of $B$
dominates $B_V$, the form $\sigma=h\tau$ is regular on $V$.
At both endpoints $A_\tau=A_{Y,\Delta}$, so $A_\sigma=H_B$.
Now apply \eqref{eq:pluri}. The sufficient conditions follow because
any strict inclusion requires an increase of at least one.
\end{proof}

\subsection{When the discrepancy increases by exactly one}
For canonical $X$, a strict specialization already accounts for
one unit of log discrepancy. If this is the entire increase, each
moving root must contribute zero. We need this observation both for
the interpolation lists of Section~\ref{sec:interp} and for the
actual roots of a wedge.

\begin{cor}[A discrepancy difference of one]
Suppose $X$ is canonical and $A_X(E)=A_X(F)+1$, with
$d_E=E(g)>d_F=F(g)$. Work locally with a generator $\sigma$ of
$mK_X$ and require $g$ to be divisible by the regular function
$\rho=(dy_1\wedge\cdots\wedge dy_n)^{\otimes m}/\sigma$.
Every list realizing the incidence in Theorem~\ref{t:int} then
satisfies $A_X(G_{i_j})=1$ for every auxiliary input. In particular
for terminal $X$ only strict transforms can occur as auxiliary inputs.
\end{cor}
\begin{proof}
Reduce to the truncation with precisions $Q^N$ and $Q^{N-1}$ as in
the proof of Theorem~\ref{t:int}. On the closure of the separated
image in the marked scheme the total order of $\rho$ is constant
by local constancy of $J_\rho$. Set $\delta=nNd_E-E(\rho)/m$.
By Lemma~\ref{lem:level} the separated image has dimension
\[
  \delta-A_X(F)-\sum_{j=1}^k (A_X(G_{i_j})-1).
\]
Its closure contains $D_{E,N}$ of dimension $\delta-A_X(E)$ over
$Q=t^{d_E}$. Since there is at least one moving root, the inclusion
is proper. The dimension difference is therefore at least one,
forcing the sum of the nonnegative terms to vanish.
\end{proof}

\begin{cor}\label{c:noextra}
Suppose $X$ is canonical and write $\mu$ for the minimum log
discrepancy over $\Sigma$. Let $v,w$ be integral divisorial valuations
centered in $\Sigma$ with
\[
  C_X(w)\subsetneq C_X(v),\qquad A_X(w)-A_X(v)<\mu .
\]
There exists a wedge from $\alpha_v$ to $\alpha_w$, and on every
such wedge the inverse image of $\Sigma$ is supported on $t=0$.
In particular this holds on a terminal $X$ for primes $F,E$ over
$\Sigma$ with $C_X(E)\subsetneq C_X(F)$ and $A_X(E)=A_X(F)+1$.
\end{cor}
\begin{proof}
Existence follows from Corollary~\ref{cor:strong}. For any such
wedge apply Proposition~\ref{prop:chain} with its actual roots and
a local generator $\sigma$ of $mK_X$. Include in $g$ a function
vanishing on $\Sigma$ and principalize $\mathcal I_\Sigma$ when
resolving $g$.

The inverse image contains $t=0$ since the generic arc is centered
in $\Sigma$. Fatness of the special arc excludes the branch $s=0$.
Every additional branch would therefore give a nonzero moving root
by preparation. Its lifted arc meets a prime over $\Sigma$
by principalization, so this root contributes at least $\mu-1$.
All other contributions are nonnegative by canonicity. Thus
\eqref{eq:cost} would give $A_X(w)-A_X(v)\ge1+(\mu-1)=\mu$.
For terminal $X$ we have $\mu>1$, proving the last assertion.
\end{proof}

\section{An integral obstruction on a singular variety}\label{sec:sum}

We now assume only that $X$ is normal and $\Q$-Gorenstein, so
some positive multiple of $K_X$ is Cartier. The moving roots in
\eqref{eq:cost} may contribute negative numbers. There is still a
restriction on the \emph{fractional parts} of the discrepancies.
For a prime $F$ write $a_X(F)=A_X(F)-1$. A root with contacts
$k_i$ contributes
\[
 \sum_i k_i A_X(G_i)-1
      =\sum_i k_i a_X(G_i)+\left(\sum_i k_i-1\right).
\]
The term in parentheses is a nonnegative integer. Thus each
nonintegral contribution can be traced to a prime $G_i$ above the
singular locus. We show that one can go further and express it in
terms of Nash primes alone.

\begin{thm}\label{thm:sum}
If a prime $E$ centered in $\Sigma$ is not Nash, there exist Nash primes
$F_1,\ldots,F_s$, with repetitions allowed, and an integer $L\ge1$ such that
\begin{equation}\label{eq:sum}
 E(h)\ge\sum_{j=1}^s F_j(h)\quad (0\ne h\in\OO_{X,\eta_{c_X(E)}}),
 \qquad
 a_X(E)= L+\sum_{j=1}^s a_X(F_j).
\end{equation}
One can take $F_1$ to be any given Nash prime with
$C_X(E)\subsetneq C_X(F_1)$. In particular $1\le s\le E(\mathcal I_\Sigma)$.

For any finite list of integral $\Q$-Cartier Weil divisors $B$ defined
near $\eta_{c_X(E)}$, one can impose simultaneously
\[
                 E(B)-\sum_j F_j(B)\in\Z .
\]
\end{thm}
\begin{proof}
We argue by induction on $E(\mathcal I_\Sigma)$. Fix $F_1$ as in
the statement. Shrink to an affine chart where $mK_X$ has a
generator $\sigma$ and every $mB$ is principal for a common $m$.
Include in $g$ a function vanishing on $\Sigma$ and the numerators
and denominators of the equations of the $mB$.

Apply Proposition~\ref{prop:chain} to the single specialization
from $\alpha_{F_1}$ to $\alpha_E$. Here $A_\sigma=A_X$. The
equality case of \eqref{eq:orders} for factors of $g$, applied to
the numerator and denominator for $mB$, gives
\[
             E(B)=F_1(B)+\sum_{r,i} k_{ri}G_i(B).
\]
Make a list starting with $F_1$ and appending each $G_i$ with
multiplicity $\sum_r k_{ri}$. By the expansion preceding the
theorem, the integer $L$ in \eqref{eq:sum} is initially one plus
the integral excess in \eqref{eq:cost} and the sum of the terms
$\sum_i k_{ri}-1$. Remove all entries with generic center in the
smooth locus. Their discrepancies are nonnegative integers, which
we add to $L$, and their orders on each $B$ are integral since
Weil divisors are Cartier there.

The list now satisfies all assertions except possibly Nashness of
the entries after $F_1$. Indeed \eqref{eq:orders} persists on
deleting entries. Any denominator of value zero at $E$ has value
zero at every remaining entry. Thus their centers contain $c_X(E)$
and the order comparison holds on the indicated local ring.
Taking the minimum over generators of $\mathcal I_\Sigma$ shows
that the sum of its orders on the list is at most
$E(\mathcal I_\Sigma)$. Each entry contributes at least one.

Since $F_1$ is present, each other entry has strictly smaller
order on $\mathcal I_\Sigma$ than $E$. Replace each non-Nash
entry by its list from induction and add the resulting positive
integer to $L$. The inclusions of centers ensure that the original
functions and divisors remain defined at all the required generic
points. Substitution preserves the inequalities, the discrepancy
identity and the congruences, and the same order bound controls the
final length.
\end{proof}

For instance, if $E(\mathcal I_\Sigma)=1$, failure of Nashness
requires a single Nash prime with discrepancy smaller by a positive
\emph{integer}, even when $X$ is noncanonical. In general one can
enumerate multisets of bounded size from the resolution list and
exclude them by the discrepancy equality, by congruences or by
testing orders on a finite selection of functions. If all the
multisets are excluded, $E$ is Nash. Proposition~\ref{prop:four-endpoint}
illustrates how a single Weil divisor can give the decisive congruence.

\section{Bounding discrepancy by deforming an arc}\label{sec:estimate}

We turn from sufficient conditions for Nashness to necessary ones.
For a Nash prime $E$ we count the independent coefficients of its
generic arc twice. The equations of $X$ give a lower bound. If
there were fewer independent coefficients, the arc would deform in
a larger family. A resolution gives an upper bound because its
differential loses rank on truncated arcs. Both counts involve
a Jacobian minor of the defining equations. It cancels in the
comparison, leaving a bound on the discrepancy. When this bound is
the minimum log discrepancy, it gives the converse to the sufficient
condition of Theorem~\ref{main:nash}. This is how we prove
Theorem~\ref{main:maximal} at the end of the section.

\subsection{How many coefficients are free?}
We allow an optional parameter $\lambda$ for moving the center of
the arc in Sections~\ref{sec:lci} and~\ref{sec:cover}. Put
$\epsilon=1$ if present and $\epsilon=0$ otherwise.

Over a field $k$ of characteristic zero consider $c$ equations
$F(t,Y;\lambda)=0$ in $n+c$ series $Y=(Y',Y'')$, where $Y'$ has
length $n$ and $Y''$ length $c$. Each coefficient of $t$ in $F$
is polynomial in $Y$ over $k[[\lambda]]$. Fix a solution $Y^*$ at
$\lambda=0$ over an algebraically closed extension $K/k$ with
\[
  J=\partial F/\partial Y'',\qquad d=\ord_t\det J(t,Y^*;0)<\infty .
\]
Take $d=0$ if $c=0$. We call the $Y'$ free because the linearization
in $Y''$ is invertible over $K((t))$. Let $b_L$ be the transcendence
degree over $k$ of the coefficients of $Y^{*\prime}$ modulo $t^L$.

A formal deformation is a solution over $K'[[s,t]]$ for some
field extension $K'/K$, with $\lambda(s)\in sK'[[s]]$ if present,
specializing to $Y^*$ at $s=0$. At $\lambda=0$ the coefficients
of $F=0$ cut out a scheme over $k$. Two solutions give the same
point of this scheme precisely when their coefficients satisfy
the same polynomial relations over $k$.

\begin{lem}\label{lem:lower4}
Assume that in every formal deformation $\lambda(s)$ is identically
zero and the generic solution represents the same point of the
coefficient scheme over $k$ as $Y^*$. Then, for arbitrarily large $L$,
\[
                         b_L\ge nL-d+\epsilon .
\]
\end{lem}
\begin{proof}
If $d=0$, the implicit function theorem permits arbitrary variations
of the free series and any parameter. Hence $\epsilon=0$. Adding
$s$ times independent indeterminates to the first $L$ coefficients
of the free series gives $b_L=nL$ by the hypothesis.

Let $d>0$ and take $L=Nd$ with $N\ge3$. We give lower and upper
bounds on the dimension of a single formal germ. Use a monic
polynomial $Q$ of degree $d$ and polynomial representatives for
$Y$ modulo $Q^N$. Complete the coefficient space over $K$ at
$Q=t^d$, $Y=Y^*\bmod t^L$, $\lambda=0$ and impose
\[
              F=0\bmod Q^N,\qquad \det J=0\bmod Q .
\]
These remainders exist by Weierstrass division. There are
$(n+c)L+d+\epsilon$ variables and $cL+d$ equations. Thus the
dimension is at least $nL+\epsilon$.

\smallskip\noindent
\emph{Which coefficients can vary on this germ?}
Take any formal curve through the specified point. Add multiples
of $Q^N$ to restore the tails of $Y^*$ at $s=0$. Since $\det J$ is
$Q$ times a unit, we can correct $Y''$ by Newton iteration as in
Lemma~\ref{lem:newton}. The first correction lies in $(Q^{N-1})$.
A correction in $(Q^a)$, $a\ge2$, preserves the determinant condition
and gives the next one in $(Q^{2a-1})$. All corrections vanish at
$s=0$ because the initial error does and $Q(0,t)=t^d$ is a
nonzerodivisor. The limit therefore deforms $Y^*$ with the given
free series modulo $Q^N$.

By hypothesis $\lambda=0$ along the curve, and the generic
determinant still has $t$-order $d$ since its coefficients are
polynomial in those of the solution. Since it is a unit times the monic
degree $d$ polynomial $Q$, we have $Q=t^d$. The free coefficients
modulo $t^L$ thus lie in their original Zariski closure over $k$,
of dimension $b_L$.

These conditions hold on the entire reduced formal germ. Indeed,
an equation failing on a component gives a nonzero nonunit in
its complete local domain. Extend it to a system of parameters
and kill the other parameters. On a one-dimensional branch of the
quotient it remains nonzero, since killing it as well gives dimension
zero. Normalization gives a formal curve contradicting the preceding
paragraph.

\smallskip\noindent
\emph{How many dependent coefficients remain?}
At the specified point the derivative of the first congruence in
$Y''$ is $J$ modulo $t^L$. Its kernel has dimension $d$ by Smith
normal form, since the elementary divisor exponents sum to $d<L$.
Thus $cL-d$ dependent coefficients can be eliminated by the formal
implicit function theorem. Only $d$ remain besides the free
coefficients, with $Q,\lambda$ fixed on the reduced germ.
At $Q=t^d$ the free representatives are precisely the first $L$
coefficients. The completion at the given point of their Zariski
closure after extension from $k$ to $K$ has dimension at most $b_L$.
Thus the dimension of the reduced germ is at most $b_L+d$. Comparing with $nL+\epsilon$
proves the lemma.
\end{proof}

\subsection{The bound from a resolution}
The upper bound uses the following elementary observation, also
useful for arcs lifted to a finite cover.

\begin{lem}\label{lem:variations}
Let $U\in K[[t]]^n$ for a field extension $K/k$ of characteristic
zero. Suppose that $M$ is an $n\times n$ matrix over $K[[t]]$ with
$e=\ord_t\det M<\infty$, and that every $k$-derivation $\delta$
of $K$ satisfies $\delta U\in M K[[t]]^n$ when applied coefficientwise.
For $L>e$ the coefficients of $U\bmod t^L$ have transcendence degree
over $k$ at most $nL-e$.
\end{lem}
\begin{proof}
The space of variations of these coefficients has dimension equal
to their transcendence degree. Indeed a transcendence basis chosen
among them can be varied arbitrarily by extending it to one of $K/k$,
and separability then determines the remaining variations.
The image of $M$ modulo $t^L$ has dimension $nL-e$ by Smith normal
form, so the inclusion gives the bound.
\end{proof}

Let $X$ have dimension $n$ and suppose it is normal and a local
complete intersection near a closed point $p$. In a smooth ambient
space of dimension $n+c$ take local \'etale coordinates $x_i$
vanishing at $p$ and equations $P_1,\ldots,P_c$ for $X$. A
presentation is minimal if the ambient dimension is $\dim T_pX$.
One obtains it by first eliminating equations with independent
differentials at $p$.

Let $E$ be a prime centered at $p$. If the coordinates of its generic
arc vanish to orders at least $w_i>0$, we may divide out the known
powers of $t$ before counting coefficients. Give $x_i$ weight $w_i$
and let $m_j$ be a lower bound on the monomial weights in the
Taylor expansion of $P_j$. We may round $m_j$ up to an integer
since all those weights are integral.

\begin{prop}\label{p:weight}
If $E$ is Nash, then for any such positive integer weights $w_i\le E(x_i)$,
\[
                      A_X(E)\le\sum_i w_i-\sum_j m_j .
\]
The bound holds also if $C_X(E)$ is maximal among arc families
centered at the specified point.
\end{prop}
\begin{proof}
\emph{The equations give a lower bound.}
Represent $\alpha_E$ by a generic transverse arc on a smooth model
and put $x_i=t^{w_i}Y_i$. Choose $c$ dependent coordinates $x''$
with $\det P_{x''}$ nonzero along the generic arc and put
$a=\ord_t\det P_{x''}$. The system of Lemma~\ref{lem:lower4} is
\[
 F_j=t^{-m_j}P_j(t^wY),\qquad
 d=a+\sum_{i\text{ dependent}}w_i-\sum_jm_j .
\]
The formula for $d$ follows by factoring the indicated powers of
$t$ out of the columns and rows of the Jacobian. Every deformation
gives arcs centered at $p$. The generic arc specializes to $\alpha_E$,
so maximality forces equality of the two arc points. The $Y_i$
can be recovered from the arc, coefficient by coefficient. This
reasoning applies in formal coordinates as well, since any finite
truncation uses only finitely many Taylor coefficients. Thus
$b_L\ge nL-d$ for arbitrarily large $L$.

\smallskip\noindent
\emph{The resolution gives an upper bound.}
Take \'etale coordinates $z_1,\ldots,z_n$ on the model at the
generic point of $E$, with $E=(z_1=0)$. The logarithmic frame
\[
              D=(z_1\partial_{z_1},\partial_{z_2},\ldots,\partial_{z_n})
\]
consists of derivations preserving all powers of $(z_1)$. Thus the
matrix with rows $t^{-w_i}D x_i$ for the free coordinates has
entries in $K[[t]]$ along the transverse arc. Its determinant has
order
\[
                  e=A_X(E)+a-\sum_{i\text{ free}}w_i .
\]
Indeed, by adjunction the wedge of the free differentials equals
$\det P_{x''}$ times a canonical generator up to a unit. Its
pullback therefore has order $A_X(E)-1+a$. Evaluation on $D$
adds one, and rescaling the rows subtracts the free weights.

Write $M$ for this matrix. For each $\C$-derivation $\delta$ of
the coefficient field the chain rule gives
\[
  \delta Y'=M\,(\delta z_1/z_1,\delta z_2,\ldots,\delta z_n)^{\mathsf t}.
\]
The quotient is integral since $z_1$ has order one and $\delta$
fixes $t$. Lemma~\ref{lem:variations} now gives, for arbitrarily
large $L$,
\[
                 nL-d\le b_L\le nL-e.
\]
Thus $e\le d$. Canceling the common minor order $a$ gives the bound.
\end{proof}

In a minimal presentation the equations have order at least two.
Taking all weights one and $m_j=2$ gives $A_X(E)\le n-c$.
For general singularities the same count controls a discrepancy
defined directly by differentials.

\begin{cor}\label{c:mj}
Let $p$ be a closed point of an arbitrary $n$-fold $X$, of embedding
codimension $c=\dim T_pX-n$. Every Nash prime centered at $p$
satisfies the Mather--Jacobian log discrepancy bound
\[
           A_X^{\MJ}(E):=\widehat A_X(E)-E(\Jac_X)\le n-c .
\]
Here $\widehat A_X(E)$ is one plus the order of the pullback of top
differentials and $\Jac_X=\operatorname{Fitt}_n\Omega_X$ denotes
the Jacobian ideal, generated locally by the minors of size $c$
in a minimal smooth presentation.
\end{cor}
\begin{proof}
Choose $c$ general combinations $P_j$ of local defining equations
in the minimal ambient space and general linear coordinates.
We can simultaneously arrange $a=E(\Jac_X)$ for the chosen minor
and order $\widehat A_X(E)-1$ for the free differential wedge, since
each is an open condition attained by some choice of minors. The
equations have order at least two. The complete intersection they
cut out agrees with $X$ near its generic point by the nonzero minor.
Every formal deformation in it of the specified fat arc factors
through $X$. Indeed the generic point of the source maps into this
same open set, and the source is integral. Apply the two counts
above with unit weights and $m_j=2$. Now $e=\widehat A_X(E)-n$
and $d=E(\Jac_X)-c$. The inequality $e\le d$ gives the claim.
\end{proof}

\subsection{When the upper bound equals the minimum}\label{subsec:maximal}

We now prove Theorem~\ref{main:maximal}. Shrink around $p$ so that
$\Sigma=\{p\}$. Write $X=H_1\cap\cdots\cap H_c$ in a smooth ambient
variety $B$ of dimension $n+c$, where $H_i$ is defined by $f_i$.
Minimality of the embedding says that all $f_i$ have order at least
two at $p$. Set $\mu=\mld_p(X)=n-c$. The hypothesis of canonicity
ensures $\mu\ge1$.

\begin{proof}[Proof of Theorem~\ref{main:maximal}(1)]
Every minimizing prime is Nash by Theorem~\ref{main:nash}(2).
Conversely, Proposition~\ref{p:weight} with all $w_i=1$ and all
$m_j=2$ gives, for a Nash prime centered at $p$,
\[
                 \mu\le A_X(E)\le n+c-2c=\mu .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:maximal}(2)]
We follow the ambient cylinder argument of
\cite[proof of Theorem~28]{dFW}. We spell out where the positivity
of $\mu$, in place of the equality $\mu=1$, suffices.

\smallskip\noindent
\emph{From jets to a divisor over the ambient variety.}
For $m\ge1$ let $D$ be an irreducible component of $J_m(X)_p$,
the fiber of $J_mX$ over $p$. Let $V$ be the inverse image of
$D$ in $B_\infty$. This is an irreducible closed cylinder, since
$B$ is smooth. Fixing the center imposes $n+c$ conditions.
On centered jets the terms of degrees zero and one of every $f_i$
vanish automatically. Hence
\[
       \codim(V,B_\infty)=\codim(D,J_m B)
              \le n+c+c(m-1)=\mu+c(m+1).
\]
The cylinder is defined by finitely many coefficients and has
unrestricted higher coefficients in smooth coordinates. Since
its center is $p$, its generic arc gives a divisorial valuation
$v=qF$ by \cite[Theorem~2.7]{ELM}. Maximality gives
$V\subseteq C_B(v)$ by \cite[Remark~2.11]{dFEI}, and
$\codim(C_B(v),B_\infty)=qA_B(F)$ by \cite[Theorem~3.8]{dFEI}
since $B$ is smooth. In particular,
$qF(H_i)\ge m+1$ for every $i$. Inversion of adjunction
\cite[Theorem~1]{dFW} gives $\mld_p(B,\sum_i H_i)=\mu$, so
\[
 \mu\ \ge\ \codim(V,B_\infty)-c(m+1)
      \ \ge\ q\Big(A_B(F)-\sum_i F(H_i)\Big)
      \ \ge\ q\mu .
\]
Thus $q=1$ and $F$ computes this ambient minimum. We also obtain
$V=C_B(F)$. Indeed strict containment in the irreducible closed
set $C_B(F)$ would give strict inequality of codimensions, as
is seen by projecting to a sufficiently high level defining the
cylinder $V$.

\smallskip\noindent
\emph{From the ambient divisor to a Nash prime.}
The equality case of inversion of adjunction
\cite[proof of Theorem~1 and Remark~2]{dFW} gives a component of
$C_B(F)\cap X_\infty$ of the form $C_X(E)$, where $E$ is a prime
centered at $p$ and $A_X(E)=\mu$. To recall the equality argument,
one takes a component whose general arc leaves the singular locus.
The comparison of codimensions there gives a valuation $rE$
with $rA_X(E)\le A_B(F)-\sum_i F(H_i)$. Since $\mu>0$, equality
forces $r=1$, and equality of the codimensions identifies the
component with $C_X(E)$. Here the existence of arcs leaving $p$
can also be seen directly. The constant $m$-jet belongs to $D$
by rescaling, and replacing $t$ by $t^{m+1}$ in a fat arc at $p$
gives a fat arc with this jet.

By (1), $C_X(E)$ is already a Nash component. This is the step
for which \cite[proof of Theorem~28]{dFW} uses a crepant exceptional
divisor when $\mu=1$. For $\mu>1$, no prime over $p$ is crepant,
but the argument just given still yields $P_m(E)\subseteq D$.
At order zero the assertion is immediate.

\smallskip\noindent
\emph{When is the correspondence bijective?}
Let $\ell\ge e+\max\{e,m_0\}$ and write $m=\ell-e$. Each component
$D$ of $J_\ell(X)_p$ contains $P_\ell(E)$ for a Nash prime $E$.
Since $E$ occurs on the resolution, $E(\Jac_X)\le e$, so the
generic Jacobian order of $D$ is at most $e$. By
\eqref{eq:project-jet}, its image closure at level $m$ is contained
in $N_m^{\rm lift}$. It contains $P_m(E)$, which is an irreducible
component of that locus by Theorem~\ref{main:jets}(2). The image
closure is irreducible, hence equals $P_m(E)$. Thus all the
components pass both tests of Theorem~\ref{main:jets}(3).
Conversely, for every Nash prime $E$ the irreducible set
$P_\ell(E)$ lies in at least one such component. Theorem~\ref{main:jets}(3)
gives uniqueness, and distinct Nash primes have incomparable
images at level $m$. This proves the claimed bijection.
\end{proof}

The proof identifies a Nash family inside the inverse image of
each jet component. It does not assert that the truncation of
that family is dense in the component. At a small order several
different Nash families can have jets in the same component, as
will occur in Section~\ref{subsec:many}. We first give a version
for higher orders of the defining equations, then measure how
much of each component comes from arcs.

\begin{cor}\label{cor:higherorders}
Let $p$ be an isolated canonical complete intersection singularity
of dimension $n$, defined in a smooth ambient space of dimension
$n+c$ by equations $f_i$ of orders $s_i\ge2$ at $p$.
Both conclusions of Theorem~\ref{main:maximal} hold with $n-c$
replaced by $\mu$ if
\[
             \mu=\mld_p(X)=n+c-\sum_i s_i\ge1 .
\]
\end{cor}
\begin{proof}
Use $m_i=s_i$ in Proposition~\ref{p:weight} for the first assertion.
For the second, put $h_i=\max\{s_i,m+1\}$. Among centered $m$-jets
the equation $f_i$ imposes at most $h_i-s_i$ conditions. Thus
\[
 \codim(V,B_\infty)\le n+c+\sum_i(h_i-s_i)=\mu+\sum_i h_i .
\]
Also $qF(H_i)\ge h_i$ because the generic arc of $V$ is centered
at $p$ and solves the equations modulo $t^{m+1}$. Replacing
$c(m+1)$ by $\sum_i h_i$ in the chain of inequalities above
again gives $q=1$ and $V=C_B(F)$. The rest of the proof applies
unchanged.
\end{proof}

\begin{prop}\label{prop:jetcodim}
Under the hypotheses of Theorem~\ref{main:maximal}, let $E$ be a
Nash prime and let $D$ be a component of $J_m(X)_p$ containing
$P_m(E)$. For $m\ge\max\{1,E(\Jac_X)-c\}$ we have
\[
            \dim D=nm+c,\qquad
            \codim(P_m(E),D)=E(\Jac_X).
\]
In the bijective range of the theorem, $P_m(E)$ is the only
component of the closure of the liftable jets contained in $D$.
\end{prop}
\begin{proof}
Equality in the ambient cylinder count above gives
$\dim D=(n+c)(m+1)-\mu-c(m+1)=nm+c$ for every $m\ge1$.
To compute $\dim P_m(E)$ use the differential calculation in
Proposition~\ref{p:weight}, this time with all ambient coordinates
and without rescaling them. On a smooth model with $E=(z_1=0)$
take the matrix of the map to the ambient space in the frame
\[
             z_1\partial_{z_1},\ \partial_{z_2},\ldots,\partial_{z_n}
\]
along a generic transverse arc. Write $t^{b_1},\ldots,t^{b_n}$
for its invariant factors over the power series ring of the arc.
The order of the ideal of maximal minors is
\[
           \sum_i b_i=\widehat A_X(E)=n-c+E(\Jac_X).
\]
Indeed the first column adds one to the order of the pullback of
top differentials, and adjunction identifies their image on $X$
with $\Jac_X$ times the canonical sheaf. Every entry vanishes at
$t=0$ since $E$ maps to $p$, so $b_i\ge1$ and
$b_i\le1+E(\Jac_X)-c$.

The $m$-jets on the smooth model centered on the smooth open
part of $E$ have image closure $P_m(E)$. Their tangent vectors
allow arbitrary variations of $z_2,\ldots,z_n$ and variations
of $z_1$ divisible by $t$. Since $z_1$ has order one on our arc,
the differential on these jets has image exactly that of the
displayed frame matrix modulo $t^{m+1}$. In characteristic zero
its generic rank is the dimension of the image closure. Hence
\[
 \dim P_m(E)=\sum_i\max\{0,m+1-b_i\}
            =n(m+1)-\widehat A_X(E)
\]
in the indicated range. Subtraction gives the formula. Finally
the components of the closure of the liftable jets at the levels
of the bijection are precisely the $P_m(F)$ for Nash primes $F$
by Theorem~\ref{main:jets}(2). Theorem~\ref{main:maximal}(2)
gives the last assertion.
\end{proof}

\section{Terminal complete intersection fourfolds}\label{sec:lci}

We prove Theorem~\ref{main:lci}. Terminal singularities are smooth
in codimension two \cite[Corollary~5.18]{KM}. On a fourfold, the singular locus
thus consists of curves and isolated points. At a closed singular
point, the bound $4-c$ of Section~\ref{sec:estimate} leaves room
for log discrepancy three only in embedding codimension one.
Even there, if the multiplicity is at least three, unit weights
give $A_X(E)\le5-3=2$. We must understand what happens at
hypersurface double points.

\subsection{The contribution of a singular curve}
A curve in the singular locus supplies one more independent
coefficient in the lower bound. At a closed point of the curve
we allow the center to move. At the generic point the center itself
already contributes a transcendental element.

\begin{lem}\label{l:curve}
Let $E$ be Nash on a terminal locally complete intersection fourfold.
If its center is a curve in $\Sing X$ or a closed point on such a
curve, then $A_X(E)\le2$.
\end{lem}
\begin{proof}
Use an affine embedding in dimension $4+c$ with $c$ local equations
$P_j$. Set $b=\dim c_X(E)$ and let $k$ be the residue field of the
generic point of the center. We describe its coordinates $o$ and
the parameter in Lemma~\ref{lem:lower4} in the two cases.
\begin{itemize}
\item For $b=1$ take $o$ to be the generic point of the curve over
$k=\C(c_X(E))$. Keep it fixed, so $\epsilon=0$.
\item For $b=0$ take a nonconstant formal branch $o(\lambda)$ of the
curve through $o$ over $k=\C$. Here $\epsilon=1$.
\end{itemize}
In both cases $b+\epsilon=1$. Write $o(\lambda)=o$ in the fixed
case and put $x=o(\lambda)+tY$.

Since the center stays singular, the gradients of the equations at
$o(\lambda)$ are dependent. Make an invertible linear change of
equations so that the last gradient vanishes there. For a moving
center, take a relation over $k((\lambda))$ and scale it so its
coefficients lie in $k[[\lambda]]$ and at least one is a unit.
It then extends to an invertible matrix over $k[[\lambda]]$.
After substitution we may divide the last equation by $t^2$ and
the other $c-1$ equations by $t$.

Choose general linear coordinates so that the four free coordinates
of $o$ generate $k$ up to an algebraic extension and the complementary
minor is nonzero along $\alpha_E$. Write $a$ for its order. Our
change of equations leaves this order unchanged, since it is
invertible and independent of $Y$. The determinant order for the
rescaled equations is therefore $d=a+c-(c+1)=a-1$.

Every deformation projects to arcs centered in $\Sing X$, so
maximality forces the generic arc to represent $\alpha_E$. Thus
$\lambda=0$ whenever present, since the branch is nonconstant.
The center coefficients now stay fixed and generate $k$, so equality
of the arc points over $\C$ gives equality of the solution points
over $k$ after removing these constants and dividing by $t$.
Lemma~\ref{lem:lower4} gives $b_L\ge4L-d+\epsilon$.

Restore the constants and work over $\C$. The four free $x_i$
modulo $t^{L+1}$ have transcendence degree $b+b_L$. The logarithmic
frame in Proposition~\ref{p:weight} applied to these unscaled series
gives determinant order $A_X(E)+a$. Hence Lemma~\ref{lem:variations}
gives
\[
  4L-d+1\le b+b_L\le4(L+1)-A_X(E)-a .
\]
Substituting $d=a-1$ gives $A_X(E)\le2$.
\end{proof}

\subsection{Isolated double points}
\begin{proof}[Proof of Theorem~\ref{main:lci}]
All primes over $\Sing X$ have integral log discrepancy at least two,
and all those of value two are Nash by Theorem~\ref{main:nash}.
By Lemma~\ref{l:curve} and the reduction at the start of the section,
a Nash prime of higher log discrepancy has value three and lies over
an isolated hypersurface double point. We show that, outside the
compound Du Val case, the equation forces extra vanishing on every
centered arc. This permits larger weights in Proposition~\ref{p:weight}.

We use the double point analysis of Ishii--Reguera
\cite[Propositions~3.17, 3.21 and~3.23]{IR}. Normality excludes
the double normal crossing and the pinch point in their list.
If the quadratic part has rank at least two, the point is
therefore cDV. In rank one write the equation as $x^2+g$ with
$g$ of order at least three. If the cubic part is nonzero and is
not the cube of a linear form, the point is again cDV. For a cube,
preparation and removal of the quadratic term in the distinguished
cubic variable give
$x^2+y^3+yP(z)+Q(z)$ with $\ord P\ge3$, $\ord Q\ge4$.
By \cite[Proposition 3.23]{IR} order three for $P$ or order at
most five for $Q$ gives cDV. The remaining possibilities and the
weights we use are
\[
\begin{array}{c|c|c}
\text{equation}&\text{orders}&\text{weights}\\ \hline
 x^2+g(y_1,\ldots,y_4)&\ord g\ge4&(2,1,1,1,1)\\
 x^2+y^3+yP(z)+Q(z)&\ord P\ge4,\ \ord Q\ge6&(3,2,1,1,1).
\end{array}
\]
In the first case every centered arc has $x$-order at least two.
In the second, $y$-order one would force the square to have order
three. Thus $y$ has order at least two and $x$ at least three.
The coordinates obtained by formal changes can be replaced by
algebraic local coordinates agreeing through degree six, since
their linear parts are invertible. This preserves the asserted
inequalities on arc orders and on weighted orders of the equation.
Proposition~\ref{p:weight} gives $A_X(E)\le6-4=2$ and
$A_X(E)\le8-6=2$, respectively.

Finally, at a cDV fourfold point the minimum log discrepancy is three
by \cite[Theorem 3.26]{IR}, since Mather--Jacobian and ordinary
discrepancies agree on a normal complete intersection. At an isolated such point $n=4$ and $c=1$, so
Theorem~\ref{main:maximal} gives exactly the primes of value three.
\end{proof}

\section{Finite covers and inverse monodromy}\label{sec:cover}

When a finite cover is a local complete intersection, we can count
coefficients upstairs. If an arc lifts with its original parameter,
we will show that Nash maximality passes to the lift. Otherwise
the count involves the characters of a cyclic group. Pairing each
character with its inverse will give a bound independent of those
characters. This proves Theorem~\ref{main:cover} and supplies the
upper bound in the terminal threefold case of
Theorem~\ref{main:dim}.

\subsection{The parameter of a lifted arc}
Let $\pi:U\to X$ be a finite quasi-\'etale Galois cover of normal
varieties with group $G$. By purity it is \'etale over $X_{\reg}$
\cite[Tag 0BMB]{Stacks}. For a prime $E$ over $X$, a normalized
extension $H$ to $\C(U)$ restricts to $r\ord_E$ on $\C(X)$.
If $X$ is $\Q$-Gorenstein, then
\begin{equation}\label{eq:tame}
                          A_U(H)=r A_X(E).
\end{equation}
Indeed $K_U=\pi^*K_X$. Normalizing a model carrying $E$ in
$\C(U)$ contributes the different of order $r-1$ at $H$, so
$A_U(H)-1=r(A_X(E)-1)+(r-1)$. Conversely every prime over $U$
arises this way. Its restriction is divisorial since the value group
changes by finite index and the residue field by a finite extension.
As finite maps preserve codimension of centers, terminality of $X$
therefore implies terminality of $U$.

Over an algebraically closed coefficient field, the generic arc
$\alpha_E$ lifts after $t=s^r$, with $r$ minimal. On the model it
is transverse to $E$, and in the completed geometric valuation rings
a uniformizer downstairs is the $r$-th power of one upstairs, after
absorbing a unit. The inertia group, which preserves $H$ and acts
trivially on its residue field, is cyclic of order $r$. A chosen
lift $\widetilde\gamma$ determines its generator $h$ by
\[
  \widetilde\gamma(\zeta_r s)=h\widetilde\gamma(s),\qquad
                  \zeta_r=\exp(2\pi\sqrt{-1}/r).
\]
We call $h$ the \emph{monodromy} of the lift. Changing the lift
conjugates $h$. The same definition applies to any arc generically
in $X_{\reg}$, using the least root of the parameter needed to
split the torsor over the punctured arc.

We will use two facts about lifts. First, over a given fat arc point,
with a fixed parameter change, the lifted arc points form a single
$G$-orbit whenever a lift exists. Indeed, after embedding the two
coefficient fields in a common extension over the residue field of
the arc point, the lifts differ by an element of $G$ on the generic
point, hence everywhere by separatedness. Two points of such an
orbit related by specialization coincide, by iterating the group
element. The second fact concerns variation of the monodromy.

\begin{lem}\label{lem:constantmono}
Let $\Phi:\Spec K[[s,t]]\to X$ be a wedge with
$\Phi^{-1}(\Sing X)$ supported on $t=0$. The monodromies of the
geometric generic and special arcs are conjugate. If one is
trivial, the wedge lifts to $U$ after a coefficient field extension.
\end{lem}
\begin{proof}
Take $K$ algebraically closed. Off $t=0$ we have a $G$-torsor.
Since $K[[s,t]]$ is strictly henselian and the characteristic is
zero, the tame Abhyankar lemma for a regular divisor
\cite[Tag 0EYG]{Stacks} splits this cover into covers given by
roots of $t$. Make one substitution $t=z^a$ with $a$ a common
multiple of their degrees. Choose a section of the resulting trivial
torsor. The substitution $z\mapsto\zeta_a z$ carries this section
to a translate by a constant group element, since the base is
connected. Restricting to either punctured arc gives its monodromy,
since $z\mapsto\zeta_a z$ acts on $z^{a/r}$ by $\zeta_r$ for each
$r\mid a$. Changing the section amounts to conjugation.

For trivial monodromy the section descends off $t=0$. It extends
over the wedge by finiteness of $\pi$ and normality of the source.
\end{proof}

\subsection{Weights for the two monodromies}
For this subsection let $X$ be terminal of dimension $n=3$ or $4$
and $U$ a local complete intersection. Suppose $r>1$ and put
\[
           C=c_X(E)\subseteq\Sing X,\quad b=\dim C,\quad
           \mu=\mld_{\eta_C}X .
\]
Thus $\mu$ is the minimum over primes with center exactly $C$.
The center $o$ of $\widetilde\gamma$ has residue field $k$ finite
over $\C(C)$. The element $h$ fixes $o$ and acts trivially on $k$.

Use an equivariant affine embedding near $o$ with eigen-coordinates
$x_1,\ldots,x_{n+c}$ and eigen-equations $P_1,\ldots,P_c$ for $U$.
Indeed take an invariant finite-dimensional space of algebra
generators and lift an eigenbasis of the conormal fiber by averaging.
One can clear local denominators by invariant units. Write
\[
 x_i(hu)=\exp(2\pi\sqrt{-1}\,a_i)x_i(u),\qquad
 P_j(hu)=\exp(2\pi\sqrt{-1}\,\eta_j)P_j(u)
\]
for ambient points $u$, choosing $a_i,\eta_j\in(0,1]$. A fixed
coordinate with its constant subtracted starts in degree at least
one in $t$, which explains the choice of one for a trivial character.
A nonfixed coordinate already has zero constant term. Thus a lift
with center $o$ and monodromy $h$ takes the form
\[
 x_i=x_i(o)+t^{a_i}Y_i(t),\qquad
 F_j=t^{-\eta_j}P_j(o+t^aY)=0 .
\]
Here fractional powers of $t$ are powers of $s$. All exponents
in $P_j(o+t^aY)$ are positive and congruent to $\eta_j$ modulo one.
Thus $F_j$ has integral nonnegative exponents. Conversely each
solution projects to an ordinary arc since invariant functions
have expansions in $t$.

The bound of Proposition~\ref{p:weight} involves the difference
between coordinate and equation weights. For our system set
\[
           B(h)=\sum_i a_i-\sum_j\eta_j,\qquad
           f=\#\{i:a_i=1\},\quad q=\#\{j:\eta_j=1\}.
\]
Inverting $h$ replaces each nontrivial weight $a$ by $1-a$ and
fixes the trivial weights. Consequently
\begin{equation}\label{eq:inverse}
                     B(h)+B(h^{-1})=n+f-q .
\end{equation}
Let $D$ be the largest dimension over $\C$ of a component of $U^h$
through $o$. Then
\[
                 b\le D\le n-3,\qquad D\ge f-q .
\]
Indeed the fixed locus contains the closure of $o$ and maps into
$\Sing X$. On the fixed coordinate space of dimension $f$, only
the $q$ invariant equations impose conditions. Thus $D-b$ is zero
or one, with one possible only for $n=4$ and $b=0$.

\begin{prop}\label{p:pair}
Under these assumptions, if $E$ is Nash then
\[
              A_X(E)\le B(h)-D,\qquad
              \mu\le B(h^{-1})-b .
\]
In particular $A_X(E)+\mu\le n-b$.
\end{prop}
\begin{proof}
We first specify two solutions to which Lemma~\ref{lem:lower4}
applies, then count their coefficients by one calculation.

\smallskip\noindent
\emph{The given lift.}
Use the equations $F_j$ above. When $D-b=1$, replace $o$ by a
nonconstant formal branch $o(\lambda)$ of the fixed locus through
$o$. The divisibilities by the indicated powers of $t$ persist.
In both cases any deformation projects to arcs through $\Sing X$,
with generic arc generalizing $\alpha_E$. Nash maximality forces
equality of these arc points. If present, $\lambda$ must vanish,
since finiteness makes the projected branch nonconstant.

Upstairs, viewing the lifts as arcs in $s$, the two comparable
points are equal by the orbit argument preceding
Lemma~\ref{lem:constantmono}. Their fixed constants generate $k$,
so equality holds over $k$ as well. Since one recovers the $Y_i$
coefficient by coefficient, Lemma~\ref{lem:lower4} applies with
$\epsilon=D-b$.

\smallskip\noindent
\emph{A lift for the inverse monodromy.}
Replace $s$ by $s^{r-1}$ in the given lift. This preserves fatness
and the center, and changes $h$ to $h^{-1}$ since
$\zeta_r^{r-1}=\zeta_r^{-1}$. In the coefficient scheme over $k$
for the inverse weights with center fixed at $o$, take the generic
point of any irreducible component containing this solution.
Such a point exists by taking a minimal prime inside the prime of
the solution. It is still fat by generalization and admits no
proper generalization. Lemma~\ref{lem:lower4} therefore applies
with $\epsilon=0$.

\smallskip\noindent
\emph{The common count.}
In either direction denote the weights by $a_i,\eta_j$ and the
projected arc by $\gamma$. On a log resolution $V\to X$ of the
ideals of $C$ and $\Sing X$ carrying $E$, include all exceptional
components in the normal crossings boundary. Write $z_j=0$ for the
boundary components $G_j$ through the center of the lifted arc on
$V$, and set
\[
           H(\gamma)=\sum_j(\ord_t z_j) A_X(G_j).
\]
For the given lift, $H(\gamma)=A_X(E)$ by generic transversality.
For the inverse lift, $H(\gamma)\ge\mu$. Principalization of $C$
forces contact with at least one divisor over $C$, and this divisor
dominates $C$ since the center downstairs is $\eta_C$. Every other
summand is nonnegative.

Choose $n$ free coordinates with independent differentials at the
generic point of $U$, including a coordinate nonconstant on the
center if $b=1$. Thus $k$ is algebraic over the field generated by
their constants over $\C$. Write $u=\ord_t\det P_{x''}$ for the
possibly fractional order of the complementary minor. Factoring
powers of $t$ from rows and columns gives the integral order
\[
 d=\ord_t\det F_{Y''}
   =u+\sum_{i\text{ dependent}}a_i-\sum_j\eta_j .
\]
Lemma~\ref{lem:lower4} bounds the number $b_L$ of independent free
coefficients over $k$ from below by $nL-d+\epsilon$ for arbitrarily
large $L$.

To bound it from above, complete the $z_j$ to smooth coordinates
on $V$. Let $\mathcal D$ be the frame of logarithmic derivatives
$z_j\partial_{z_j}$ along the boundary and ordinary derivatives
in the remaining directions. These derivations extend uniquely to
$\C(U)$ by separability. They are regular on the normalization
of $V$ in $\C(U)$. Indeed it suffices by normality to check the
height-one primes. Off the boundary the cover is \'etale. At a
boundary prime the tame extension after strict henselization is
generated by a root of a parameter $z$. A logarithmic derivative
$\partial$ preserves this extension since
\[
          \partial(z^{1/e})=\tfrac1e z^{1/e}(\partial z/z).
\]
Derivations extend through the \'etale neighborhoods of the strict
henselization, and regularity descends to the original discrete
valuation ring.
The lifted arc in $s$ maps to the normalization by properness.

For the free coordinates use the ordinary series and matrix
\[
 W_i=t^{1-a_i}x_i(t)=x_i(o)+tY_i(t),\qquad
 M=\big(t^{1-a_i}\mathcal D x_i\big)_{i\ {\rm free}} .
\]
The extended derivatives commute with $h$ by uniqueness. Thus each
row of $M$ has integral powers of $t$, and regularity gives
nonnegative exponents. The determinant has order
\[
       \ord_t\det M=H(\gamma)+u+n-\sum_{i\text{ free}}a_i .
\]
Indeed the wedge of free differentials on $U$ is the chosen minor
times a canonical generator up to a unit, by adjunction. A divisible
power of that generator is the pullback of a generator of a multiple
of $K_X$ up to a unit, by quasi-\'etaleness. Evaluation on the log
frame contributes $H(\gamma)$ per tensor factor, since the frame
adds one to each relative canonical coefficient. The minor contributes
$u$ and the row factors supply the remaining terms.

For a $\C$-derivation $\delta$ of the coefficient field, the chain
rule expresses $\delta W$ as $M$ times a vector whose entries are
$\delta z_j/z_j$ along the boundary and $\delta z_j$ otherwise.
They are integral in $t$, since $\delta$ cannot decrease the order
of a series. The chain rule also holds on the cover by separability.
The coefficients of $W$ modulo $t^{L+1}$ have transcendence degree
$b+b_L$ over $\C$, including the constants. Lemma~\ref{lem:variations}
therefore gives
\[
 b+nL-d+\epsilon\ \le\ b+b_L
 \ \le\ n(L+1)-\ord_t\det M .
\]
Substitution cancels $u$ and yields
\[
           H(\gamma)\le \sum_i a_i-\sum_j\eta_j-b-\epsilon .
\]
For the first lift $b+\epsilon=D$, and for the second
$b+\epsilon=b$. This proves both inequalities. Their sum is at most
$n+f-q-D-b\le n-b$ by \eqref{eq:inverse}.
\end{proof}

\subsection{Trivial inertia}
When $r=1$, a lift has the original parameter. Its center could
a priori be smooth upstairs. The following deformation excludes
this possibility for a Nash prime. Only normality and the finite
quasi-\'etale Galois cover are needed here.

\begin{lem}\label{l:triv}
Let $E$ be Nash and unramified in the cover. Every normalized
extension $H$ is a Nash prime of $U$ centered in $\Sing U$.
\end{lem}
\begin{proof}
A generic transverse arc of $H$ projects to $\alpha_E$ because on
normalized models the cover is \'etale near the generic divisor
and thus maps the transverse families dominantly.

Suppose first that the center is generically smooth on $U$.
Over an algebraically closed coefficient field, its geometric point
has a nonidentity stabilizer element $h$, since the quotient is
singular there. Choose eigenparameters centered at this point.
Write $a_i\in[0,1)$ for the weights, using zero here for fixed
parameters, which we leave unchanged. In each nonfixed direction
replace the coordinate $x_i(t)$ of the lift by
\[
             t^{a_i}(t-\lambda)^{1-a_i}x_i(t)/t .
\]
The quotient $x_i(t)/t$ is regular. In every $h$-invariant monomial
the exponents on $t$ and $t-\lambda$ are nonnegative integers,
whose sum is the number of nonfixed factors with multiplicity.
The substitution thus converges for invariant formal series.
Since the completed quotient germ is given by the invariants of
the stabilizer, this defines a wedge downstairs with fixed center
and special arc representing $\alpha_E$.

For generic $\lambda$ we can expand the fractional powers of
$t-\lambda$ at $t=0$ after coefficient extension. The resulting
lift has monodromy $h$, since its generic point is in the torsor
locus by fatness. But Nash maximality forces the projected arc
to be the point $\alpha_E$, with trivial monodromy. This proves
that the center is in $\Sing U$.

Now any larger irreducible family of arcs through $\Sing U$ containing $C_U(H)$
projects to arcs through $\Sing X$, since $\pi$ is \'etale over
$X_{\reg}$. Its generic point would have to project to $\alpha_E$
by maximality. Comparable lifts of this point coincide by the orbit
argument preceding Lemma~\ref{lem:constantmono}. This proves
maximality upstairs.
\end{proof}

\subsection{Consequences in dimensions three and four}
We return to terminal singularities.

\begin{proof}[Proof of Theorem~\ref{main:cover}]
For nontrivial inertia Proposition~\ref{p:pair} gives $A_X(E)<3$
since $\mu>1$. For trivial inertia apply Lemma~\ref{l:triv},
Theorem~\ref{main:lci} on $U$ and \eqref{eq:tame}. This proves
necessity, including the description at equality.

Now assume $X$ Gorenstein. The value two always suffices by
Theorem~\ref{main:nash}. Let $E$ satisfy the second condition of
Theorem~\ref{main:cover}. If $C_X(E)$ were properly contained in
a Nash family $C_X(F)$, integrality and Theorem~\ref{main:jump}
would force $A_X(F)=2$. The discrepancy difference is exactly one,
so Corollary~\ref{c:noextra} supplies a wedge between the two
generic arcs meeting $\Sing X$ only along $t=0$.
By Lemma~\ref{lem:constantmono} the trivial monodromy at $E$ gives
both the lift of the wedge and trivial monodromy at $F$.
The lifted generic arc yields an extension of $F$ of log discrepancy
two by \eqref{eq:tame}. Its center lies over $\Sing X$, of
codimension at least three upstairs, and specializes to the center
of the lifted special arc. Near this isolated cDV point there is
no such prime. A center generically in the smooth locus has log
discrepancy at least its codimension, by the differential estimate
in regular parameters, and at the point itself the minimum is three.
This contradiction proves sufficiency.
\end{proof}

For terminal threefold points and the generic points of singular
curves on terminal fourfolds we use the same local cover. Let $m$
be the index, the least positive integer for which $mK_X$ is
Cartier locally. Trivializing $mK_X$ gives multiplication on the
cyclic algebra of the reflexive powers of the canonical sheaf in
degrees $0,\ldots,m-1$. Its spectrum, the \emph{index-one cover},
is quasi-\'etale and has Cartier canonical divisor
\cite[Definition~5.19 and Corollary~5.21(2)]{KM}.
By \eqref{eq:tame} it is terminal. It is therefore Cohen--Macaulay
by \cite[Theorem~5.22]{KM}, hence Gorenstein.

\begin{thm}\label{thm:terminal}
Let $p$ be a singular point of a terminal threefold $X$. If $E$ is
Nash and centered at $p$, then $A_X(E)\le2$. If equality holds, the
generic arc lifts to the index-one cover without ramifying the
parameter, after extension of the coefficient field, and its
center upstairs is singular.
\end{thm}
\begin{proof}
Shrink around the isolated singular point $p$. The index-one cover
$U\to X$ is \'etale off $p$, with a single point $o$ above it.
Indeed every homogeneous element of positive degree in the fiber
algebra is nilpotent. Otherwise its $m$-th power would be a unit,
so a lift would trivialize a smaller positive multiple of $K_X$
at $p$.
By \cite[Theorem 2.2]{Hay}, $U$ is smooth or has an isolated
hypersurface singularity at $o$.

If inertia is nontrivial, Proposition~\ref{p:pair} gives
$A_X(E)\le3-\mld_p X<2$. Otherwise Lemma~\ref{l:triv} places
every extension $H$ over a singular point of $U$ and makes it Nash.
Using unit weights and $m_1=2$ in a minimal hypersurface presentation,
we obtain
\[
           A_X(E)=A_U(H)\le4-2=2
\]
by \eqref{eq:tame} and Proposition~\ref{p:weight}. This also proves
the assertion at equality. The converse for every prime over $p$
of log discrepancy at most two follows from Theorem~\ref{main:nash}.
\end{proof}

At a curve center we check the complete intersection property
by a transverse section.

\begin{cor}\label{c:generic}
On an arbitrary terminal fourfold a prime $E$ whose center is a
one-dimensional component of $\Sing X$ is Nash if and only if
$A_X(E)\le2$.
\end{cor}
\begin{proof}
Near a general point of the curve extend a local parameter to $X$
and take its pullback to the index-one cover. A general fiber
upstairs is a Gorenstein terminal threefold by adjunction and
Bertini on a log resolution \cite[Lemma~5.17]{KM}.
Indeed the general fiber pulls back
without exceptional components, so the discrepancies are inherited
from the cover. Thus it is smooth or locally a hypersurface
\cite[Theorem 2.2]{Hay}. A Cartier section lowers the dimension
by one and the tangent dimension by at most one. Hence the cover
has embedding codimension at most one at these points and is a
local complete intersection near the generic centers by openness.

For a Nash prime with nontrivial inertia, Proposition~\ref{p:pair}
gives $A_X(E)\le3-\mu<2$. With trivial inertia use
Lemmas~\ref{l:triv} and~\ref{l:curve}. Sufficiency follows from
Theorem~\ref{main:nash}.
\end{proof}

\section{Minimal models in dimensions two and three}\label{sec:dim}

We prove Theorem~\ref{main:dim} by forming the families on a
terminal minimal model and projecting them to $X$. For threefolds
the only possible loss of maximality occurs when a family of log
discrepancy two projects into the family of an exceptional surface.
We explain how to decide these comparisons on the given resolution,
and when incidence of centers suffices.

\subsection{Which families have to be compared?}

Over a normal affine chart let $f:T\to X$ be a projective terminal
minimal model of a resolution, isomorphic over $X_{\reg}$. Its
canonical divisor $K_T$ is nef over $X$ and a sufficiently divisible
multiple is generated over $X$, as in the proof of
Theorem~\ref{main:jump}. Set $Z=(f^{-1}\Sing X)_{\red}$, so
$\Sing T\subseteq Z$. The following description also applies in
dimension four.

\begin{lem}\label{lem:modellist}
To obtain the Nash components of $X$, take the maximal image
closures of the following families on $T$.
\begin{enumerate}
\item For each component $B$ of $Z$ meeting $T_{\reg}$, take the
closure of the arcs centered in $B\cap T_{\reg}$. The valuation is
$B$ in codimension one and the blowup prime at the generic point of
$B$ otherwise. Its log discrepancy is $\codim_T B$ and $\dim B>0$.
\item Take all Nash components of $T$.
\end{enumerate}
\end{lem}
\begin{proof}
Every fat arc through $\Sing X$ lifts uniquely to an arc through
$Z$ by properness. If it is centered in $\Sing T$, it belongs to
a Nash component there. Otherwise its center lies in some
$B\cap T_{\reg}$. Smooth local coordinates give irreducibility of
the arcs with centers in this set. At a general point of $B$ the
normal coordinates of a general arc have order one with general
leading coefficients. This gives the indicated prime, and the smooth
blowup formula gives its log discrepancy. A point component would
be isolated in a connected fiber, hence the whole fiber. Then $f$
would be finite near its image by properness, hence an isomorphism
by normality. This contradicts smoothness of $T$ at that point.

For every prime $E$ on the two lists,
$\overline{f_\infty(C_T(E))}=C_X(E)$ since both families come
from the same transverse arcs on a common smooth model. This proves
the assertion, since the lists cover the lifts of the generic Nash
arcs and their images all have centers in $\Sing X$.
\end{proof}

\begin{cor}[A smooth minimal model]\label{cor:pure}
Suppose $T$ is smooth and $Z$ is pure of codimension $c$.
Then $\Nash(X)=\Ess(X)$. There is one valuation for each irreducible
component $B$ of $Z$. It is $B$ for $c=1$ and the ordinary blowup
valuation at the generic point of $B$ otherwise.
\end{cor}
\begin{proof}
Lemma~\ref{lem:modellist} gives only the first list since $T$ is
smooth. Its primes all have $A_T=c$. Theorem~\ref{main:jump}
rules out any strict inclusion between their image closures, so
they are all Nash.

To check essentialness in the other direction, an essential prime
has center a component $B$ on the resolution $T$. When $c=1$ this
already determines the valuation. Otherwise blow up $B$ and resolve,
leaving unchanged the smooth blowup over a neighborhood of its
generic point disjoint from the other components. The center on
this resolution must be a component over $\Sigma$ dominating $B$.
There is just one such component, the exceptional divisor of the
generic blowup. Its generic local ring is a discrete valuation ring,
so it determines the prime.
\end{proof}

For $c=1$ this is the consequence of \cite[Theorem~1.1]{dFD}
observed there. For $c>1$ all these primes are absent from
$\Ter(X)$. The hypothesis that the smooth model is relatively
minimal is used in the comparison by Theorem~\ref{main:jump}.

\begin{proof}[Proof of Theorem~\ref{main:dim}]
On a surface, $T$ is smooth. By adjunction and negativity of the
exceptional curves, relative nefness is equivalent to the absence
of exceptional $(-1)$-curves. Hence $T$ is the minimal resolution.
Lemma~\ref{lem:modellist} gives precisely its exceptional curves.
They all have $A_T=1$ and are Nash on $X$ by Theorem~\ref{main:nash}.

On a threefold the first list consists of the surface components of
$Z$ and the blowup primes of its curve components, of values one
and two respectively. The second list comes from the isolated
singular points of $T$. At each such point it consists exactly of
the primes with $A_T\le2$, by Theorems~\ref{thm:terminal}
and~\ref{main:nash}. These occur on every log resolution of $\Sing T$,
so one such resolution gives the entire second list.

Thus every Nash prime on $X$ has $A_T\le2$, and each prime over
$\Sing X$ of value less than two is Nash by Theorem~\ref{main:nash}.
If a prime $E$ of value two fails to be Nash, some Nash family
$C_X(F)$ properly contains $C_X(E)$. Theorem~\ref{main:jump} gives
$A_T(F)\le1$. Terminality forces $F$ to be a surface component of
$Z$, of value one. Conversely each such inclusion excludes $E$.
Since every Nash prime occurs on the given log resolution of
$\Sing X$, this proves the rule there as well as on the two lists.
In particular, if $\Ter(X)$ is empty, the upper bound two is
also sufficient, by Theorem~\ref{main:nash}(1). This applies to
every terminal threefold by taking $T=X$.
\end{proof}

\subsection{The comparisons on the original resolution}

For threefolds, Corollary~\ref{cor:combined} reduces to a matrix
whose columns are exactly the terminal valuations. The formula
of Proposition~\ref{prop:rel} gives its row and column labels
without constructing $T$.

\begin{cor}\label{cor:matrix}
For a normal affine threefold use Proposition~\ref{prop:rel} to
form the sets $I_1,I_{<2},I_2$ of primes over $\Sing X$ on a log
resolution with values $1$, less than $2$, and $2$, respectively.
Form the matrix with rows $E\in I_2$, columns $F\in I_1$ and
entries given by any of the equivalent tests
\[
 M_{EF}=1
 \ \Longleftrightarrow\
 C_X(E)\subseteq C_X(F)
 \ \Longleftrightarrow\
 F^{[k]}\le_{X^k}E^{[k]}
 \ \Longleftrightarrow\
 P_m(E)\subseteq P_m(F),
\]
and zero otherwise. Here $k$ and $m$ may each be fixed for the
whole matrix. The Nash primes are $I_{<2}$ together with the primes
indexing the zero rows.
\end{cor}
\begin{proof}
Theorems~\ref{main:powers} and~\ref{main:jets} give the two
uniform tests. Using $A_{\rm rel}=A_T$, the zero rows express
exactly the remaining maximality condition of
Theorem~\ref{main:dim}.
\end{proof}

To compute an entry by Theorem~\ref{main:finite}, first check
$c_X(E)\subseteq c_X(F)$ and $i=F(g)\le j=E(g)$ with $g$ chosen as
there. Failure of either condition gives zero. Otherwise take $N$
as in part~(2) of that theorem. In $\calM_{j,N}$ form the closure of
\[
                 \ord_0 Q=i,\qquad r_{ji}(Q,\cdot)\in D_{F,N}.
\]
Use \eqref{eq:finite} and saturate by the open conditions before
taking the closure. The entry is one precisely when all generators
of the resulting ideal vanish on $D_{E,N}$.

\subsection{Lifting inclusions of discrepancy difference one}

Each comparison in the matrix has discrepancy difference one.
We show that it can be made on the relative canonical model.
Let $\varphi:T\to Y$ be the contraction defined over $X$ by a
sufficiently divisible base point free multiple of $K_T$.
It is birational. The relatively ample divisor on $Y$ defining the
contraction is a multiple of $K_Y$, as one sees by pushing forward
and using the same rational canonical form. Thus
$K_T=\varphi^*K_Y$, so $Y$ is canonical and $A_Y=A_T$.

\begin{prop}\label{prop:lift}
If $A_Y(w)=A_Y(v)+1$, then
\[
             C_X(w)\subsetneq C_X(v)
                \quad\Longleftrightarrow\quad
             C_Y(w)\subsetneq C_Y(v).
\]
\end{prop}
\begin{proof}
Projection gives the reverse implication, with strictness since
the valuations differ. In the other direction take the wedge of
Corollary~\ref{cor:strong}. We show that its rational lift to $Y$
extends across the closed point of $S=\Spec K[[s,t]]$.

Over our affine chart embed $Y$ in projective space over $X$ by
generating sections of a sufficiently divisible $mK_Y$. Write the
coordinates of the lift as $a_0,\ldots,a_b\in K[[s,t]]$ without
common factors, using factoriality. At each height-one point some
$a_i$ is a unit. Suppose all vanish at the closed point.

Choose $h\ne0$ regular on $X$ with $X_h$ smooth and $Y\to X$ an
isomorphism there. Its pullback to $S$ is nonzero by fatness.
A general complex linear combination $\sigma$ of the sections
avoids the two generic centers on $Y$, and the corresponding
combination of the $a_i$ avoids divisibility by $s,t$ or any
prime factor of the pullback of $h$. Indeed each exclusion removes
a proper linear subspace. This combination is a nonzero nonunit.
Any prime factor defines a branch other than the two axes. Its
generic point maps into $X_h$, where $\sigma$ vanishes because
the coordinates give the lift there.

Choose $g$ as in Proposition~\ref{prop:chain} for this $\sigma$,
including $h$ and a factor vanishing on the image of the zero
divisor of $\sigma$ in $X_h$. On a resolution dominating $Y$ the
pullback of this zero divisor is then supported on
$\divi(g)$. By Weierstrass preparation the branch gives a nonzero
moving root after finite base change. At this root some positive
contact is with a prime $G_i$ above the zero divisor. Hence
$A_\sigma(G_i)>1$, while $A_\sigma\ge1$ on all primes by canonicity.
The contribution of this root in \eqref{eq:cost} is positive.
Since $\sigma$ avoids the endpoint centers, the one-step inequality
for the actual roots of the wedge gives
\[
         A_Y(w)=A_\sigma(w)> A_\sigma(v)+1=A_Y(v)+1,
\]
a contradiction.

Thus some $a_i$ is a unit and the wedge lifts. Its endpoint arcs
are the prescribed generic divisorial points on $Y$, since they
project to those on $X$ and fat arcs lift uniquely by properness.
This proves the inclusion.
\end{proof}

\subsection{Moving arcs off a Gorenstein terminal point}

Suppose $Y$ is a $\Q$-factorial terminal threefold and $A_Y(E)=2$.
For a surface $D$ on $Y$, Proposition~\ref{prop:lift} shows that
$C_X(E)\subsetneq C_X(D)$ requires $c_Y(E)\subseteq D$. To prove
sufficiency when the center is a singular point, we will first
move the arc off that point, then translate the parameter to place
the mark on $D$. This requires the \emph{whole} deformed arc to
avoid the point, even at a moving root.

\begin{lem}\label{lem:sideways}
At an isolated Gorenstein terminal threefold point $p$, every
nonconstant arc through $p$ admits, after field extension, a wedge
with this special arc whose inverse image of $p$ is supported at
the closed point.
\end{lem}
\begin{proof}
Write $\gamma$ for the arc and $X$ for the threefold, with
$\Sing X=\{p\}$ after shrinking. The point is a hypersurface
singularity \cite[Theorem 2.2]{Hay}, hence a local complete
intersection. In an affine embedding near $p$ choose $c$ equations
$F$ in $3+c$ coordinates $(y,u)$ as in Section~\ref{sec:finite}.
The generic point of $\gamma$ is in $X_{\reg}$, so we can choose
the dependent coordinates $u$ so that
\[
 g=\det(\partial F/\partial u),\qquad 0<\ell=\ord_\gamma g<\infty .
\]
Here $g(p)=0$ by singularity. We work where $F$ generates the ideal,
so $b=1$ in \eqref{eq:finite}. If this requires a principal open,
adjoin an inverse variable to $u$ and its defining equation to $F$.
This changes the determinant only by a unit.

\smallskip\noindent
\emph{A lower bound for all configurations.}
In the unmarked scheme $\calL_{\ell,N}$ we claim that every
component has dimension at least $d=(3N-1)\ell$. To count the
equations, temporarily retain \emph{all} coordinates modulo $Q^N$.
Impose
\[
 F=0\bmod Q^N,\qquad g=0\bmod Q,\qquad
                  g/Q\text{ invertible modulo } Q .
\]
The last condition is open. Including the monic polynomial $Q$,
there are $(3+c)N\ell+\ell$ variables and $cN\ell+\ell$ equations.
Thus every component has dimension at least $3N\ell$.

Forgetting the last block of $u$ gives a map to $\calL_{\ell,N}$
by \eqref{eq:finite}. It is surjective, since every point lifts
by truncating an exact configuration from Lemma~\ref{lem:newton}.
Each geometric fiber has dimension $\ell$. Given one lift, all others
have the form $u+Q^{N-1}v$ with
$(\partial F/\partial u)v=0\bmod Q$, by Taylor expansion since
$N\ge3$. At a root of multiplicity $l$ the determinant has order
$l$. The Smith exponents therefore sum to $l$, so the kernel
modulo the $l$-th power of the local parameter has dimension $l$.
Adding over the roots gives $\ell$. Thus each component downstairs
is dominated by a component of dimension at least $3N\ell$ with
generic fiber of dimension at most $\ell$, proving the claim.

\smallskip\noindent
\emph{An upper bound when a root maps to $p$.}
Let $B_p\subset\calL_{\ell,N}$ be the locus with at least one such
root. It is closed since adjoining a root of $Q$ is finite.
Resolve $g$ and the ideal of $p$ together and take $N$ large enough
for Lemma~\ref{lem:level}. By adjunction
$dy_1\wedge dy_2\wedge dy_3=\pm g\sigma$ for a local canonical
generator $\sigma$. Thus $1+e_i=A_X(G_i)+G_i(g)$ in that lemma.
For contacts $k_{ri}$ at the distinct roots $r$, the total order
of $g$ is $\ell$ and each root position contributes one parameter.
The corresponding stratum has dimension
\[
                d-\sum_r\left(\sum_i k_{ri}A_X(G_i)-1\right).
\]
Each parenthesis is nonnegative. At a root mapping to $p$, some
contact is with a prime over $p$ by principalization. Its log
discrepancy exceeds one by terminality. Only finitely many contact
lists occur, so $\dim B_p<d$.

\smallskip\noindent
\emph{Constructing the wedge.}
No component lies in $B_p$. Over an algebraically closed extension
$K$ of the field of $\gamma$, take a curve through $q_N(\gamma)$
with generic point outside $B_p$ and complete a normalized branch.
Use the affine bundles of Lemma~\ref{lem:newton} to lift it over
$K[[s]]$, prescribing the free coefficients of $\gamma$ on the
special fiber at each stage. Since $Q\bmod s=t^\ell$, Weierstrass
division identifies $O_Q$ with $K[[s,t]]$. The resulting wedge
pulls $g$ back to $Q$ times a unit. Thus the inverse image of $p$
lies on $Q=0$, finite over $K[[s]]$. No point of the generic fiber
maps to $p$, and the special fiber is supported at $t=0$.
\end{proof}

\begin{cor}\label{cor:ample}
Suppose the relative canonical model $Y$ of a normal threefold is
$\Q$-factorial terminal. Use $T=Y$ in Theorem~\ref{main:dim}.
All curve components of $Z$ give Nash primes. At a singular point
$p\in Z$, all the primes with $A_Y<2$ are Nash on $X$, and those of
$A_Y=2$ are Nash on $X$ exactly when no surface component of $Z$
contains $p$.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:modellist} and the proof of Theorem~\ref{main:dim}
we need only compare a prime $E$ of $A_Y(E)=2$ with a surface
component $D$ of $Z$. By
Proposition~\ref{prop:lift}, containment of centers on $Y$ is
necessary. A curve component is contained in no surface component.
It remains to show that $C_Y(E)\subsetneq C_Y(D)$ when
$c_Y(E)=p$ is singular and $p\in D$.

The prime $E$ is Nash on $Y$ by Theorem~\ref{main:nash}.
By Theorem~\ref{thm:terminal}
its generic arc lifts without changing the parameter to the
Gorenstein index-one cover, and the point above $p$ is singular.
This includes the identity cover. Apply Lemma~\ref{lem:sideways}
upstairs and project the wedge to $Y$. Its inverse image of $p$ is
supported at the closed point since the fiber of the cover is a
single point.

We now choose the mark. Since $Y$ is $\Q$-factorial, some positive
multiple of $D$ has a local equation. Its order on the special arc
is positive and finite by fatness. Weierstrass preparation and a
finite extension of the parameter ring give a root $c(s)$ in the
maximal ideal. Translating $t$ to $t+c(s)$ preserves the special
arc and centers the generic arc on $D$ away from $p$. Shrinking
around $p$, this new center is smooth on $Y$. Thus the generic arc
lies in $C_Y(D)$ by irreducibility of the arcs centered on $D$ in
the smooth locus. Specialization gives the desired containment,
strict since the valuations differ. Projecting to $X$ proves the
claim.
\end{proof}

\section{The remaining comparisons for normal fourfolds}\label{sec:normal}

On a terminal fourfold a curve may lie in the singular locus. A
curve component of $Z$ meeting the smooth locus also contributes
a new possibility, since its blowup prime has log discrepancy three.
We combine these observations with the estimates of
Section~\ref{sec:cover}.

As in Section~\ref{sec:dim} let $f:T\to X$ be a projective terminal
minimal model over a normal affine chart, isomorphic over $X_{\reg}$.
Put $Z=(f^{-1}\Sing X)_{\red}$ and use $A_{\rm rel}=A_T$ as in
Proposition~\ref{prop:rel}. For a closed point $p$ of $T$, put
$\operatorname{ecodim}_p T=\dim T_pT-4$.

\begin{thm}\label{t:relative}
For a normal fourfold list the prime components above $\Sing X$
on a log resolution of $\Sing X$ in order of increasing $A_{\rm rel}$.
Retain all primes of value less than two. For each subsequent prime
$E$ test just the previously retained $F$ satisfying
\[
 c_X(E)\subseteq c_X(F),\qquad A_{\rm rel}(F)\le A_{\rm rel}(E)-1 .
\]
Discard $E$ if and only if $C_X(E)\subseteq C_X(F)$ for some such
$F$, using any of Theorems~\ref{main:finite}--\ref{main:jets}.
The retained primes are exactly the Nash primes. The following
reductions hold.
\begin{enumerate}
\item Every Nash prime of value strictly greater than three would
have center on $T$ a closed singular point admitting no local finite
quasi-\'etale Galois cover by a local complete intersection.
At such a point a necessary condition is
\[
           A_T^{\MJ}(E)\le4-\operatorname{ecodim}_{c_T(E)}T .
\]
\item If $T$ has such covers at all singular points, all primes of
value above three may be discarded at once. Primes of value two
need comparison only with value one. Those of value in $(2,3]$
need comparison only with values at most two.
\item If also $T$ is Gorenstein, one may start instead with the
primes from Theorem~\ref{main:cover} on $T$ over $Z$ together with
the following list for components $B$ of $Z$ meeting $T_{\reg}$.
\[
\begin{array}{c|c|c}
\dim B & \text{prime associated to } B & A_T\\ \hline
3 & B & 1\\
2 & \text{blowup prime of }B & 2\\
1 & \text{blowup prime of }B & 3
\end{array}
\]
Use the same comparisons. In particular, if $T$ is locally a
complete intersection use Theorem~\ref{main:lci} for the singular
part.
\end{enumerate}
\end{thm}
\begin{proof}
Theorem~\ref{main:nash} gives every prime of value less than two.
If $E$ fails to be Nash, some Nash family $C_X(F)$ properly contains
$C_X(E)$. The prime $F$ occurs on the resolution, and
Theorem~\ref{main:jump} gives the stated discrepancy inequality.
Thus $F$ occurs earlier and was retained by maximality. Conversely
every inclusion found by this procedure is strict and excludes $E$.

Lemma~\ref{lem:modellist} gives the table and reduces the other
candidates to Nash primes of $T$. Since $\dim\Sing T\le1$, their
centers are curves or closed points. For a curve Corollary~\ref{c:generic}
gives $A_T\le2$. For a closed singular point admitting the indicated
cover, Theorem~\ref{main:cover} gives $A_T\le3$. At the remaining
points Corollary~\ref{c:mj} bounds the Mather--Jacobian log
discrepancy. This proves~(1), and the comparison inequality gives~(2).
In the Gorenstein case with covers, Theorem~\ref{main:cover} supplies
the exact list on the singular locus, proving~(3).
\end{proof}

Proposition~\ref{prop:rel} computes the discrepancies on the
original resolution. For a procedure independent of the
pluricanonical algebra one can order the primes by their values on
the presenting ideal as in Section~\ref{sec:use}.

An upper bound of three for the ordinary log discrepancies of Nash
primes at every isolated terminal fourfold point would bound the
minimum log discrepancy there by three as well. Indeed a minimizing
prime is Nash by Theorem~\ref{main:nash}. Outside the complete
intersection setting the estimate on $A^{\MJ}$ alone leaves this
question open.

\section{Nash valuations beyond terminal and minimal valuations}\label{sec:example}

How many Nash valuations can be missed by the criterion of
de Fernex and Docampo? What if one also takes all minimal valuations
in the usual valuative order? We begin with cases where the Nash
list is known, so that one can see what the discrepancy calculation
recovers. We then exhibit arbitrarily long chains for the valuative
order consisting entirely of Nash primes. They occur on isolated
terminal hypersurface double points, even in dimension three.
The last examples test what can be inferred when the discrepancies
are unequal.

\subsection{An ordinary double point and a moving center}
Let $X$ be the ordinary double point $\sum_{i=0}^n x_i^2=0$ in
$\A^{n+1}$, with $n\ge3$. The blowup of the origin is smooth,
with exceptional divisor a smooth irreducible quadric $E$.
Adjunction gives $A_X(E)=(n+1)-2=n-1$. There are no other
exceptional primes on the blowup. Any prime exceptional over this
smooth model and centered over the origin has strictly larger
value, by the formula for discrepancies under composition.
Thus $X$ is terminal and $\Ter(X)$ is empty. The minimum $n-1$
is attained only by $E$, which gives the unique Nash component.
For $n>3$ this illustrates why the interval in
Theorem~\ref{main:nash}(2) matters even when discrepancies are
integral.

In dimension three one can also write the node as $xy=zw$.
Viewing the equation as the vanishing of a two by two determinant,
record a line in the kernel of the matrix. This gives a smooth
small resolution, the total space of $\OO_{\PP^1}(-1)^{\oplus2}$,
with exceptional curve the zero section. It is crepant since the
node is Gorenstein and the morphism has no exceptional divisors.
Corollary~\ref{cor:pure} recovers the same prime by blowing up
the curve.

Compare now the fourfold node with the product of a threefold node
and $\A^1$. The product is again terminal, as one sees on the
product resolution. In both fourfolds the prime of the blowup at
the origin has log discrepancy three. In the product the tangent
cone is still irreducible and generically smooth, so adjunction
applies at the generic point of this prime. But the singular locus
is a line. Blowing up the line resolves the product and gives the
unique Nash prime, of log discrepancy two. Translating the last
coordinate of an arc by a parameter moves its center along the line.
This realizes the strict inclusion of the point family in the
line family. It explains the isolation hypothesis in
Theorem~\ref{main:lci}.

\subsection{An essential prime contained in every Nash family}\label{subsec:ca}
For $m\ge2$ consider the isolated threefold singularity
\[
                X_m=\{xy+z^m+u^{2m+1}=0\}\subset\A^4 .
\]
Here the answers to the image and essentialness questions are
known \cite[Theorem~1]{JK}, \cite[Theorems~1.1 and~1.3]{Chen}.
They give a useful comparison of all three sets in \eqref{eq:dFD}.

First recover the Nash list. The residue form
$(dx/x)\wedge dz\wedge du$ generates the canonical sheaf.
For a prime $E$ over the origin at most one differential in the
wedge can use the differential of a uniformizer, whence
\[
                  A_{X_m}(E)\ge E(z)+E(u)\ge2.
\]
Thus $X_m$ is terminal. Equality requires $E(z)=E(u)=1$.
Then $E(z^m+u^{2m+1})=m$, so the possible orders on $(x,y,z,u)$
are
\[
                   E_i=(i,m-i,1,1),\qquad 1\le i<m .
\]
In the chart $x=u^i X$, $y=u^{m-i}Y$, $z=uZ$ the equation
becomes $XY+Z^m+u^{m+1}=0$. On $XYZ\ne0$ this chart is smooth
and $u=0$ is irreducible. It gives the prime $E_i$ with
$A_{X_m}(E_i)=2$ by adjunction. Any prime with the prescribed
orders is centered in this chart, and if exceptional over it
has strictly larger discrepancy. This proves that the list is
complete by Theorem~\ref{main:dim}.

The weight $(m,m,2,1)$ gives another prime $H$, as is seen on
the chart $x=u^m X$, $y=u^mY$, $z=u^2Z$ with equation
$XY+Z^m+u=0$. Its log discrepancy is $2m+3-2m=3$.
Theorem~\ref{main:dim} therefore excludes it. To check
essentialness, first note that $z^m+u^{2m+1}$ is irreducible
in $\C[z,u]$ since $\gcd(m,2m+1)=1$. It remains irreducible
in $\C[[z,u]]$ since its initial form for weights $(2m+1,m)$
is the same irreducible binomial. In the affine coordinate ring
$R=\C[X_m]$, the element $x$ is prime and
\[
             R[1/x]=\C[x^{\pm1},z,u].
\]
Nagata's criterion gives factoriality of $R$, hence also of its
localization at the origin. Formal irreducibility also gives
$\Q$-factoriality of the formal germ by
\cite[Section~5.3]{Chen} with $r=1$.

We have $A_{X_m}(H)-1=H(z)=2$, $H(u)=1$ and $H(x)=H(y)=m$.
Thus \cite[Lemma~5.2]{Chen} applies to $H$. Both monomials of
$z^m+u^{2m+1}$ have weight at least $2m$ for weights $(2,1)$
on $z,u$, so \cite[Theorem~1.3 and Proposition~5.3]{Chen} also
gives uniqueness of the additional essential valuation. We get
\[
       \#\Ter(X_m)=0,\qquad
       \#\Nash(X_m)=m-1,\qquad \#\Ess(X_m)=m .
\]

Which of the $m-1$ components contains $C_{X_m}(H)$? In fact
\emph{every one does}. The factorization used to deform arcs in
\cite[Section~1]{JK} gives the individual inclusions as follows.
Write the generic arc of $H$ as
\[
 x=t^m A,\quad y=t^m B,\quad z=t^2 Z,\quad u=tU,\qquad
 AB+Z^m+tU^{2m+1}=0
\]
with units over a field $K$. Fix $i$ and use Weierstrass
preparation in $t$ to write
\[
           (t-s)^m Z^m+t^{m+1}U^{2m+1}=P Q V .
\]
Here $V$ is a unit. The prepared polynomial has degree $m$ and
reduces to $t^m$ at $s=0$. After finite base change of $K[[s]]$
we can split its roots into two groups, giving monic $P,Q$ reducing
to $t^{m-i},t^i$ respectively. Neither has zero constant term on
the generic fiber since the product at $t=0$ is nonzero there.
Now take
\[
 x_s=t^i P A,\quad y_s=-t^{m-i}Q V/A,\quad
 z_s=t(t-s)Z,\quad u_s=tU .
\]
These series solve the equation and specialize to the given arc
since $V|_{s=0}=Z^m+tU^{2m+1}$. On the generic fiber they meet
$E_i$ transversely in the smooth chart above. This proves
$C_{X_m}(H)\subsetneq C_{X_m}(E_i)$, with strictness since
the two generic orders of $z$ differ. The families of the $E_i$ themselves are
incomparable already by the orders of $x$ and $y$.

\subsection{An arbitrarily long chain of Nash valuations}\label{subsec:many}

In the preceding example the two orders on $x,y$ move in opposite
directions. We now arrange for all orders of functions to increase
together. Fix $n\ge3$ and an even integer $M\ge4$. Put
\begin{equation}\label{eq:Dfamily}
 X=X_{n,M}=
 \left\{x^2+y^2z+z^M+\sum_{\nu=1}^{n-2}w_\nu^{2M}=0\right\}
             \subset\A^{n+1}.
\end{equation}
The derivatives vanish simultaneously only at the origin. The
hypersurface is integral (view the equation as a quadratic in $x$)
and normal by the hypersurface criterion.

\begin{prop}\label{prop:many}
The point $0\in X$ is terminal, with $\mld_0(X)=n-1$. There are
$M+1$ Nash primes, all computing this minimum. Of these, $M-1$ have
the following orders on $(x,y,z,w_1,\ldots,w_{n-2})$:
\[
      v_i=(i+1,i,2,1,\ldots,1),\qquad 1\le i\le M-1 .
\]
They satisfy $v_1<_X v_2<_X\cdots<_X v_{M-1}$. The other two
primes, $B_+$ and $B_-$, both have orders
$(M/2,M/2,1,1,\ldots,1)$. In particular
\[
  \Ter(X)=\varnothing,\qquad
  \MinVal(X)=\{v_1,B_+,B_-\},\qquad
  \#\big(\Nash(X)\setminus(\Ter(X)\cup\MinVal(X))\big)=M-2 .
\]
\end{prop}

\begin{proof}
\emph{Bounding the orders.}
Write the coordinate orders of a prime $E$ over zero as
$(a,b,c,d_1,\ldots,d_{n-2})$. Compute the canonical residue form
first with denominator $2x$, then with denominator $2yz$. For
functions of orders $r_j$ the wedge of their differentials has
order at least $\sum r_j-1$, by expanding in a uniformizer.
The two ways of writing the form therefore give
\begin{equation}\label{eq:Dbound}
 A_X(E)\ \ge\ \max\{b+c-a,a-b\}+\sum_\nu d_\nu
       \ \ge\ c/2+\sum_\nu d_\nu .
\end{equation}
Since all orders are positive and $A_X(E)$ is integral,
$A_X(E)\ge n-1$. This proves terminality. Conversely a Nash prime
must satisfy $A_X(E)\le n-1$ by Proposition~\ref{p:weight} with
unit weights. We will enumerate the primes of value $n-1$ and
see that this value occurs. Theorem~\ref{main:maximal} then gives
precisely the Nash list.

\smallskip\noindent
\emph{Passing from weights to primes.}
Equality $A_X(E)=n-1$ in the integral bound forces all $d_\nu=1$,
$c\le2$ and $c-1\le a-b\le1$. For any such orders set
\[
 u=w_1,\qquad x=u^a X',\quad y=u^bY',\quad z=u^c Z',
 \quad w_\nu=u W_\nu\quad(\nu>1).
\]
These are coordinates on the $w_1$-chart of the weighted blowup.
The scaled coordinates have order zero at $E$, so its center is
in the open set where they are all invertible. Let $U$ denote the
strict transform on this open set. Divide the equation by $u^l$,
where
\[
        l=\min\{2a,2b+c,Mc,2M\},\qquad S=a+b+c+n-2 .
\]
At $u=0$ we obtain the sum of the terms of least weight, with
$W_1=1$. At least two terms must occur. On this open set the
equation at $u=0$ is smooth whenever it has solutions in the cases
below. In fact one can differentiate with respect to $X'$ if its
square occurs, and otherwise with respect to $Z'$ in the only
remaining case. Thus $U$ is smooth there. The change of coordinates
contributes $u^{S-1}$ to the ambient volume form, and dividing by
the equation subtracts $l$ from its order. Since $E(u)=1$,
\begin{equation}\label{eq:Dchart}
               A_X(E)=S-1-l+A_U(E).
\end{equation}
In particular when $S-l=n-1$ equality in our bound requires
$A_U(E)=1$, so $E$ is a component of $u=0$. This last argument
excludes other valuations with exactly the same coordinate orders.

\smallskip\noindent
\emph{The two possible orders of $z$.}
If $c=2$ then $a=b+1$ and $l=\min\{2b+2,2M\}$. For $b>M-1$
the equation at $u=0$ is $(Z')^M+1+\sum_{\nu>1}W_\nu^{2M}=0$,
and $S-l>n-1$ excludes this case by \eqref{eq:Dchart}.
For $1\le b\le M-1$ one has $S-l=n-1$. For $b<M-1$ the equation
at $u=0$ is
\[
                      (X')^2+(Y')^2 Z'=0,
\]
irreducible on the torus. For $b=M-1$ we must add
$(Z')^M+1+\sum_{\nu>1}W_\nu^{2M}$. This too is irreducible.
Indeed the negative of the part independent of $X'$ is a
quadratic in $Y'$ with two simple roots over an algebraic closure
of the field of the other variables, so it cannot be a square.
Each choice gives one prime $v_b$.

If $c=1$ then $a=b$ or $a=b+1$. The smaller of $2a,2b+1$
must equal $M$, since otherwise a unique term has least weight.
As $M$ is even this forces $a=b=M/2$. Again $S-l=n-1$.
Now the equation $(X')^2+(Z')^M=0$ splits into two smooth
components on the torus. These give $B_+,B_-$, distinguished
by the two possible residues of $x/z^{M/2}$.

\smallskip\noindent
\emph{Comparing all regular functions.}
Every polynomial on $X$ has a unique expression
$P(y,z,w)+xQ(y,z,w)$. Its value under $v_i$ is the least weight of
its terms. Indeed the terms of least weight, after setting $W_1=1$
in the chart, remain a nonzero polynomial since homogeneity fixes
the exponent of $w_1$ from the other exponents. This polynomial has
$X'$-degree at most one. It cannot vanish identically on the
irreducible initial hypersurface, whose equation is monic of degree
two in $X'$. The assertion follows by taking the order in $u$.
Denominators invertible at zero have order zero. Termwise
comparison proves the chain, strictly by the values on $y$.

No $v_i$ is below either $B_\pm$, by the order of $z$. Neither
$B_\pm$ is below $v_1$, by the order of $y$. The two branches are
incomparable by $x\pm\sqrt{-1}\,z^{M/2}$. To test minimality it
suffices to use this Nash list, since every divisorial valuation
over zero dominates a Nash prime by containment of arc families.
This proves all assertions.
\end{proof}

For $n=3$ the primes in the chain all have log discrepancy two.
For $n=4$ the value is three. In every dimension the strict
valuative comparisons coexist with pairwise incomparable arc
families, as required by Theorem~\ref{main:jump}. In fact their
Mather log discrepancies increase strictly, since the partial
derivatives give $v_i(\Jac_X)=i+1$ and hence
$\widehat A_X(v_i)=n+i$. Thus for $m\ge i$ the set $P_m(v_i)$ has
codimension $i+1$ in every component of the jet fiber containing it,
by Proposition~\ref{prop:jetcodim}.

\subsection{When do jets detect incomparability?}
Theorem~\ref{main:jump} decides these noninclusions without any
truncation. How long do ordinary jets suggest the opposite answer?

\begin{prop}\label{prop:sharpjets}
For $1\le i<j\le M-1$ in \eqref{eq:Dfamily},
\[
         P_m(v_j)\subseteq P_m(v_i)
         \quad\Longleftrightarrow\quad m<2M-j-1 .
\]
In particular $2M-3$ is the first order at which the two images
for $v_1,v_2$ are incomparable.
\end{prop}
\begin{proof}
Put $R=z^M+\sum_\nu w_\nu^{2M}$ and $b_i=2M-i-1$.
At a generic arc of $v_i$, $R$ has order $2M$ by the polynomial
calculation above. Since $z$ has order two, write $-z=h^2$ after
extending the coefficient field. Then
\[
         (x-hy)(x+hy)=-R,\qquad
         \{\ord_t(x-hy),\ord_t(x+hy)\}=\{i+1,b_i\}.
\]
Indeed the smaller order is $i+1$ since $x$ and $hy$ both have
this order and $2$ is invertible. The sum is $2M$. For $i=M-1$
both orders are $M$.

\smallskip\noindent
\emph{Inclusion below $b_j$.}
Take now the generic arc of $v_j$ over a field $K$, enlarged
so that $h$ exists. Choose the sign giving $\ord_t(x-hy)=b_j$.
Keep $z,w_\nu$ fixed and over $K((s))[[t]]$ put
\[
 y_s=y+st^i,\qquad
 x_s=h y_s\left(1-\frac{R}{h^2y_s^2}\right)^{1/2},
\]
using the square root with constant term one. The quotient has
positive order $2M-2i-2$ since $i<M-1$. The equation holds,
and this arc meets the component of $v_i$ transversely in the
smooth chart above, since $u$ has order one and every scaled
coordinate is a unit. Thus it belongs to $C_X(v_i)$. Moreover,
\[
                 \ord_t(x_s-hy_s)=2M-i-1=b_i>b_j.
\]
Modulo $t^{b_j}$ its coordinates are regular at $s=0$ and give
the corresponding truncation of the chosen arc. This proves
containment through order $b_j-1$. Only these truncations have
been specialized.

\smallskip\noindent
\emph{Separation at $b_j$.}
Write $b=b_j$ and denote coefficients by subscripts. On the locally
closed set of centered $b$-jets with $z_1=0$ and $z_2\ne0$, consider
the condition
\[
          x=hy\bmod t^{b+1}
          \quad\text{for some choice of }\ h^2=-z\bmod t^{b+1}.
\]
It is relatively closed. Adjoining $h_1$ with $h_1^2=-z_2$ gives a
finite \'etale cover. The coefficients $h_2,\ldots,h_{b-1}$ are then
regular functions by recursion, and $h_b$ is immaterial since
$y_0=0$. The image of the closed condition on the cover is closed.
It holds at the generic $v_i$-jet since $b_i>b$, but fails for both
signs at the generic $v_j$-jet. Containment fails at this order,
and hence at every higher order by truncation. For $v_1,v_2$ the
reverse inclusion already fails at order one by the order of $y$.
\end{proof}

Thus neither fixing the dimension and the multiplicity nor also
fixing the log discrepancies of the two Nash primes bounds the
required order, even among isolated terminal hypersurface double
points. For example $M=4$ gives five Nash primes, of which three
are minimal. The images for $v_1,v_2$ become incomparable at order five.

\subsection{What if the minimal model does have an exceptional divisor?}

The same difference as in Proposition~\ref{prop:many} can occur
when the minimal model has an exceptional divisor. Take the surface
$S=\{ab=c^2\}$ with vertex $o$, and put $Y=S\times X_{n,M}$.
Then
\[
        \#\Ter(Y)=1,\qquad \#\MinVal(Y)=4,\qquad
        \#\Nash(Y)=M+2.
\]
Indeed the minimal resolution $\widetilde S\to S$ has one exceptional
curve and is crepant. The product $\widetilde S\times X_{n,M}$
is terminal, as one sees by taking the product with a log resolution
of $X_{n,M}$ and pulling back the relative canonical divisor.
It is crepant over $Y$, hence a relative minimal model. Its unique
exceptional divisor gives the valuation over $\{o\}\times X_{n,M}$.

The other component of $\Sing Y$ is $S\times\{0\}$. To see what it
contributes, write $X=X_{n,M}$ and take the product of resolutions
of $S$ and $X$. An arc on the product is a pair of arcs. The inverse
image of $\Sing Y$ is the union of the inverse images from the two
factors. Thus the families to compare are the family over
$\{o\}\times X$ and, for each divisor over zero on the resolution
of $X$, its arc family times the closure of arcs on $S$ centered in
$S_{\reg}$. Indeed the unrestricted arcs on either smooth resolution
are irreducible, with a dense open set centered off the exceptional
locus. The two types of centers are incomparable. Within the second
type inclusions are exactly the inclusions on $X$. This gives the
Nash count.

The valuative comparisons within the second type are unchanged as
well. Write a regular function as $\sum_j a_j\otimes b_j$ with the
$a_j\in\C[S]$ linearly independent. Its order at the product prime
from $E$ equals $\min_j E(b_j)$, since the $a_j$ remain independent
over the residue field of $E$. Hence only three of these primes
are minimal. Together with the terminal valuation this gives four,
leaving $M-2$ Nash valuations outside both earlier lists.

\subsection{Two quotients of hypersurfaces}\label{subsec:twoquotients}
For distinct primes $E,F$ over the singular locus of a terminal
variety, the inclusion $C_X(E)\subsetneq C_X(F)$ requires
\[
  F\le E,\qquad \widehat A_X(F)<\widehat A_X(E),\qquad
  A_X(F)+1\le A_X(E)
\]
by the proof of Theorem~\ref{main:nash}. How much does each
inequality tell us? We give two examples with the same calculation
of orders. On the threefold the first two inequalities hold and the
third rules out inclusion. On the fourfold all three hold, and the
congruence of Theorem~\ref{thm:sum} rules out inclusion.
In both examples the larger valuation lies outside
$\MinVal(X)\cup\Ter(X)$.

For $k\ge4$ consider
\[
 Y=\{x^2+y^3+yz^2+w^{2k}=0\}\subset\A^4,\qquad
 X=Y/\boldsymbol\mu_2(1,0,1,1).
\]
The involution changes the signs of $x,z,w$ and fixes $y$. On
the invariant field take the restrictions of the weights
\[
       u=(3/2,1,3/2,1/2),\qquad v=(3,2,2,1).
\]
\begin{prop}\label{prop:ex}
The germ $X$ is isolated terminal. Both $u$ and $v$ give Nash components,
although
\[
 u\le v,\qquad A_X(u)=3/2<2=A_X(v),\qquad
 \widehat A_X(u)=4<7=\widehat A_X(v).
\]
If $v(B)=u(B)$, then $v$ cannot occur as a divisor on a good
relative log minimal model as in Corollary~\ref{cor:aux}. Here the
initial model is a log resolution with divisorial inverse image of
the origin. The boundary is the strict transform of $B$, has
coefficients at most one, and has simple normal crossings together
with the exceptional locus.
\end{prop}

Set $k=4$ and add a variable $r$ on which the involution also
acts by $-1$. This gives
\[
 Y=\{x^2+y^3+yz^2+w^8+r^8=0\}\subset\A^5,\qquad
 X=Y/\boldsymbol\mu_2(1,0,1,1,1).
\]
Extend the weights by $1/2$ and $1$, respectively, to obtain
\[
        F=(3/2,1,3/2,1/2,1/2),\qquad E=(3,2,2,1,1).
\]
\begin{prop}\label{prop:four-endpoint}
The fourfold $X$ is isolated Gorenstein terminal. Both $F$ and $E$
are Nash, although
\[
 F\le E,\qquad A_X(F)=2,\quad A_X(E)=3,\qquad
 \widehat A_X(F)=5,\quad \widehat A_X(E)=9 .
\]
Thus even for a terminal Gorenstein germ the three necessary
inequalities above do not imply adjacency.
\end{prop}

\begin{proof}[Proof of Propositions~\ref{prop:ex} and~\ref{prop:four-endpoint}]
Write $w_1,\ldots,w_m$ for $w$ or $w,r$, and $(P,Q)$ for $(u,v)$
or $(F,E)$, respectively. The dimension is $m+2$.

\emph{Terminality.}
The partial derivatives show that $Y$ has an isolated singularity,
so it is normal by the hypersurface criterion. The fixed axis meets $Y$ only at zero, so the cover is quasi-\'etale.
The residue form $\omega$ on $Y$ has sign $(-1)^m$. Its square
descends to a generator of $2K_X$, and for $m=2$ the form itself
descends. The invariant ring is Cohen--Macaulay, since a system of
parameters remains regular upstairs and averaging splits off the
invariants. Hence $X$ is Gorenstein for $m=2$. In both cases the
origin is singular. Indeed the cotangent space there is generated
by $y$ and the quadratics in the $m+2$ odd coordinates, with only
the linear relation given by $x^2$.

Take a normalized prime upstairs over zero with coordinate orders
$a,b,c,d_1,\ldots,d_m$ and ramification index $e$. We must prove
$A_Y>e$ by \eqref{eq:tame}. In a wedge of differentials at most one
factor can contribute the differential of a uniformizer, so the
order is at least the sum of the orders of the functions minus one.
Writing $\omega$ with denominators $2x$ and $2yz$ in turn gives
\[
    A_Y\ge \max\{b+c-a,a-c\}+\sum_i d_i
         \ge b/2+\sum_i d_i .
\]
For $m=2$ this exceeds two. Thus on the fourfold, every prime
over zero of log discrepancy two has ramification index two.
For $m=1$ the bound exceeds one. If $e=2$, inertia acts by $-1$ on a uniformizer
modulo its square and trivially on residues. Thus $b$ is even and
$a,c,d_1$ are odd. Equality $A_Y=2$ would force $b=2,d_1=1$ and
equality in both residue bounds, whereas $a-c+d_1$ is odd.

\emph{The two primes and their orders.}
For the primitive integral weights $2P$ and $Q$ upstairs the
initial equations are $x^2+y^3$ and $x^2+y^3+yz^2$. Both are
irreducible and generically smooth on the torus, so each weighted
blowup gives a prime. Reduce functions to the unique normal form
$L(y,z,w_i)+xR(y,z,w_i)$. Its order is the least weight of its
terms, since neither initial ideal contains a nonzero polynomial
of $x$-degree at most one. On invariants $2P$ has even values by
parity and takes value two on $w_1^2$. For $Q$ the values on
$w_1^2,zw_1$ are two and three. The ramification indices are
therefore two and one. Termwise comparison on the normal forms
gives $P\le Q$, also after localization at the origin.

The ambient volume form has order the sum of the weights minus
one. Taking the residue along the strict transform subtracts the
initial weight six. Thus \eqref{eq:tame} gives
\[
             A_X(P)=\frac{8+m-6}{2},\qquad A_X(Q)=7+m-6 .
\]
For the Mather log discrepancy take one plus the least order of a
nonzero wedge of $m+2$ differentials of invariant generators. Under
$P$ the generators of smallest positive order have order one, and
under $Q$ they have order two. In both cases they are $y$ and the
$w_iw_j$, of transcendence degree $m+1$. The next order is attained
by $zw_1$, of orders two and three respectively. The differential
bound above gives
\[
       \widehat A_X(P)\ge m+3,\qquad \widehat A_X(Q)\ge 2m+5 .
\]
The same wedge gives equality in both. For some $c\in\C^*$,
\[
       dy\wedge\Big(\bigwedge_{i=1}^m d(w_1w_i)\Big)\wedge d(zw_1)
                     = c\,xw_1^{m+1}\omega .
\]
Indeed the order of this form plus one upstairs is $A_Y$ plus the
order of $xw_1^{m+1}$. The different has order $e-1$, so dividing
the sum by $e$ gives the order plus one downstairs, as in
\eqref{eq:tame}. This gives precisely $m+3$ and $2m+5$.

\emph{Nashness.}
Theorem~\ref{main:nash} applies to $u,v,F$ since their log
discrepancies are at most two. If $E$ were not Nash,
Theorem~\ref{thm:sum} would give
\[
           2=A_X(E)-1=L+\sum_j(A_X(F_j)-1),
           \qquad L\ge1 ,
\]
with a nonempty list of Nash primes. Each summand is a positive
integer, so there is just one prime $F_1$ and $A_X(F_1)=2$.
Take $B=\tfrac12\divi_X(w^2)$, an integral Weil divisor because
the cover is unramified in codimension one. The same theorem
requires $E(B)-F_1(B)\in\Z$. Yet $E(B)=1$ and $F_1$ has
ramification index two, as proved above. The anti-invariant $w$
has odd order at any extension of $F_1$, so $F_1(B)\in\tfrac12+\Z$.
This contradiction proves Nashness of $E$.

\emph{Why the auxiliary boundary cannot retain $v$.}
Return to the threefold. Since $X$ is terminal, it has no exceptional
terminal valuations in the sense of \cite{dFD,BBLFP}. Suppose that
$v$ occurs on a model $f:Y'\to X$ with boundary $\Delta$ as in
Proposition~\ref{prop:ex}. Put
\[
               D=K_{Y'}+\Delta-f^*(K_X+B).
\]
This divisor is exceptional and relatively semiample. For sufficiently
divisible $l$ the ideal $f_*\OO_{Y'}(lD)\subseteq\OO_X$ generates
$\OO_{Y'}(lD)$ over the chart. Its orders at $u$ and $v$ are
$-l\ord_u D$ and $-l\ord_v D$. Since $u\le v$, we get
\[
   a_X(v)-v(B)=\ord_vD\le\ord_uD
     =A_X(u)-u(B)-A_{Y',\Delta}(u)\le a_X(u)-u(B).
\]
The first equality uses that $v$ has boundary coefficient zero.
For the last inequality, every center above the origin on the
initial resolution lies on an exceptional component of coefficient
zero. Simple normal crossings give log discrepancy at least one
there, and discrepancies do not decrease on the log minimal model.
The displayed inequality contradicts $v(B)=u(B)$ and $a_X(v)>a_X(u)$.
\end{proof}

\subsection{The toric upper bound}
For terminal toric fourfolds the bound three follows directly
from the lattice description of the Nash problem. The argument
works in every dimension and also explains when a nonsimplicial
cone is needed.

\begin{prop}\label{p:torus}
Let $E$ be a Nash prime on a terminal toric variety. If the
codimension of its center is $d$, then $A_X(E)\le d-1$, with
strict inequality when the cone of the center is simplicial.
\end{prop}
\begin{proof}
By Ishii--Koll\'ar \cite[Section 3]{IK}, $E$ corresponds to a
lattice point $w$ minimal among those whose smallest face is
singular. Work in that face $\tau$ with its induced lattice.
Its dimension is $d$ and $w'\le w$ means $w-w'\in\tau$. Let
$h$ be the linear form taking value one on the primitive ray
generators. Then $A_X(E)=h(w)$, and terminality gives $h(v)>1$
for every other nonzero lattice point $v$ of $\tau$.

\emph{If $w$ is indecomposable}, a triangulation using the same rays
gives $w=\sum_{i=1}^k a_i u_i$ with $u_i$ independent primitive ray
generators and $a_i>0$. Since $w$ is not a ray generator, $k\ge2$
and all $a_i<1$. The lattice point $\sum_i u_i-w$ has positive
coefficients on at least two rays. Terminality gives $k-h(w)>1$,
so $h(w)<d-1$.

\emph{If $w$ is decomposable}, its proper nonzero summands lie in
smooth faces by minimality, hence are sums of primitive ray
generators. Write $w=\sum_{i=1}^k u_i$. For each $i$, the sum
of the other generators lies in a proper smooth face. A supporting
functional of this face vanishes on all those generators and is
positive on $u_i$, since $w$ is interior. Thus the $u_i$ are
independent. If $k=d$, these functionals would be multiples of the
dual basis, forcing $\tau$ to be simplicial. Conversely in a
simplicial cone an interior sum requires all $d$ generators.

It remains to exclude $k=d$. In this case singularity gives a
nonzero lattice point $\sum a_i u_i$ with $0\le a_i<1$, by taking
a nonzero class modulo the lattice spanned by the $u_i$. Its
smallest face is singular, since on a smooth face the coefficients
would be integers. It is strictly below $w$, a contradiction.
Thus in the decomposable case $\tau$ is nonsimplicial and
$h(w)=k\le d-1$.
\end{proof}

\subsection{Equal discrepancies throughout the interval above two}
Theorem~\ref{main:nash} decides Nashness up to log discrepancy two on
a terminal fourfold. Above two, even specifying the germ, the center
and the discrepancy can leave two different answers.

\begin{prop}\label{prop:fullrange}
For every rational number $2<\delta\le3$ there exists an isolated
terminal fourfold germ carrying a Nash prime and a non-Nash prime
centered at its singular point, both of log discrepancy $\delta$.
At $\delta=3$ the germ can be taken Gorenstein.
\end{prop}
\begin{proof}
\emph{The open interval.}
Write $\delta=2+a/b$ for integers $0<a<b$, and put $r=2b$.
Consider
\[
 X=\A^4/\boldsymbol\mu_r(1,-1,1,1),\qquad
 v_j=\tfrac1r(j,r-j,j,j),\quad 1\le j<r .
\]
The action is free away from zero. The cone is the positive
orthant with lattice $\Z^4+\Z v_1$ and discrepancy function the
sum of coordinates. In each nonzero coset modulo $\Z^4$ the least
point in the cone is $v_j$, of log discrepancy $1+2j/r>1$.
This proves terminality by the toric criterion. Each $v_j$ is
primitive since it takes value one on $x_1x_2$.

The order in the preceding proof is coordinatewise. Interior
integral points dominate all the $v_j$, and the $v_j$ are pairwise
incomparable by their first two coordinates. Since only the full
cone is singular, these are exactly the Nash primes by \cite{IK}.

One can see the inclusions directly on the invariant monomials
$x^\alpha$. For interior primitive lattice points $v'\ge v$ put
\[
 x^\alpha\longmapsto
 t^{\langle\alpha,v\rangle}(t-s)^{\langle\alpha,v'-v\rangle}
 u_\alpha(t),
\]
where $\alpha\mapsto u_\alpha(t)$ is a general homomorphism
from the character lattice to the units in the power series ring.
Both exponents are nonnegative integers. The orders of the
characters are prescribed by $v$ for generic $s$ and by $v'$ at
$s=0$. On a regular subdivision containing either ray, prescribing
these orders amounts to meeting the corresponding divisor
transversely in its open orbit, with the unit factors arbitrary.
Thus $C_X(v')\subseteq C_X(v)$. The functions $x_i^r$ detect the
converse coordinate inequalities.

Take the Nash prime $v_{a+b}$ and set $w=v_a+(1,0,0,0)$. The latter
is primitive by evaluation on $x_1/x_3$ and satisfies
$C_X(w)\subsetneq C_X(v_a)$. Yet
\[
             A_X(v_{a+b})=1+2(a+b)/r=2+2a/r=A_X(w)=\delta .
\]
Even the maximal ideal has order one at both primes, as witnessed
by $x_2x_3$.

\emph{The endpoint.}
Take $E,F$ from Proposition~\ref{prop:four-endpoint}. The Nash prime
$E$ has log discrepancy three. To obtain a non-Nash prime of the
same value, blow up a smooth codimension-two center in $F$ on a
smooth model, generically off the other exceptional divisors. We
may work near a general point and then take closure. The resulting
prime $H$ has $A_X(H)=A_X(F)+1=3$. Its arcs are centered on $F$
on the preceding model, so $C_X(H)\subsetneq C_X(F)$ by
irreducibility of the arcs centered on $F$ and distinctness of the
valuations.

This endpoint also illustrates Theorem~\ref{main:cover}. On the
hypersurface cover we proved $A_Y>2$ over zero, and the unramified
extension of $E$ attains three. Thus the minimum upstairs is
three, giving an isolated cDV point by \cite[Theorem 3.26]{IR}.
\end{proof}

\section{Nash components of cones}\label{sec:cones}

Can the center of a general arc through the vertex of a cone move
away from the vertex while staying singular? Homogeneity turns this
into a question about lines on the projectivization.

\begin{thm}\label{thm:cone}
Let $X\subset\A^{N+1}$ be a normal affine cone in its standard grading
with singular vertex $0$, and let $S\subset\PP^N$ be its projectivization.
Let $D$ be the degree valuation, given by the zero section on
$\Bl_0 X=\operatorname{Tot}\OO_S(-1)$. Then $D$ is Nash if and only if
the lines on $S$ meeting $\Sing S$ do not cover $S$. The remaining
Nash components are obtained from those of $S$ by pullback to the
punctured cone and closure.
\end{thm}
\begin{proof}
Every arc through the vertex can be written $t v(t)$ for an arc
$v(t)$ on $X$, by homogeneity. These arcs form an irreducible family
by Kolchin's irreducibility theorem applied to $X_\infty$. Since
$v(0)$ can be general, a general member lifts transversely to the
zero section. Thus the family is $C_X(D)$. Away from the vertex,
$X\setminus\{0\}\to S$ is a locally trivial $\mathbb G_m$-bundle.
In a trivialization, lifting an arc on $S$ amounts to choosing a
unit series. These choices form an irreducible space, which proves
the assertion about the remaining components.

\emph{From a wedge to a line.}
If $D$ is not Nash, any properly containing Nash component has
general center off the vertex. By Corollary~\ref{cor:strong} there
is a wedge with special arc generic in $C_X(D)$ and generic center
in $\Sing X\setminus\{0\}$. Write it as
\[
           s^k b(s)+t v(s,t),\qquad b(0)\ne0,\quad k>0.
\]
Then $[b(0)]\in\Sing S$, whereas $[v(0,0)]$ is general in $S$.
Set $t=s^k z$ so that both terms have the same $s$-order. Divide
each homogeneous equation of degree $e$ by $s^{ke}$ and set $s=0$.
This gives $b(0)+zv(0,0)\in X$ for all $z$. Hence the line joining
the two distinct directions lies on $S$. Lines meeting $\Sing S$
therefore cover $S$, since their union is closed by projectivity
of the incidence of points and lines.

\emph{From a line to a wedge.}
Conversely, suppose the lines cover $S$. Consider the incidence
of independent pairs of vectors $(p,b)$ with $[b]\in\Sing S$ and
$\langle p,b\rangle\subset X$. Some reduced irreducible component
dominates $X$ by the first projection. This projection is smooth
on a dense open by generic smoothness. Thus for generic $v(t)$
we can lift $v(0)$ to that open after a field extension, then
lift $v(t)$ by smoothness to a pair $(v(t),b(t))$. The span
condition gives the wedge
\[
                           t v(t)+s b(t).
\]
Its generic arc has center $s b(0)\in\Sing X\setminus\{0\}$ and
specializes to the generic point of $C_X(D)$. Its closure therefore
strictly contains $C_X(D)$ inside the arcs centered on $\Sing X$.
\end{proof}

\begin{cor}
For every normal standard graded affine threefold cone the Nash map
is bijective.
\end{cor}
\begin{proof}
We may assume the vertex is singular. Then $S$ is a normal surface
with finite singular locus. Pull $\OO_S(-1)$ back to the minimal
resolution of $S$ and take its total space. The only possible
essential primes on this resolution of $X$ are the zero section
and the inverse images of the exceptional curves. The latter
are Nash by Theorem~\ref{main:dim} and the punctured cone calculation.

If $D$ is not Nash, lines through one fixed singular point cover $S$
by finiteness of $\Sing S$ and irreducibility of $S$. Thus $S$ is
a projective cone with that vertex. In coordinates starting with
the vertex this says $X=\A^1\times X'$ for the affine cone $X'$
over the opposite hyperplane section. On a product resolution every
component over the singular locus dominates $\A^1$, whereas the
center of $D$ maps to zero. Hence $D$ is not essential.
\end{proof}

\subsection{A cubic fourfold with an essential non-Nash divisor}
In the next dimension the singular point on a covering line can
vary with the line. In our example the geometric generic point lies
on two such lines, yet no line through it is defined over the
function field of the projectivization. The first fact excludes
Nashness and the second forces the degree valuation to be essential.

Put $q(x)=x_0^2+x_1^2+x_2^2$ and let $X$ be the affine cubic fourfold
\begin{equation}\label{eq:cubic}
          u q(x)+2v^2x_0+u^3=0\qquad\text{in }\A^5 .
\end{equation}
We will show that $X$ has exactly one Nash valuation and exactly
two essential valuations. In fact the degree valuation $D$ appears
as a divisor on \emph{every} smooth resolution.

\emph{The two geometric lines.}
Write $S\subset\PP^4$ for the projective cubic.
On $u=1$ the change $a=x+v^2(1,0,0)$ gives $q(a)=v^4-1$.
This chart is integral, and $u=0$ contains no component. The derivatives
give $\Sing S=T=\{u=v=q(x)=0\}$, a smooth conic. Both $S$ and $X$
are normal by the hypersurface criterion. A line through a general
point of this chart and a point of $T$ has $v$ constant. Substitution
of $a+tb$ gives exactly the conditions
\[
                q(b)=0,\qquad a\cdot b=0 .
\]
Since $q(a)\ne0$ generically, the restriction of $q$ to $a^\perp$
is a nondegenerate binary form. Over an algebraic closure it has
two isotropic directions, so $D$ fails to be Nash by
Theorem~\ref{thm:cone}.

\emph{A resolution with two exceptional primes.}
Blow up $T$ on $S$. Near $T$, in a projective affine chart, write
$r=q(x)+u^2$ and $z=x_0$ in dehomogenized coordinates. The equation
becomes $ur+2zv^2=0$. Where $x_0\ne0$ take $x_0=1$, giving a
transverse ordinary double point. Where $x_0=0$ the functions
$u,r,v,z$ are \'etale coordinates since $x_0=0$ meets the conic
transversely in its plane. In the blowup of $(u,r,v)$ the $u$- and
$r$-charts eliminate the other coordinate, and the $v$-chart has
equation $u'r'+2z=0$. Thus the blowup is smooth. Its exceptional
conic bundle is irreducible, with two reducible fibers. The blowup
is crepant by adjunction, since the ambient center has codimension
three and the equation has order two.

Taking the total space of the pulled-back line bundle gives a
resolution of $X$ with just two primes over $\Sigma$, the zero
section $D$ and the prime $F$ over the conic. At the vertex,
adjunction gives $A_X(D)=5-3=2$, and the crepant computation gives
$A_X(F)=1$. Thus $X$ is canonical. Since $D$ is not Nash, $F$ is
the only Nash valuation and the discrepancy difference is exactly one.
In this example $\Ter(X)=\Nash(X)=\{F\}$ by crepancy and
Proposition~\ref{prop:rel}. The strict inclusion $C_X(D)\subsetneq
C_X(F)$ realizes the obstruction at value two in
Theorem~\ref{main:nash}(1).

\emph{Why contracting $D$ would give a rational line.}
Put $K=\C(S)$, the residue field of $D$. Suppose the center $W$
of $D$ on a smooth resolution $f:Y\to X$ has codimension $c\ge2$.
At its generic point the differential of $f$ factors through the
$c$-dimensional normal space to $W$, since $f(W)=0$. Its image
$L$ lies in $X$ over $\C(W)$. Indeed, in the associated graded
ring of $\OO_{Y,\eta_W}$ the degree-three part of the pulled-back
equation is the cubic evaluated on the linear terms. It vanishes
as a polynomial because the local ring is regular.

The inclusion of this local ring into the valuation ring of $D$
induces $\C(W)\subset K$. Taking the first coefficients of the
coordinates in a uniformizer of $D$ gives a vector in $L_K$ whose
direction is the generic point of $S$, by the description of $D$
on the vertex blowup. Hence
\[
              \dim S\le \dim W+\dim L-1.
\]
Indeed the homogeneous coordinate ratios of this point generate
$K$ and have transcendence degree at most $\dim L-1$ over $\C(W)$.
Since $\dim S=3$ and $\dim W=4-c$, this forces $\dim L=c$.
The projective space $\PP(L_K)$ therefore contains a line over
$K$ through that point.

\emph{The obstruction over $K$.}
On $u=1$ equation \eqref{eq:cubic} determines $x_1-\sqrt{-1}x_2$
from $v,x_0,x_1+\sqrt{-1}x_2$, so $K$ is purely transcendental
in these three coordinates. If $v$ is constant on the line, its
direction $b$ must satisfy the two conditions above. Splitting
off $Ka$ shows that the determinant of $q$ on $a^\perp$ has square
class $q(a)=v^4-1$. This is a nonsquare in $K$ by its simple zero
at $v=1$. Since $-1$ is a square, the binary form is anisotropic.

If $v$ varies, parametrize the line by $v+t,x+ct$. Comparing the
three positive powers of $t$ gives
\[
 c_0=0,\qquad c_1^2+c_2^2=-2x_0,\qquad
 x_1c_1+x_2c_2=-2vx_0 .
\]
The two-dimensional determinant identity and \eqref{eq:cubic}
give $(x_1c_2-x_2c_1)^2=2x_0(x_0^2+1)$, a nonsquare by its simple
zero at $x_0=0$. Thus no such line exists and $D$ appears on
every resolution. Since Nash valuations are essential \cite{IK},
the claimed counts follow.

\newpage
\section{Quotient singularities}\label{sec:quot}

Consider geometric arcs on a finite quotient with generic point in
the free locus. Each determines a conjugacy class of monodromy.
Which classes give distinct Nash components? Denef--Loeser
\cite[Section~2.1, Lemma~2.2 and (2.3.4)]{DL} describe the lifts
of arcs centered at the image of the origin. Here we allow the
center to vary. By Corollary~\ref{c:noextra} and
Lemma~\ref{lem:constantmono}, a change of monodromy in a wedge
between the divisorial points considered below requires a second
branch over the singular locus. Its discrepancy contribution
leads to a bound in terms of the eigenvalues of the representation.

Let $G\ne1$ be a finite subgroup of $\operatorname{GL}(V)$ without
pseudoreflections, so no nonidentity element fixes a hyperplane
pointwise. Put $X=V/G$. For $g\in G$ of order $r>1$ take coordinates
in which $g$ acts on vectors by
$\operatorname{diag}(\zeta_r^{b_1},\ldots,\zeta_r^{b_n})$,
where $\zeta_r=\exp(2\pi\sqrt{-1}/r)$ and $0\le b_i<r$.
Define
\[
  \age(g)=\sum_i b_i/r,\qquad
  \mu=\min_{g\ne1}\age(g).
\]
Write $w_g$ for the restriction of the monomial valuation with
weights $b_i/r$ to the invariant field. A change of basis within an
eigenspace preserves weights, and conjugation preserves the
restriction to invariants. Thus $w_g$ depends only on the conjugacy
class of $g$.

\begin{thm}\label{thm:age}
If $\mu\ge1$, every class $g\ne1$ with $\age(g)<2\mu$ gives a
distinct primitive Nash valuation $w_g$. If this bound holds for all
nonidentity elements, these are exactly the Nash valuations.
In particular the latter statement holds for a finite nontrivial
symplectic group acting freely away from the origin.
\end{thm}
\begin{proof}
\emph{Minimum log discrepancy.}
The quotient map is quasi-\'etale and a tensor power of a constant
volume form descends, so $K_X$ is $\Q$-Cartier. The inverse image
of $\Sigma$ is the union of the fixed spaces $V^h$ for $h\ne1$,
by Chevalley--Shephard--Todd applied to stabilizers.

Extend a prime $E$ over $\Sigma$ to a normalized prime $H$ over $V$
with ramification index $e$. We have $A_V(H)=e A_X(E)$ by
\eqref{eq:tame}. For $e>1$ take the inertia generator $h$ acting
on a uniformizer by $\zeta_e$ modulo its square. In eigenvector
coordinates for $h$ one has $H(x_i)\equiv b_i\bmod e$ since
inertia fixes residues. Pulling back the volume form gives
\[
           A_X(E)\ge \sum_i H(x_i)/e\ge\age(h)\ge\mu .
\]
Indeed at most one differential can contribute the differential
of the uniformizer. For $e=1$ the center of $H$ lies in some $V^h$
with $h\ne1$. The same differential estimate gives
$A_V(H)\ge\codim V^h>\age(h)$. Thus $X$ is canonical.

To see where equality occurs, fix $g$ of order $r>1$ and let $d$
be the gcd of its nonzero $b_i$. The primitive monomial weights
$b_i/d$ define a prime $H$ with center $V^g$. On the weighted
blowup in the nonfixed coordinates, the volume form gives
$A_V(H)=\sum_i b_i/d$. Monomials of equal weight have the same
character under $g$, so ratios of initial forms of the same
weight are fixed.
Thus $g$ acts trivially on the residue field and belongs to inertia.
Writing $E$ for the normalized restriction and $e$ for the
ramification index, we obtain
\[
          r\mid e,\qquad w_g=(de/r)E,\qquad
          A_X(w_g)=\frac{d}{r}A_V(H)=\age(g).
\]
Since $A_X(E)\ge\mu$, the positive integer $de/r$ must be one
whenever $\age(g)<2\mu$. This holds in particular at a class
realizing $\mu$, proving that $\mu$ is the minimum log discrepancy
over $\Sigma$.

For all these classes $d=1$ and $e=r$. An integral combination of
the $b_i$ equal to one gives a monomial uniformizer on which $g$
acts by $\zeta_r$.
Thus $w_g$ is primitive and its generic arc has monodromy $g$ up
to conjugacy, by the description following \eqref{eq:tame}.
This also proves distinctness for the indicated classes.

\emph{All Nash components come from classes.}
A lift with monodromy $g\ne1$ has coordinates
\[
              x_i=s^{b_i}a_i(t),\qquad t=s^r,
\]
by comparing coefficients under $s\mapsto\zeta_r s$. If $b_i=0$,
the constant $a_i(0)$ is unrestricted. These constants allow the
center of the lift to range over the fixed space $V^g$. Conversely,
arbitrary series $a_i(t)$ project to arcs on $X$, since the exponents
of $s$ in $g$-invariant monomials are multiples of $r$. The projected
family is irreducible, with generic valuation $w_g$ by independence
of the constant coefficients of the $a_i$. Hence it lies in
$C_X(w_g)$. Indeed a fat arc of valuation $pE$ lifts to the
generic point of $E$ with contact $p$ on a model carrying $E$.

Now take any Nash prime $F$. Its generic arc has nontrivial
monodromy by Lemma~\ref{l:triv}, since $V$ is smooth. Thus for
some $g\ne1$ the point $\alpha_F$ belongs to the family just
described. Maximality gives $C_X(F)=C_X(w_g)$, as $w_g$ is
centered over $\Sigma$.

\emph{Why small age suffices.}
Suppose $\age(g)<2\mu$ and $C_X(w_g)\subsetneq C_X(F)$ for
a Nash prime $F$. Then
\[
             A_X(w_g)-A_X(F)\le\age(g)-\mu<\mu .
\]
Corollary~\ref{c:noextra} supplies a wedge with the prescribed
generic endpoints meeting $\Sigma$ only along $t=0$. By
Lemma~\ref{lem:constantmono} its endpoints have the same monodromy
up to conjugacy. Hence $\alpha_F$ has a lift of the form
$x_i=s^{b_i}a_i(t)$ for $g$ and lies in $C_X(w_g)$, contradicting
strict inclusion.
This proves Nashness and, with the preceding paragraph, the
assertion about the entire list.

Finally, in a symplectic representation free away from the origin,
eigenvalues occur in reciprocal pairs and no nonidentity element has
eigenvalue one. Hence all nontrivial ages equal $\dim V/2$.
\end{proof}

\begin{rem}
The interval in Theorem~\ref{thm:age} can reach beyond the strict
discrepancy interval $[\mu,\mu+1)$ of Theorem~\ref{main:nash}.
Take the quaternion group of order eight in $\operatorname{SL}_2(\C)$
with natural module $U$ and set $V=U^{\oplus2}\oplus\operatorname{Sym}^2 U$.
The central involution has age two, since it is trivial on the last
summand. Each noncentral nonidentity element has eigenvalues
$\sqrt{-1},-\sqrt{-1}$ on $U$ and $1,-1,-1$ on the last summand,
hence age three. Here $\mu=2$. Thus the quotient is terminal and $\Ter(X)$
is empty. Theorem~\ref{main:nash}(2) gives the class of age two.
The three classes of age three lie at the excluded endpoint
$\mu+1$, but still below $2\mu$. Theorem~\ref{thm:age} gives
all four classes and shows that the list is complete.
\end{rem}

\end{document}